\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{booktabs,array,tabularx}
\usepackage[a4paper,margin=25mm,includeheadfoot]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Skander Jeddi},linktoc=all,pdftitle={Secant dimensions of Segre--Veronese varieties of bidegree (1,2): Version 6}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\PP}{\mathbb P}
\newcommand{\FF}{\mathbb F}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\calO}{\mathcal O}
\newcommand{\ep}{\varepsilon}
\newcommand{\vdim}{\operatorname{vdim}}
\title[Segre--Veronese secants]{Secant dimensions of Segre--Veronese varieties of bidegree $(1,2)$: ordered dimensions, small second factors and infinite unordered families}
\author{Skander Jeddi}
\date{1 January 2027}
\begin{document}
\begin{abstract}
Let \(X_{m,n}\) be the Segre--Veronese embedding of
\(\PP^m\times\PP^n\) by \(\calO(1,2)\) in characteristic zero.
We retain the ordered-dimension theorem (\(n\ge m\ge3\), all secants),
the fixed-dimensional classifications for \(m=4,\dots,8\), the
classification for \(m\ge3,\ 3\le n\le12\), the odd-first-factor
reduction, and the earlier infinite unordered families and
upper-critical results. The original exact computational
certificates and known exceptional dimensions are unchanged.
The new results concern the unordered orientation. With
\(a=m+1\), \(B=n+1\), and surplus width \(w=\binom{B+1}{2}-s\),
we prove expected dimension for every order when
\(B\le a\le KB\), \(B\ge64(K+1)^2\); a uniform sparse-width
theorem in the accompanying technical proof dossier then gives,
for absolute constants \(D_0,N_1\), expected dimension at every
\(w\ge D_0B/2\), \(a\ge B\), \(B\ge N_1\).
At low widths \(w=n+u\), \(\gamma n\le u\le n/7\) with fixed
\(\gamma>0\), actual Boolean scalar configurations and a
quantitative common-basis support theorem prove both critical
ranks when the reduced denominator \(u/\gcd(n,u)\) is at most
\(c_\gamma\log n\). Without this arithmetic restriction,
overlapping logarithmic windows prove expected dimension
outside a shrinking band around the critical first dimension.
The exact critical ranks in the remaining arbitrary-denominator
band and the unrestricted conjecture remain open.
The new local rank and compression arguments are distinguished
from actual secant rank assertions; finite exact controls do not
substitute for the global proofs.
\end{abstract}
\maketitle
\begin{center}\small\textit{Version 6 (new unordered ranges). AI-assisted; not independently human-peer-reviewed.}\end{center}
\setcounter{tocdepth}{2}
\tableofcontents

\section{Introduction and results}

Over an algebraically closed field of characteristic zero, consider the projective variety
\[
 X_{m,n}=\nu_{1,2}(\PP^m\times\PP^n)
 \subset \PP^{N-1},\qquad
 N=(m+1)\binom{n+2}{2}.
\]
Write $\sigma_s(X_{m,n})$ for the Zariski closure of the union of the projective spans of $s$ points, using $s$ rather than $s+1$ to index the secant order. Its expected dimension is
\begin{equation}\label{eq:expected}
 e(m,n,s)=\min\{s(m+n+1),N\}-1.
\end{equation}
This is the natural rank problem for tuples of symmetric quadratic forms, or equivalently for partially symmetric tensors in the corresponding vector spaces. We say that an order is defective if its dimension is smaller than \eqref{eq:expected}.

Abo--Brambilla \cite{AB09} developed two-step specialization arguments and conjectured a complete list of defective secants in bidegree $(1,2)$. Their list includes the unbalanced cases, an infinite family with first factor $\PP^2$, and the exceptional sixth secant of $X_{4,3}$. They also reported computational checks for $m,n\leq10$. Abo \cite{A10} subsequently treated equal dimensions and the adjacent orientation $m=n+1$ (apart from the exceptional sixth secant of $X_{4,3}$) and sharpened bounds in general. In particular, modular rank computations and specialization are established tools in this problem; we do not claim these methods as new.

Dole\v{z}\'alek--Ken \cite[Theorem 1.1]{DK26} proved nondefectivity for all orders when $m\geq3$ and
\begin{equation}\label{eq:tail}
 n\geq
 \begin{cases}
 m^3-m-3,& m\text{ even and }n\text{ odd},\\[2pt]
 \left\lceil(m^3-2m-5)/2\right\rceil,&\text{otherwise}.
 \end{cases}
\end{equation}
The earlier Version~1 of this preprint used this theorem with the explicit finite certificates that fill its complement for $m=4,\dots,8$. Version~2 retains those arguments and the uniform odd-first-factor reduction but proves a new theorem for the whole ordered-dimension range by a different tangent-space construction.

\begin{theorem}[Ordered-dimension classification]\label{thm:ordered}
For every pair of integers $n\ge m\ge3$ and every $s\ge1$,
\[
 \boxed{\dim\sigma_s(X_{m,n})=\min\left\{s(m+n+1),(m+1)\binom{n+2}{2}\right\}-1.}
\]
\end{theorem}
The proof in Sections~\ref{sec:cascade}--\ref{sec:orderedremainder} settles the full ordered range by a first-order color degeneration of tangent constraints. A cyclic assignment balances the unequal color counts while permitting a sparse secondary evaluation pattern at each source. Explicit inequalities prove the two infinite ranges $n\ge m\ge63$ and $m+1\ge10$, $n+1\ge\max(3(m+1),64)$. Exact arithmetic and modular certificates close the remaining bounded domain, using Abo's diagonal theorem and the earlier low-dimensional results. We do not interchange the factors: the line bundle has different degrees on them. Theorems~\ref{thm:smallsecond} and \ref{thm:slopes-v3} extend the classification to all $m\ge3$, $3\le n\le12$ and infinite balanced unordered families at every even slope parameter, respectively. Theorem~\ref{thm:even-upper-v3} gives a separate upper-rank result, not an all-order theorem. Theorems~\ref{thm:bounded-ratio-v6} and \ref{thm:high-v6} establish further substantial unordered ranges, and Theorems~\ref{thm:period-v6}--\ref{thm:offband-v6} extend the low-width analysis. The unrestricted $m>n$ range still remains unresolved beyond the proved ranges and previously known cases. In particular the following fixed-dimensional results of Version~1 still give the full classification for those first-factor dimensions, including the unbalanced cases.

\begin{theorem}[First factor dimensions four through seven]\label{thm:main}
Let $m\in\{4,5,6,7\}$, $n\geq1$ and $s\geq1$. Then
\[
 \dim\sigma_s(X_{m,n})=
 \begin{cases}
 46,&(m,n,s)=(4,3,6),\\
 5(m+2)-1,&n=2,\ s=5,\ m\in\{5,6,7\},\\
 e(m,n,s),&\text{otherwise}.
 \end{cases}
\]
For $n=0$, $X_{m,0}$ is a linearly embedded $\PP^m$, so all its secants have dimension $m$.
\end{theorem}

\begin{theorem}[Complete classification for first factor $\PP^8$]\label{thm:eight}
Suppose $m=8$. For every $n\ge1$, all secant orders have their expected dimensions except
\[
 \dim\sigma_5(X_{8,2})=49,\qquad
 \dim\sigma_8(X_{8,3})=87.
\]
For $n=0$, the variety is linear and all secants have dimension $8$.
\end{theorem}

The statements in these theorems agree with the known exception list in \cite[Conjecture 5.2]{AB09}. The literature already settles several of the finite cases that we reproduce. We make no priority assertion for any fixed-dimensional result. The purpose of the present article is to provide a complete, explicitly reproducible proof of the stated ranges and to isolate the small linear systems used for the larger computations.

\medskip\noindent\textbf{Uniform reduction for odd first factors.}
For comparison with the finite gap in \eqref{eq:tail}, Abo--Brambilla \cite[Theorem 3.13]{AB09} proved non-defectivity for $n\ge m-2$ at orders at most $\lfloor(m+1)(n-m+2)/2\rfloor$. Version~1 strengthened the finite-verification reduction for odd first-factor dimensions as follows.

For odd $m\ge3$ put
\[
 A=m+1,\quad C=3\binom{m+1}{3}=\frac{m(m^2-1)}2,\quad
 s_0(n)=\frac{A(n-m+2)}2 .
\]
Then $s_0(n)$ is integral and $N=ds_0(n)+C$. Write
\[
 D=\lfloor C/d\rfloor,\quad E=\lceil C/d\rceil,\quad
 s_-=s_0(n)+D,\qquad s_+=s_0(n)+E.
\]
Define two sets of exceptional \emph{checks}, not exceptional varieties:
\begin{align*}
 \mathcal L_m&=\{(n,s_-): n>m^2,\ n\text{ odd},\
 D\ge1,\ 0\le C-Dd<D\},\\
 \mathcal U_m&=\{(n,s_+): n>m^2,\ n\text{ odd},\
 0\le Ed-C<E\}.
\end{align*}
\begin{theorem}[Quadratic finite-verification reduction for odd first factors]\label{thm:odd-reduction}
For every odd $m\ge3$, assume that $X_{m,n}$ is non-defective at all orders whenever $m\le n\le m^2$, and that the critical secants specified by $\mathcal L_m\cup\mathcal U_m$ are non-defective. Then $X_{m,n}$ is non-defective at all orders whenever $n>m^2$. Moreover
\[
 |\mathcal L_m|+|\mathcal U_m|\le m-1.
\]
Consequently the finite-verification problem for fixed odd $m$ reduces to the range $n\le m^2$ (including separate classification of any defects for $n<m$) and at most $m-1$ additional critical-order checks. Only checks below the published asymptotic bound are necessary.
\end{theorem}
This theorem is retained as a separate finite-difference method from Version~1. Its hypotheses, conditional in that version, now follow for every odd $m\ge3$ from Theorem~\ref{thm:ordered}; the reduction itself does not use that theorem. The proof, given in Sections~\ref{sec:odd-families}--\ref{sec:odd-reduction}, uses a universal collection of 152 certificates independent of $m$ and $n$, plus the stated initial-range and isolated-order hypotheses.

\paragraph{Organization.}
Section~\ref{sec:tangent} establishes the modular rank certificate and its relation to the two critical orders. Sections~\ref{sec:cascade}--\ref{sec:orderedremainder} prove the ordered-dimension theorem. The remaining substantive sections retain the independent fixed-dimensional proofs of Version~1, their exceptional upper bounds, exact nullspace and normal-block reductions and coverage. They also retain the earlier shared configuration and uniform odd-first-factor induction method. Appendix~\ref{sec:replay} describes the complete witness archives, including the new ordered-dimension certificate programs.

\section{Tangent matrices and finite-field certificates}\label{sec:tangent}

Put $a=m+1$ and $d=m+n+1$. The monomial coordinate map is
\[
 (x,y)\longmapsto
 (x_i y_j y_k)_{0\leq i\leq m,\;0\leq j\leq k\leq n}.
\]
Over characteristic zero this is equivalent by an invertible diagonal change of ambient coordinates to the usual symmetric tensor convention. We always use the monomial convention, so all formal derivatives have integer coefficients.

At a point in the affine chart $x_0=y_0=1$, form a $d\times N$ matrix $A(x,y)$ with rows indexed first by the $a$ derivatives in $x_h$ ($0\leq h\leq m$), then by the $n$ derivatives in $y_\ell$ ($1\leq\ell\leq n$). The entries in column $(i,j,k)$ are
\begin{align}
 A_{x_h,(i,j,k)}&=\delta_{ih}y_jy_k,\label{eq:xder}\\
 A_{y_\ell,(i,j,k)}&=x_i(\delta_{j\ell}y_k+\delta_{k\ell}y_j).\label{eq:yder}
\end{align}
The omitted $y_0$ row is a linear combination of these rows, since the bidegree Euler identity gives
\[
 \sum_{\ell=0}^n y_\ell\partial_{y_\ell}
 =2\sum_{h=0}^m x_h\partial_{x_h}
\]
on the monomial map. The rows span the affine tangent space at the corresponding nonzero tensor. They have dimension $d$: in the affine chart one may differentiate the coordinate functions $x_0 y_0^2$, $x_i y_0^2$, and $x_0 y_0 y_\ell$ to obtain $d$ independent tangent directions. This description uses only elementary differentiation, with the redundant direction removed.

For a tuple of $s$ points, let $T_s$ be the vertical stack of the matrices $A(x^{(r)},y^{(r)})$. By Terracini's lemma (as applied to this family in \cite{AB09,DK26}), the dimension of $\sigma_s(X_{m,n})$ equals the generic rank of $T_s$ minus one.

\begin{lemma}[Modular certificate]\label{lem:mod}
Let $T_s$ be constructed at integer chart coordinates and reduced modulo a prime $p$. If its modular rank is $r$, then $\dim\sigma_s(X_{m,n})\geq r-1$ over every algebraically closed field of characteristic zero. In particular, modular rank $\min(sd,N)$ proves nondefectivity.
\end{lemma}
\begin{proof}
A rank-$r$ modular matrix has a nonzero $r\times r$ minor. The determinant of the corresponding integer matrix minor is nonzero modulo $p$, hence is a nonzero integer. Its minor polynomial on the chart is therefore not identically zero over any field of characteristic zero. The nonvanishing locus is a nonempty Zariski-open set in the irreducible point-configuration space. The generic rank is at least $r$, while the matrix shape provides the upper bound $\min(sd,N)$. Terracini's lemma gives the assertion.
\end{proof}

If an independently computed modular rank is less than the expected rank, this lemma supplies only a lower bound. It is not evidence that the generic rank in characteristic zero is smaller. All exceptional upper bounds below are obtained by other arguments. Likewise, a computational resource limit or an unsuccessful seed has no mathematical implication about defectivity.

\begin{lemma}[Critical-order reduction]\label{lem:critical}
Set
\[
 s_-=\left\lfloor N/d\right\rfloor,\qquad
 s_+=\left\lceil N/d\right\rceil.
\]
If $T_{s_-}$ has a full-row-rank specialization and $T_{s_+}$ has a full-column-rank specialization in characteristic zero, then all orders $s\geq1$ are nondefective. The same holds for modular specializations that lift as in Lemma~\ref{lem:mod}.
\end{lemma}
\begin{proof}
A subset of the rows of an independent stack is independent. Thus deleting whole tangent blocks from the lower critical stack gives rank $sd$ for each $s\leq s_-$. Adding arbitrary tangent blocks to a spanning stack leaves rank $N$, proving every $s\geq s_+$. There is no integer order strictly between the two critical orders. When they agree, one square maximal-rank certificate suffices. Use openness of maximal rank, or Lemma~\ref{lem:mod} for the modular specializations.
\end{proof}

\subsection{Ordered pivot-minor certificates}
The direct verifiers perform Gaussian elimination over $\FF_{127}$; the modulus $127$ is prime. They scan columns in a fixed ascending order, choose the first nonzero remaining pivot row, record its original index, normalize the pivot, and eliminate below it. The selected original row indices in their pivot order and selected original column indices in ascending order specify a particular square submatrix of the input. Its determinant is the product of the recorded pivot values before normalization, modulo $127$. Indeed, elimination restricted to these selected rows and columns performs the same pivot steps: every earlier pivot lies in the restriction. Ordering the original rows in pivot order absorbs the row-permutation sign. The convention for an empty minor is determinant one.

The tables therefore store reproducible ordered-minor determinants, rather than a claim about a numerical rank tolerance. The programs can emit the actual selected original indices for a direct determinant check. For larger lifted systems, the recorded nonzero minors certify the constituent linear systems whose rank-nullity identities establish the rank of the full tangent matrix; no assertion that a large ambient determinant has been explicitly formed is necessary.

For the direct computations, using the transpose of the stack is useful. Construct the transpose for $s_+$ points, keeping its columns ordered by tangent block. The elimination state at the end of the first $s_-d$ columns certifies the lower stack. Completing the elimination certifies the upper stack. Later column processing does not change the already-defined prefix minor. This supplies both critical certificates in one elimination.

\section{A first-order color cascade}\label{sec:cascade}

We prove Theorem~\ref{thm:ordered} by a first-order construction in the dual coefficient space. Throughout this section and Sections~\ref{sec:transport}--\ref{sec:orderedremainder} let
\[
 a=m+1,\qquad b=n+1,\qquad C=\binom{b+1}{2},\qquad
 d=a+b-1,\qquad N=aC.
\]
Thus $a,b$ are vector-space dimensions. Our two critical orders are $s_-=\lfloor N/d\rfloor$ and $s_+=\lceil N/d\rceil$.
The construction applies in characteristic zero; every modular witness introduced later is an independent integer specialization, to which Lemma~\ref{lem:mod} applies.

\subsection{The color kernel and its first-order map}
Write a bidegree-$(1,2)$ form in the dual coefficient space as
\[
 F(x,y)=\sum_{i=0}^{a-1}x_iQ_i(y,y),
\]
where $Q_i$ are symmetric bilinear forms on a $b$-dimensional vector space $V$. This coefficient convention is an invertible linear change from the monomial convention over characteristic zero.

Take $s$ general second-factor points $y_{j,l}$ partitioned among the $a$ colors, with $t_j$ points of color $j$ and $\sum_j t_j=s$. We also allow $v\ge0$ extra vertical square evaluations, imposing $Q_i(y,y)=0$ for every $i$ at $v$ further general second-factor points. Only $v=0$ is needed for the main theorem.
The first-factor derivatives at all $s$ points impose precisely these same vertical square evaluations:
\[
 Q_i(y_{j,l},y_{j,l})=0\qquad\text{for all }i,j,l.
\]
If $s+v\ge C$, the square evaluations alone generically span the full quadratic space, proving the expected spanning assertion. Otherwise restrict coefficient space to $W^a$, where $W$ is the space of single quadrics satisfying the $s+v$ evaluations and $\dim W=C-s-v$. Generic simple square evaluations are independent up to capacity because a nonzero quadratic cannot vanish at every vector: thus one further general evaluation cuts the dimension of any nonzero remaining quadratic system by one.

The remaining tangent constraints are $b-1$ second-factor derivative rows per point. We use a basis of $V/\langle y_{j,l}\rangle$ for these rows, since the radial constraint is already a square evaluation. Specialize the first-factor point of every color $j$ to the coordinate vector $e_j$. For this specialization the derivative block in color $j$ acts only on $Q_j$. Assume $t_j\le b$ and put
\[
 c_j=\binom{t_j}{2},\qquad
 h_j^{\rm raw}=\binom{b-t_j+1}{2}-(s-t_j+v).
\]
Its kernel $W_j$ consists of the quadrics in $W$ whose radical contains the span of the $t_j$ independent vectors of color $j$. Equivalently it is the space of quadratic forms on the quotient of dimension $b-t_j$ satisfying the $s-t_j+v$ remaining simple square evaluations (at general projected points). In particular
\begin{equation}\label{eq:cascade-kernel}
 \dim W_j=\max(0,h_j^{\rm raw}).
\end{equation}

If $h_j^{\rm raw}\ge0$, rank-nullity gives the left nullity of the derivative block as
\[
 t_j(b-1)-(C-s-v-h_j^{\rm raw})=c_j.
\]
A basis of its left nullspace is the set of unordered pair-symmetry relations
\[
 D_{j,l}(y_{j,k})-D_{j,k}(y_{j,l}),\qquad l>k,
\]
where $D_{j,l}(w)$ means the bilinear derivative evaluation after division by the common factor two. These vanish by symmetry. At each point, include the other same-color vectors modulo its own vector as part of the row basis. The pair relations use mutually disjoint pairs of the corresponding row indices. They are therefore independent, and their number proves that they form a full basis.

Perturb the first-factor points to $x_{j,l}=e_j+\ep w_{j,l}$, with $w_{j,l}$ vectors in the first factor. The independent square-evaluation conditions have not changed. The linear map induced by the first-order term of the derivative matrix from its specialized right kernel to its specialized left cokernel is, in the preceding pair basis,
\begin{equation}\label{eq:cascade-first}
 (Q_i)_i\longmapsto
 \left(
 \sum_{i\ne j}(w_{j,l,i}-w_{j,k,i})Q_i(y_{j,l},y_{j,k})
 \right)_{j,l>k}.
\end{equation}
This holds because the derivative at $(x_{j,l},y_{j,l})$ acts by $\sum_i x_{j,l,i} Q_i(y_{j,l},-)$ after dividing by two. The color-$j$ summand in the first-order pair relation vanishes on $W_j$.

\begin{lemma}[First-order rank lifting]\label{lem:cascade-lift}
Let $M(\ep)$ be a matrix regular at $\ep=0$ of rank $r_0$ there. If the induced first-order map $\ker M(0)\to\operatorname{coker}M(0)$ has rank $r_1$, then $M(\ep)$ has generic rank at least $r_0+r_1$.
\end{lemma}
\begin{proof}
Choose constant invertible row and column changes putting $M(0)$ into an invertible $r_0$ pivot block and zero residual block. The Schur complement over the power-series ring at zero has first term $\ep$ times the induced map. A nonzero $r_1$ minor of that linear coefficient is the leading coefficient of the corresponding minor of the Schur complement. Multiplying by the invertible pivot block proves the claim. In particular a maximal-rank map on the kernel and cokernel gives maximal rank of the original matrix.
\end{proof}

\subsection{Primary clique and secondary stars}
Fix source color $i$ and project the other general vectors to $V_i=V/\langle y_{i,l}:l\rangle$, of dimension $D_i=b-t_i$. Choose one other color as its \emph{primary} group of $p$ points and another distinct color as its \emph{secondary} group of $q$ points. We call an edge an unordered pair of distinct points of one group; its evaluation is the corresponding bilinear pairing under $Q_i$. A loop is the square evaluation of an individual point.

\begin{lemma}[Clique and sparse stars]\label{lem:cascade-stars}
Suppose $p,q\le D_i$. Choose any subset of the primary clique edges, and any subset of the secondary edges with every selected edge incident to one of at most $k$ designated vertices. If
\begin{equation}\label{eq:cascade-centers}
 k+1\le D_i-p,\qquad
 \#\{\text{selected edges}\}\le h_i^{\rm raw},\qquad h_i^{\rm raw}\ge0,
\end{equation}
the selected pair evaluations on $W_i$ are independent for general points. If no secondary edges are selected, the condition on $q$ and the first inequality are unnecessary.
\end{lemma}
\begin{proof}
Regard the evaluation tensors as elements of $\operatorname{Sym}^2 V_i$. Before other simple square conditions, the primary group's whole clique, including all loops, is a basis of $\operatorname{Sym}^2 U$ for its general $p$-dimensional span $U$. Its projected vectors are independent. In the secondary group let $Y$ be the $D_i\times q$ matrix of its projected vectors, and choose a quotient map $L:V_i\to V_i/U$ with kernel $U$. Generically $Y$ has full column rank, and every subset of at most $D_i-p$ columns of $LY$ is independent. Indeed each such rank is an open nonvanishing-minor condition on general projected vectors and holds at some specialization.

Any relation of the selected secondary edges and all secondary loops modulo $\operatorname{Sym}^2 U$ takes the form
\[
 YBY^{\mathsf T}\in \operatorname{Sym}^2 U,
\]
for a symmetric $q\times q$ matrix $B$ supported on diagonal entries and selected edges. Applying $L$ to the first tensor factor and using the full row rank of $Y^{\mathsf T}$ yields $(LY)B=0$. Each noncenter column of $B$ is supported on that vertex and the at most $k$ centers. The first inequality in \eqref{eq:cascade-centers} and the independence of these columns of $LY$ make that column zero. Symmetry gives the corresponding zero rows. The remaining columns have support only among the at most $k$ centers, so they too vanish. Thus $B=0$, proving independence of the primary full clique together with the selected secondary edges and all secondary loops.

Restrict to the desired subset of primary edges, retaining all its loops. The still-unused simple square conditions are at fresh general points of $V_i$; they cut the remaining linear system one at a time until capacity is reached. The count of all square conditions and selected edges is at most
\[
 (s-t_i+v)+h_i^{\rm raw}=\binom{D_i+1}{2}.
\]
Thus the selected edges remain independent modulo all required square conditions, which is exactly independence on $W_i$. With no secondary edges, only the independence of the primary vectors and the final simple evaluations is needed. The conditions for each source are nonempty Zariski-open subsets of the common irreducible second-factor configuration space. Their finite intersection is nonempty. This proves that the same configuration can work for every source; the points need not be chosen separately for different sources.
\end{proof}

\begin{corollary}[Equal color sizes]\label{cor:cascade-equal}
If $a\ge2$, $s=at$, $2t\le b$, and $v\ge0$, the tangent and vertical square evaluations just considered have maximal possible rank.
\end{corollary}
\begin{proof}
The cases $s+v\ge C$, or all $h_j^{\rm raw}\le0$, already span the full coefficient space after specialization. Otherwise the $h_j^{\rm raw}$ have a common positive value $h$. Choose a derangement of the colors and move each point of color $j$ only in the first-factor direction of its assigned other color, with distinct scalar perturbation coefficients for its vertices. Formula~\eqref{eq:cascade-first} becomes a direct sum of single-clique evaluation maps. Each has rank $\min(h,\binom t2)$: take any subset of that cardinality and apply Lemma~\ref{lem:cascade-stars} with no secondary edges (the primary group has $t\le b-t$ vectors). Thus the first-order map has maximal rank, and Lemma~\ref{lem:cascade-lift} proves the assertion.
\end{proof}

For $a\ge4,b\ge3$ the two multiples of $a$ immediately surrounding $N/d$ satisfy $2t\le b$. In even $b$ this follows from $d\ge b+1$, and in odd $b$ the inequality $C/d\le(b-1)/2$ is equivalent to $(3-a)b+a-1\le0$. Hence all potentially unresolved orders lie strictly between these multiples, and an integral critical multiple settles every order. Bernardi--Carlini--Catalisano \cite{BCC11} obtained an analogous nearest-multiple conclusion in bidegree $(1,d')$ for $d'\ge3$; Corollary~\ref{cor:cascade-equal} uses the quadratic structure directly.

\section{Cyclic transport with unequal counts}\label{sec:transport}

Now take $v=0$ and let $s$ be either critical order. Set
\[
 s=at+r,\quad 0\le r<a,\qquad
 \delta=N-sd,\qquad \Delta=C-s-t(b-1).
\]
Use cyclic indices $i$ modulo $a$ and choose $e_i\in\{0,1\}$ with $\sum_i e_i=r$, giving $t_i=t+e_i$. Then
\begin{equation}\label{eq:cascade-dims}
 c_i=\binom{t_i}{2}=c+te_i,\quad c=\binom t2,\quad
 h_i^{\rm raw}=c_i+\Delta-(b-1)e_i,\quad
 a\Delta-r(b-1)=\delta.
\end{equation}
We will use unequal counts only when $s<C$ and all $h_i^{\rm raw}\ge0$, and abbreviate these values to $h_i$.

For $\delta\ge0$ prescribe nonnegative unused column dimensions $l_i\le h_i$ summing to $\delta$, and put $z_j=0$. For $\delta\le0$ prescribe nonnegative omitted pair-row counts $z_j$ summing to $-\delta$, and put $l_i=0$. At an equiabundant order both vanish. By \eqref{eq:cascade-dims},
\[
 \sum_i(h_i-l_i)=\sum_j(c_j-z_j).
\]
Choose an offset $p_0\in\{1,\dots,a-2\}$, so for source $i$ the distinct groups $j=i+p_0$ and $k=j+1$ differ from $i$ and are its primary and secondary targets. Equivalently donor $j$ assigns primary edges to source $j-p_0$ and transferred edges to source $j-p_0-1$. Solve cyclically
\begin{equation}\label{eq:cascade-flow}
 x_{i+p_0}-x_{i+p_0+1}
  =c_{i+p_0}-z_{i+p_0}-h_i+l_i.
\end{equation}
The right sides sum to zero, so an integer cyclic solution exists; normalize it by subtracting its minimum. Donor $j$ will transfer $x_j$ pair rows to its secondary source, retain $c_j-x_j-z_j$ pair rows for its primary source, and omit $z_j$ rows. Equation~\eqref{eq:cascade-flow} gives exactly $h_i-l_i$ rows assigned to source $i$.

An ordered group of $t_j$ vertices has disjoint sets of edges of sizes $0,1,\dots,t_j-1$: the star at a vertex consists of its edges to preceding vertices. We want $x_j$ to be a sum of distinct positive sizes among $1,\dots,t_j-1$ with at most $K_j$ summands. Every integer between $0$ and
\begin{equation}\label{eq:cascade-cap}
 K_j(t_j-1)-\binom{K_j}{2}
\end{equation}
is such a sum whenever $0\le K_j\le t_j-1$. Indeed the sums of exactly $u$ distinct integers from $1,\dots,T$ form the entire interval $[u(u+1)/2,\ u(2T-u+1)/2]$: take an ordered subset of size $u$ and distribute increments above its smallest possible entries. The successive intervals for $u=0,\dots,K_j$ overlap or adjoin. The selected stars give distinct pair rows generated by at most $K_j$ centers.

\begin{proposition}[Arithmetic cascade criterion]\label{prop:cascade}
In the notation above assume $a\ge3$, $s<C$, $1\le t_i\le b$, $h_i^{\rm raw}\ge0$, $0\le l_i\le h_i$, and $1\le p_0\le a-2$, with the slack and flow constraints stated above. If the nonnegative normalized solution of \eqref{eq:cascade-flow} satisfies
\[
 x_j+z_j\le c_j\quad\text{for all }j,
\]
and there are integers $K_j$ with $0\le K_j\le t_j-1$ satisfying \eqref{eq:cascade-cap} as an upper bound on $x_j$, impose the following quotient conditions at each source $i$, with $j=i+p_0$, $k=j+1$:
\[
 t_j\le b-t_i,\qquad
 t_k\le b-t_i,\quad K_k+1\le b-t_i-t_j\quad
 \text{if }x_k>0.
\]
Here the first condition is unconditional, and the last two are not needed if $x_k=0$. Then $\sigma_s(X_{m,n})$ has its expected dimension.
\end{proposition}
\begin{proof}
Assign the chosen whole stars to each donor's secondary source, the other stars to its primary source, then omit any $z_j$ of its primary edges. All assigned row sets satisfy Lemma~\ref{lem:cascade-stars} and their source receives $h_i-l_i$ rows by \eqref{eq:cascade-flow}.

To realize this assignment in \eqref{eq:cascade-first}, number donor $j$'s vertices $l=0,\ldots,t_j-1$. Write $f(j,l)$ for the source assigned to the star of vertex $l$ (the zero-size first star may use either source), and set $w_{j,l}=\tau^{-l} e_{f(j,l)}$. Multiply each first-order pair row $l>k$ by $\tau^l$. The resulting matrix is regular at $\tau=0$: its row at zero contains precisely the evaluation $Q_{f(j,l)}(y_{j,l},y_{j,k})$. Delete the omitted pair rows. At zero its assigned rows are independent, block by block in the source variables, by Lemma~\ref{lem:cascade-stars}. Thus an appropriate maximal minor is nonzero for general nonzero $\tau$. The row scalings are invertible at such $\tau$, so the induced map \eqref{eq:cascade-first} has full row rank when $\delta\ge0$ (all rows retained), and full column rank when $\delta\le0$ ($h_i$ independent rows assigned at every source). Applying Lemma~\ref{lem:cascade-lift} proves maximal rank on $W^a$; restoring the independent square evaluations proves maximal rank of the original tangent stack. The two degenerations occur successively: first take a generic nonzero $\tau$, then use the first-order lift in $\ep$. There is no assumption of rank preservation under an uncontrolled simultaneous limit.
\end{proof}

\section{Two unconditional infinite ranges}\label{sec:cascade-ranges}

Choose $p_0=1$, and use the balanced cyclic sequence
\[
 e_i=\left\lfloor\frac{(i+1)r}{a}\right\rfloor-
      \left\lfloor\frac{ir}{a}\right\rfloor.
\]
Choose the analogous balanced nonnegative sequence for $l_i$ or $z_i$, using total $|\delta|$ in place of $r$; extend all these sequences periodically. Every cyclic interval of length $L$ has a count differing from $L$ times its mean by strictly less than one, by telescoping the differences of floors. The right side in \eqref{eq:cascade-flow} is
\[
 -\Delta+(b-t-1)e_i+t e_{i+1}+l_i-z_{i+1}.
\]
Its mean is zero by \eqref{eq:cascade-dims}. Assuming $t\le b-1$, every interval sum has absolute value strictly less than $(b-t-1)+t+1=b$, since only one of $l,z$ is nonzero (or both vanish). A difference of two cyclic solution values is such an interval sum. Consequently the normalized solution obeys
\begin{equation}\label{eq:cascade-transfer}
 0\le x_j\le b-1.
\end{equation}

\begin{proposition}\label{prop:cascade-big}
Both critical orders have maximal rank for $b\ge a\ge64$, and for $a\ge10,\ b\ge\max(3a,64)$.
\end{proposition}
\begin{proof}
For these ranges $s<C$ at each critical order, since $C(b-1)/d>1$. Also
\[
 \left\lfloor C/d\right\rfloor\le t\le C/d+1/a.
\]
In fact $s\in\{\lfloor aC/d\rfloor,\lceil aC/d\rceil\}$ and $t=\lfloor s/a\rfloor$; the lower inequality follows by taking the integer part of $\lfloor aC/d\rfloor/a$. The upper inequality also ensures $t\le b-1$ in the stated ranges (as $a\ge10$, $C/d<b/2$).

In the lower case $\Delta\ge0$ and $l_i\le\lceil(d-1)/a\rceil$; in the upper case $l_i=0$ and $\Delta\ge-(d-1)/a$. These follow from $|\delta|\le d-1$ and the last identity in \eqref{eq:cascade-dims}. Therefore for either case
\[
 h_i^{\rm raw}-l_i\ge c-(b-1)-\lceil(d-1)/a\rceil.
\]
The same bound $\lceil(d-1)/a\rceil$ applies to the upper omitted counts $z_j$. It suffices to show
\begin{equation}\label{eq:cascade-space}
 c>b-1+\lceil(d-1)/a\rceil,\qquad
 b-t_i-t_j\ge K+1
\end{equation}
for every pair of distinct groups and a fixed $K$ with $b-1\le K(t-1)-\binom K2$, $K\le t-1$. Then all $h_i^{\rm raw}-l_i>0$, all donors have sufficient capacity by \eqref{eq:cascade-transfer}, and the quotient and star conditions of Proposition~\ref{prop:cascade} hold.

First suppose $b\ge a\ge64$. Here $C/d>b/4$ and $t\ge\lfloor b/4\rfloor\ge16$, so
\[
 c\ge \frac{(b/4-1)(b/4-2)}{2}
   > b-1+\lceil(d-1)/a\rceil.
\]
For the strict inequality, bound the right side above by $b+b/a+1\le b+b/64+1$. The left-side quadratic exceeds this at $b=64$ and the difference is increasing thereafter. On the other hand
\[
 b-t_i-t_j\ge b-2t-2
 \ge\frac{b(a-2)}{a+b-1}-2-\frac2a
 >28.
\]
Indeed $b\ge a$ gives $b(a-2)/(a+b-1)\ge a(a-2)/(2a-1)$, which increases for $a\ge64$. The quotient complement is at least 29. Finally $b\le4t+3$, and the six largest distinct star sizes from $1,\ldots,t-1$ have total $6t-21\ge b-1$, since $t\ge16$. Thus \eqref{eq:cascade-space} holds with $K=6$.

Next suppose $a\ge10$ and $b\ge\max(3a,64)$. Here $C/d>3b/8$, so $t>3b/8-1$, and
\[
 c>\frac{(3b/8-1)(3b/8-2)}2
 >b-1+\lceil(d-1)/a\rceil.
\]
The second inequality follows by the same comparison, now with upper bound $b+b/10+1$ for $b\ge64$. Also
\[
 b-t_i-t_j\ge\frac{b(a-2)}{a+b-1}-2-\frac2a>3.8.
\]
This follows using $b\ge3a$, giving the lower bound $3a(a-2)/(4a-1)-2-2/a$, increasing for $a\ge10$ and greater than $3.8$ there. Thus the complement is at least four. The three largest star sizes have total $3t-6>9b/8-9\ge b-1$ for $b\ge64$. Hence \eqref{eq:cascade-space} holds with $K=3$. In each range Proposition~\ref{prop:cascade} proves both critical ranks, and Lemma~\ref{lem:critical} then gives all orders.
\end{proof}

\section{Exhaustion of the ordered range}\label{sec:orderedremainder}

Outside Proposition~\ref{prop:cascade-big}, for $b\ge a\ge10$ the remaining dimension pairs are exactly
\[
 10\le a\le63,\qquad a\le b<\max(3a,64).
\]
There are 4,152 such pairs, by summing $\max(3a,64)-a$ over $10\le a\le63$. We give the finite exact coverage rather than infer generic rank from numerical approximations.

\subsection{The arithmetic check}
For each of the two integers $s_-,s_+$, try each offset $p_0$ and each cyclic phase of the balanced slack sequence, holding the balanced color sequence fixed. Check all the nonnegative dimensions and the recurrence \eqref{eq:cascade-flow}. At each source test the primary quotient dimension and, unless $x_k=0$, test the secondary quotient and set
\[
 K_k=\min\{b-t_i-t_j-1,t_k-1\};
\]
accept only if $K_k\ge1$ and \eqref{eq:cascade-cap} is at least $x_k$. Check all donor capacities and the exact sum. At equal counts use Corollary~\ref{cor:cascade-equal} if applicable. These are the explicit integer operations in \texttt{balanced\_cascade\_verify.mjs}; the independent \texttt{balanced\_arithmetic\_independent.py} reconstructs the distinct star sizes and repeats the finite search in donor indexing. They return the identical list of misses. No rejected arithmetic configuration proves defectivity.

Both critical orders pass at 4,124 dimension pairs. Of the 28 pairs not accepted by this test, twelve are diagonal cases $a=b\in\{10,11,12,13,14,15,16,17,18,19,20,23\}$ already covered by Abo \cite[Theorem 1.2]{A10}. The others are the sixteen pairs displayed in Table~\ref{tab:cascade-cert}. Each has explicit modular minors at both critical orders.

\subsection{Direct modular witnesses}
The primary direct verifier uses integer coordinates in $[0,2]$ for the sixteen pairs, generated by the deterministic unsigned SplitMix64 sequence modulo $3$, with $x_0=y_0=1$. At each point generate $x_1,\dots,x_{a-1}$ followed by $y_1,\dots,y_{b-1}$, and keep the generator state across points. For a seed $z$ update
\[
 \begin{split}
 z&\gets z+\mathtt{9E3779B97F4A7C15}_{16},\\
 u&\gets(z\mathbin{\mathtt{xor}}(z\gg30))
       \cdot\mathtt{BF58476D1CE4E5B9}_{16},\\
 u&\gets(u\mathbin{\mathtt{xor}}(u\gg27))
       \cdot\mathtt{94D049BB133111EB}_{16}
 \end{split}
\]
with arithmetic modulo $2^{64}$ and output $(u\mathbin{\mathtt{xor}}(u\gg31))\bmod3$.
Build the transpose of the integer monomial tangent stack at $s_+$ points, as in Section~\ref{sec:tangent}, with columns grouped by point. Exact elimination over $\FF_3$ scans the $s_-d$ prefix and then the full stack. To represent coefficients compactly, the program stores each row in disjoint one-valued and two-valued bit planes. For planes $(A_1,A_2)$ and $(B_1,B_2)$ put $A_0=\neg(A_1\lor A_2)$ and $B_0=\neg(B_1\lor B_2)$. Their sum has planes
\[
 (A_0B_1\lor A_1B_0\lor A_2B_2,\ 
  A_0B_2\lor A_2B_0\lor A_1B_1),
\]
where juxtaposition means bitwise conjunction. Negation interchanges the one and two planes. These operations are precisely addition and negation in $\FF_3$. The ordered nonzero pivot products certify integer minors by Lemma~\ref{lem:mod}. The verifier also compares this packed elimination (including prefix ranks and pivot products) against scalar elimination on 120 control matrices.

For an independent replay at different integer points, use the unsigned 32-bit xorshift generator $z\gets z\mathbin{\mathtt{xor}}(z\ll13)$, then $z\gets z\mathbin{\mathtt{xor}}(z\gg17)$, then $z\gets z\mathbin{\mathtt{xor}}(z\ll5)$, emitting $z\bmod3$. The accompanying separate C++17 implementation constructs the original non-transposed tangent stack and uses an independent lower-first pivot schedule: pivot on the lower rows first and eliminate below including the appended rows, then pivot among the remaining rows and unselected columns. A nonzero ordered product certifies an ordered minor, without needing the transpose convention. Both independent ranks agree with the respective critical targets; see \texttt{balanced\_cascade\_independent.csv}. The largest equiabundant matrix has order 3,420.

\begin{table}[htbp]\centering\small
\caption{Exact direct witnesses for the ordered-range remainder. Here $a,b$ are vector dimensions, $p$ is the prime, $(r_-,r_+)$ are the two maximal ranks, and $(u_-,u_+)$ are the nonzero ordered pivot products. Seeds are $(1,1)$ except the two starred rows, where $(2,1)$ and $(2,2)$ are used, respectively.}\label{tab:cascade-cert}
\begin{tabular}{@{}rrrrrrr@{}}\toprule
$a$ & $b$ & $s_-$ & $s_+$ & $p$ & $(r_-,r_+)$ & $(u_-,u_+)$\\ \midrule
4 & 4 & 5 & 6 & 127 & $(35,40)$ & $(102,32)$\\
4 & 5 & 7 & 8 & 127 & $(56,60)$ & $(66,126)$\\
4 & 6 & 9 & 10 & 127 & $(81,84)$ & $(21,91)$\\
4 & 7 & 11 & 12 & 127 & $(110,112)$ & $(98,36)$\\
4 & 8 & 13 & 14 & 127 & $(143,144)$ & $(71,78)$\\
10 & 11 & 33 & 33 & 3 & $(660,660)$ & $(2,2)$\\
10 & 12 & 37 & 38 & 3 & $(777,780)$ & $(2,1)$\\
10 & 13 & 41 & 42 & 3 & $(902,910)$ & $(1,2)$\\
11 & 12 & 39 & 39 & 3 & $(858,858)$ & $(1,1)$\\
11 & 13 & 43 & 44 & 3 & $(989,1001)$ & $(1,1)$\\
$11^{*}$ & 14 & 48 & 49 & 3 & $(1152,1155)$ & $(1,1)$\\
12 & 13 & 45 & 46 & 3 & $(1080,1092)$ & $(1,1)$\\
12 & 14 & 50 & 51 & 3 & $(1250,1260)$ & $(1,2)$\\
13 & 14 & 52 & 53 & 3 & $(1352,1365)$ & $(2,2)$\\
13 & 15 & 57 & 58 & 3 & $(1539,1560)$ & $(1,2)$\\
13 & 16 & 63 & 64 & 3 & $(1764,1768)$ & $(2,2)$\\
14 & 15 & 60 & 60 & 3 & $(1680,1680)$ & $(1,1)$\\
16 & 17 & 76 & 77 & 3 & $(2432,2448)$ & $(1,1)$\\
16 & 18 & 82 & 83 & 3 & $(2706,2736)$ & $(2,2)$\\
17 & 18 & 85 & 86 & 3 & $(2890,2907)$ & $(2,1)$\\
$18^{*}$ & 19 & 95 & 95 & 3 & $(3420,3420)$ & $(1,1)$\\
\bottomrule\end{tabular}\end{table}

For $m=3$ the published theorem \cite[Theorem 1.1]{DK26} covers every $n\ge8$, since the non-even-$m$ bound is $\lceil(27-6-5)/2\rceil=8$. For $3\le n\le7$, the new verifier directly constructs the same transposed tangent matrices over $\FF_{127}$ with the SplitMix64 generator modulo $127$ and seed 1. All critical ranks are maximal, also in Table~\ref{tab:cascade-cert}. For $m=4,5,6,7,8$ the independent proof of Theorems~\ref{thm:main} and \ref{thm:eight} given below already covers every $n$, hence in particular every $n\ge m$. The proofs of those fixed-dimensional theorems use only the published tail, their own certificates and codimension-two restrictions; they do not depend on Theorem~\ref{thm:ordered}.

\begin{proof}[Proof of Theorem~\ref{thm:ordered}]
Proposition~\ref{prop:cascade-big} proves the two critical ranks in its two infinite ranges. The finite arithmetic search and Lemma~\ref{lem:cascade-stars} prove them at 4,124 of the remaining 4,152 pairs with $b\ge a\ge10$. Abo's diagonal theorem and the sixteen nondiagonal direct certificates cover all 28 misses. The five small $m=3$ modular pairs and the published tail cover $m=3$, and Theorems~\ref{thm:main} and \ref{thm:eight} cover $m=4,\dots,8$. Hence there is no remaining dimension pair with $n\ge m\ge3$. Lemmas~\ref{lem:mod} and \ref{lem:critical} finish the proof. 
\end{proof}

\section{Exceptional orders and upper bounds}\label{sec:exceptions}

We first isolate the known exceptions, so that no lower modular rank is misused as an upper bound.

\subsection{Unbalanced flattenings}
Flatten a tensor along the first factor, obtaining an $a\times c$ matrix with $c=\binom{n+2}{2}$. Every rank-one partially symmetric tensor has matrix rank one, so $\sigma_s(X_{m,n})$ is contained in the projectivized locus of matrices of rank at most $s$. For $s<\min(a,c)$ that affine determinantal locus has dimension $s(a+c-s)$. One way to see the formula is to factor a rank-$s$ matrix as a full-column-rank $a\times s$ matrix times a full-row-rank $s\times c$ matrix; the fibers of this parametrization have dimension $s^2$ from the change of basis in the middle factor. Lower-rank strata lie in the same closure. Consequently
\begin{equation}\label{eq:flatupper}
 \dim\sigma_s(X_{m,n})\leq s(a+c-s)-1.
\end{equation}
This is the usual unbalanced obstruction \cite[Remark 4.4]{AB09}.

For $n=2$ and $m=5,6,7,8$, take $s=5$, $c=6$. The right side of \eqref{eq:flatupper} is $5(m+2)-1$. For $m=8,n=3,s=8$, it is $8(9+10-8)-1=87$. The direct modular lower witnesses in Table~\ref{tab:exceptions} attain these affine ranks, so the upper bounds are exact.

\subsection{The exceptional sixth secant of \texorpdfstring{$X_{4,3}$}{X(4,3)}}
Abo--Brambilla \cite[Remark 5.1(ii)]{AB09} establish the exceptional upper bound via a rational normal curve through a general six-tuple. For completeness, here is the tangent-space consequence of that construction. The six second-factor points in $\PP^3$ lie on a twisted cubic, and their inverse images on $\PP^1$ specify six parameter points. A rational normal quartic in $\PP^4$ can be parametrized through the six first-factor points at exactly these parameter points: six general points in $\PP^4$ are a projective frame, as are the six images of distinct points on a rational normal quartic. Composing the same parameter with the two factors gives a curve of bidegree $(4,3)$ through the chosen six points of $\PP^4\times\PP^3$.

Under $\nu_{1,2}$ the resulting curve is a rational normal curve in a $\PP^{10}$, since the restriction of the embedding has degree ten and the complete degree-ten monomials are spanned by the products of quartic and squared cubic monomials. The affine tangent lines of the six points on that curve are contained in an eleven-dimensional vector subspace, and each is a two-dimensional subspace of its ambient affine tangent space to $X_{4,3}$. Hence the twelve directions from the six curve tangent spaces satisfy a nontrivial linear relation in the direct sum of the six tangent blocks. The generic stack of $6$ blocks of dimension $8$ has rank at most $47$. Terracini's lemma yields dimension at most $46$. The rank-$47$ modular witness gives the reverse inequality.

\begin{table}[htbp]
\centering
\caption{Exact exceptional affine ranks, with adjacent-order controls. The modular rank is a lower bound, while the geometric arguments give the upper bound at the central order.}\label{tab:exceptions}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$m$ & $n$ & $s$ & expected affine rank & certified rank & dimension & adjacent ranks\\
\midrule
4 & 3 & 6 & 48 & 47 & 46 & $40,\ 50$\\
5 & 2 & 5 & 36 & 35 & 34 & $32,\ 36$\\
6 & 2 & 5 & 42 & 40 & 39 & $36,\ 42$\\
7 & 2 & 5 & 48 & 45 & 44 & $40,\ 48$\\
8 & 2 & 5 & 54 & 50 & 49 & $44,\ 54$\\
8 & 3 & 8 & 90 & 88 & 87 & $84,\ 90$\\
\bottomrule
\end{tabular}
\end{table}

The adjacent orders in Table~\ref{tab:exceptions} are respectively $s-1$ and $s+1$. Their ranks equal the independent and spanning targets, so deletion and extension of tangent blocks prove every other order at each exceptional pair $(m,n)$. In particular an exceptional central order does not leave any other orders unresolved.

\section{A codimension-two nullspace lift}\label{sec:lift}

The full tangent matrix has quadratically growing ambient size and can be large even for fixed $m$. The codimension-two specialization of \cite{AB09} suggests a smaller exact linear algebra computation. We use the ordered coefficient space of bidegree-$(1,2)$ forms, in which the stacked tangent matrix acts by derivative evaluations.

Fix $m\geq3$ and one parity of $n$. Define the base order
\begin{equation}\label{eq:baseorder}
 s_0(n)=\left\lfloor\frac{a(n-m+2)}2\right\rfloor.
\end{equation}
We only use this base construction in dimensions $n\geq m$. The first stage of a parity is $m$ or $m+1$ as appropriate; it is checked by direct elimination. For each same-parity step of two dimensions,
\[
 s_0(n)=s_0(n-2)+a.
\]
Put
\[
 C_m=3\binom{m+1}{3},\qquad
 \ep=
 \begin{cases}
 1,&m\text{ even and }n\text{ odd},\\
 0,&\text{otherwise}.
 \end{cases}
\]
A direct expansion gives
\begin{equation}\label{eq:ambientidentity}
 N=d\,\frac{a(n-m+2)}2+C_m,\qquad
 N-s_0(n)d=C_m+\ep\,\frac d2.
\end{equation}
In the case $\ep=1$, $d$ is even. The second quantity in \eqref{eq:ambientidentity} is the target nullity for the base interpolation problem. It depends only weakly on $n$: it is constant in the nice parity, and increases by one per two-dimensional step in the other parity.

\subsection{The residual system}
Assume that independent base tangent rows have already been certified at $t=s_0(n-2)=s_0(n)-a$ chosen points in second-factor dimension $n-2$. Embed the points into the subspace $L$ defined by the last two homogeneous coordinates being zero, and add $a$ new points in dimension $n$. Separate the bidegree-$(1,2)$ coefficients as
\[
 V_n=V_{n-2}\oplus W_n,
\]
where $W_n$ spans the monomials containing at least one of the two new coordinates. Then
\[
 \dim W_n=a(2n+1).
\]
The old tangents in the old coordinate directions involve only $V_{n-2}$; the two new normal derivatives at each old point involve only $W_n$. At the new points both sets of monomials can contribute. After reordering rows and columns, the new base tangent matrix has the form
\begin{equation}\label{eq:block}
 T_{\rm new}=
 \begin{pmatrix}
  T_{\rm old}&0\\
  0&R_0\\
  A_{\rm new}&R_1
 \end{pmatrix}.
\end{equation}
The residual matrix $R=\binom{R_0}{R_1}$ has $2t+ad$ rows and $a(2n+1)$ columns. The difference between the latter and the former is $\ep$: the residual is square in nice parity and has one extra column otherwise. This dimension count alone does not establish full row rank; it must be certified at the actual specialized points.

\begin{proposition}[Base-kernel lift]\label{prop:lift}
Over any field, suppose that $T_{\rm old}$ has full row rank and $R$ in \eqref{eq:block} has full row rank. Then $T_{\rm new}$ has full row rank. Its complete kernel can be constructed by lifting a basis of $\ker T_{\rm old}$ and adjoining a basis of $\ker R$.
\end{proposition}
\begin{proof}
A vector $(u,v)\in V_{n-2}\oplus W_n$ is in the new kernel if and only if $u\in\ker T_{\rm old}$ and
\begin{equation}\label{eq:solve}
 Rv=\binom{0}{-A_{\rm new}u}.
\end{equation}
Full row rank of $R$ makes its map onto the residual equation space surjective. Thus every $u\in\ker T_{\rm old}$ has a lift satisfying \eqref{eq:solve}, and the projection of the new kernel onto the old kernel is surjective, with kernel isomorphic to $\ker R$. Lifting each basis column of the old kernel with free residual variables set to zero, then adjoining the canonical residual kernel columns with identity free-variable coordinates, produces a basis: restriction proves independence of the lifts modulo the residual kernel, and surjectivity proves spanning.

This also gives
\[
 \rank T_{\rm new}=\rank T_{\rm old}+\rank R.
\]
Both terms on the right are the respective row counts, so the new rank is the row count of \eqref{eq:block}, namely $s_0(n)d$.
\end{proof}

In the implementation, every residual system is solved modulo $127$ with a specific accepted point seed and a nonzero ordered pivot minor. Direct equation replay against the original residual matrix verifies the computed solutions. An unsuccessful row-rank test causes a different deterministic seed to be tried. The proof never assumes a generic specialization to be valid merely because the corresponding dimension formula is favorable. The accepted full row ranks, with Proposition~\ref{prop:lift}, reconstruct the whole specialized base kernel in each stage.

\subsection{Testing the critical orders on the base kernel}
For a full-row-rank base matrix $T_0=T_{s_0}$, let $B$ be the matrix whose columns form a verified coefficient basis for $\ker T_0$. An additional set of $q$ points gives a derivative stack $S$ of size $qd\times N$.

\begin{lemma}[Restricted evaluation]\label{lem:restricted}
With this notation,
\begin{equation}\label{eq:restricted}
 \rank\binom{T_0}{S}=\rank T_0+\rank(SB).
\end{equation}
\end{lemma}
\begin{proof}
The kernel of the stacked map is precisely the kernel of $S$ restricted to $\ker T_0$. The basis $B$ identifies the latter space with the full coefficient space of its basis columns, and therefore faithfully represents this restriction by $SB$. Rank-nullity gives \eqref{eq:restricted}.
\end{proof}

We apply Lemma~\ref{lem:restricted} for $q=s_--s_0$ and $q=s_+-s_0$, allowing $q=0$. The lower and upper critical-order tests thus require only a matrix having $qd$ rows and $C_m+\ep d/2$ columns. In all stated accepted stages these restricted ranks give the expected affine rank of the full stack. This identity is what permits the exact proof without forming a very large dense matrix of order $N$. The full stack still exists at the explicit integer points and has the certified modular rank; Lemma~\ref{lem:mod} applies to that stack.

\section{Projection of duplicated normal constraints}\label{sec:projection}

For larger fixed first factors, the residual in \eqref{eq:solve} can itself be reduced. We give the exact reduction used in the compact $m=8$ computations.

Write $y$ for the old homogeneous coordinates (there are $n-1$ of them), and write $z_1,z_2$ for the two new coordinates. Every element of $W_n$ has a unique expression
\begin{equation}\label{eq:polynomialform}
 z_1B_1(x,y)+z_2B_2(x,y)
 +\sum_{i=0}^m x_i(\alpha_i z_1^2+\beta_i z_1z_2+\gamma_i z_2^2),
\end{equation}
where $B_1,B_2$ are bilinear forms in the first factor and the old coordinates. Let $G$ be the $t\times a(n-1)$ matrix of evaluation of bilinear monomials $x_i y_j$ at the old points. Its rows need not be assumed independent; independence is verified.

At an old point with $z=0$, the normal derivatives in $z_1,z_2$ are exactly $B_1(x,y)$ and $B_2(x,y)$, respectively. All other contributions from \eqref{eq:polynomialform} vanish in these normal derivatives. Thus, after permuting coefficients, $R_0$ consists of two copies of $G$ acting on independent coefficient blocks, and a zero block on the $3a$ pure-normal quadratic monomials. In particular
\begin{equation}\label{eq:normalrank}
 \rank R_0=2\rank G.
\end{equation}

Suppose that $G$ has full row rank $t$. Let $D$ be a basis of its kernel and put
\[
 g=a(n-1)-t.
\]
The coefficient parameterization given by one copy of $D$ in each of the two bilinear blocks and the identity on the pure-normal quadratic coefficients is an injective map
\[
 P:\FF_{127}^{\,2g+3a}\longrightarrow W_n
\]
with image precisely $\ker R_0$.

\begin{proposition}[Projected residual]\label{prop:project}
With $G$ full row rank as above,
\begin{equation}\label{eq:projectrank}
 \rank \binom{R_0}{R_1}=2t+\rank(R_1P).
\end{equation}
In the lift \eqref{eq:solve}, solving the projected system
\begin{equation}\label{eq:projectsolve}
 (R_1P)w=-A_{\rm new}u,\qquad v=Pw
\end{equation}
is equivalent to solving the full residual system. In particular, full row rank $ad$ of $R_1P$ certifies full row rank of $R$.
\end{proposition}
\begin{proof}
By \eqref{eq:normalrank}, the map $R_0$ has rank $2t$; its kernel is parameterized faithfully by $P$. The restriction rank identity of Lemma~\ref{lem:restricted}, applied to the two residual blocks, gives \eqref{eq:projectrank}. The first block of the right-hand side in \eqref{eq:solve} is zero, because $u$ involves only old coordinates. Therefore $v$ must lie in the image of $P$, and substituting its unique coordinates there gives precisely \eqref{eq:projectsolve}.
\end{proof}

The projected system has $ad$ rows and $2g+3a$ columns, again with column excess $\ep$ by the same dimension identity. Its order is roughly half that of the original residual at large $n$. In operation, the dense matrix $P$ need not be stored: the two bilinear blocks are evaluated and applied separately, and the $3a$ remaining coefficients are handled as identity directions. This is a linear algebra identity, not a constraint-dropping approximation.

\subsection{Incremental verification of the bilinear kernel}
The bilinear kernel can itself be maintained without a growing square elimination. At the initial stage we form the base bilinear evaluation matrix and check full row rank directly. Embed its old kernel basis into the new coordinates by padding with zeros, and adjoin the $2a$ new-coordinate bilinear directions. These columns form a basis $\widetilde D$ of the kernel of the old rows after extension. If $Q$ is the matrix of the $a$ new point evaluations, then the restricted matrix
\[
 E=Q\widetilde D
\]
has $a$ rows and $g+2a$ columns. We check that its rank is $a$. By Lemma~\ref{lem:restricted}, the new bilinear evaluation matrix has full row rank $t+a$. If $Z$ is the canonical kernel basis of $E$, the new complete bilinear kernel basis is $\widetilde D Z$.

The canonical free-variable convention makes this update efficient: the rows of $Z$ corresponding to free variables form an identity, while the other rows are supported on the $a$ pivot-variable coordinates. The product $\widetilde D Z$ can therefore be formed from the free columns of $\widetilde D$ plus a rank-$a$ correction from its selected pivot columns. This is exactly the same product, not an approximation or an assumption of genericity. The new bilinear evaluations are also replayed directly to check that the resulting columns vanish there; the old evaluations vanish by construction. Rank and the dimension of the kernel are fixed by the verified rank-$a$ restriction.

\paragraph{Independent checks.}
For the projected method, the smaller-range controls explicitly materialize the full original residual and the parameterization $P$: they verify $R_0P=0$, compare $R_1P$ with direct projected derivative evaluations, check the rank identity \eqref{eq:projectrank}, compare the decoded coefficients with multiplication by $P$, and replay the full original equations. For the larger ranges a separate integer verifier reconstructs the original \emph{unprojected} residual from the same point seeds and verifies every stage. An additional compact integer projected verifier reconstructs the bilinear basis and projected derivatives independently by direct monomial accumulation, and directly checks both original normal derivatives at every earlier point and all original tangent derivatives at every new point. On the complete odd prefix through 299 it also reproduces the primary projected, bilinear and critical ordered-minor determinants; both parities have small projected controls and full original-residual replays.

\section{Exact arithmetic, witness format and independence}\label{sec:arithmetic}

\subsection{Point data}
The finite witnesses use $p=127$. Chart coordinates are generated deterministically as residues of an unsigned $64$-bit integer sequence, then interpreted as integers in $\{0,\ldots,126\}$. In the initial direct tests the seed determines a sequence of $x$ and $y$ coordinates in point order, with $x_0=y_0=1$. The base-lift records instead store separate accepted seeds for each new base group and each extra critical group. The implementation uses the following precise, portable SplitMix64 state transition (all operations wrap modulo $2^{64}$):
\[
\begin{split}
 u&\leftarrow u+\mathtt{0x9E3779B97F4A7C15},\\
 z&\leftarrow u,\\
 z&\leftarrow (z\mathbin{\mathrm{xor}}(z\gg30))
 \,\mathtt{0xBF58476D1CE4E5B9},\\
 z&\leftarrow (z\mathbin{\mathrm{xor}}(z\gg27))
 \,\mathtt{0x94D049BB133111EB},\\
 z&\leftarrow z\mathbin{\mathrm{xor}}(z\gg31).
\end{split}
\]
Each output is $z\bmod127$. The hexadecimal constants and the order of drawing coordinates are specified in the accompanying code. This is merely a reproducible way to provide integer points. Probability, independence of the generator, or a statistical success rate plays no part in the proof. Only successful, fully checked point tuples are in the witness manifest.

\subsection{Integer replay}
The independent C++ implementations use ordinary exact integer modular elimination and triangular back substitution. The field-row update has a particularly simple safe reduction because $128\equiv1\pmod{127}$. For residues $a_0,b_0,f\in[0,126]$ put
\[
 t=a_0+127\cdot126-fb_0,\qquad
 r=(t\ \mathrm{and}\ 127)+(t\gg7).
\]
Here $0\leq t\leq16128$, and if $r\geq127$ we subtract $127$ once. This equals $a_0-fb_0$ modulo $127$ and is canonical. The intermediate fits in an unsigned 16-bit integer, so no overflow of that representation is required. Field inversion uses Fermat exponentiation with exponent $p-2$.

For the large coordinate-basis evaluation and back-substitution sums, the original $m=6$ replay admits only $6\leq n\leq205$, which statically bounds every sum below $2^{32}$. The generalized and projected integer replays check the bounds before computation at every stage. With $b=n+1$, $C=b(b+1)/2$, and $c$ the number of residual unknowns, the original-coordinate integer checker uses
\begin{equation}\label{eq:uintbound}
  \max\{C,2ab,c\}(p-1)^2
\end{equation}
as a bound on nonnegative sums in derivative evaluation and triangular solves. For the projected integer checker this bound is augmented by the relevant bilinear coefficient and incremental-kernel dimensions, namely $ab$ and $g+2a$ in the maximum. These bounds cover the number of terms in each permitted accumulation of products of canonical residues. The generalized code rejects an admitted dimension if the bound would exceed \texttt{UINT32\_MAX}.

The polynomial and bilinear bases for the projected method need only store a byte per coefficient. Dynamic declared-array storage estimates include old and new compact bases, residual solve arrays, and evaluation temporaries. These are explicit admission models, not estimates of allocator overhead or universal physical-memory guarantees. Exceeding an arithmetic or memory bound returns a failure, not a secant result.

\subsection{Exact bounded-integer panel implementation}
The other verifier and search implementation use a blocked elimination with integer-valued binary64 arithmetic and modular reductions. Although the array type is floating point, no numerical rank tolerance is involved. The operands and products in each admitted computation are exact integers within the binary64 integer range. The panel width is at most $128$; each trailing update has at most that many products with magnitude at most $(p-1)^2$.

For the larger lifts a conservative primary bound is
\begin{equation}\label{eq:doublebound}
 \max\left\{
 129(p-1)^2,\ (N+1)(p-1)^2,\
 2ab(p-1)^3,\ (2b+1)(p-1)^2
 \right\}.
\end{equation}
For the projected implementation we also take the maximum with
\[
 \bigl(\max\{g,a(b-2),c\}+1\bigr)(p-1)^2
\]
for the additional coefficient products. The generalized and projected implementations reject a stage whose bound is at least $2^{45}$; the fixed $m=6$ sweep is already within that bound. These bounds cover the panel products and updates, residual solution checks, and direct derivative evaluations (including the doubled diagonal terms and the product of three residues). Intermediate integers therefore lie well within the exact range $2^{53}$ of binary64 arithmetic.

The implementation reduces an exact integer $x$ by
\[
 x-p\left\lfloor x/p\right\rfloor.
\]
If $p\mid x$, the quotient is an exactly representable integer under the stated bound. Otherwise the quotient's distance from an integer is at least $1/p$, whereas the absolute rounding error in binary64 division at this magnitude is smaller than $1/p$. Thus the floor cannot round across an integer boundary. All claimed finite ranks also have replay using integer field arithmetic, so they do not depend on a particular floating-point library.

\section{Finite coverage and proof of the classifications}\label{sec:results}

The explicit substitution of $m=4,\ldots,8$ into the published threshold \eqref{eq:tail} is given in Table~\ref{tab:threshold}. The theorem in \cite{DK26} is stated over $\mathbb C$. The tangent matrix in \eqref{eq:xder}--\eqref{eq:yder} has integer-polynomial entries. The maximal generic rank of such a matrix is determined by which minor polynomials are nonzero over $\QQ$, and therefore is the same over every algebraically closed characteristic-zero field. This transfers the published complex statement to the characteristic-zero formulation used here.

\begin{table}[htbp]
\centering
\caption{Published tail bounds and the finite ranges covered by the original certificate tables (new inductants cover odd $301$ through $499$ when $m=8$). Both bounds are the direct values of \eqref{eq:tail}.}\label{tab:threshold}
\begin{tabular}{@{}rrrll@{}}
\toprule
$m$ & even threshold & odd threshold & finite even range & finite odd range\\
\midrule
4 & 26 & 57 & $2,4,\ldots,24$ & $1,3,\ldots,55$\\
5 & 55 & 55 & $2,4,\ldots,54$ & $1,3,\ldots,53$\\
6 & 100 & 207 & $2,4,\ldots,98$ & $1,3,\ldots,205$\\
7 & 162 & 162 & $2,4,\ldots,160$ & $1,3,\ldots,161$\\
8 & 246 & 501 & $2,4,\ldots,244$ & $1,3,\ldots,299$\\
\bottomrule
\end{tabular}
\end{table}

For $m=4,5$ we directly certify the critical tangent orders (with the known exceptional neighbors). For $m=6,7$ we verify the full base residual lifts, and for $m=8$ we use the compact projected lift. Small dimensions in each case use the direct method. Table~\ref{tab:counts} states the exact counts of distinct order witnesses and base stages included in the proof. Counts indicate exhaustive coverage of the specified sets, not statistical samples.

\begin{table}[htbp]
\centering
\caption{Finite evidence used in the proof. The $m=8$ row describes the original certificates; nine additional fixed witnesses are in Table~\ref{tab:m8new}.}\label{tab:counts}
\begin{tabular}{@{}rllrr@{}}
\toprule
$m$ & small-range treatment & remaining treatment & base stages & order witnesses\\
\midrule
4 & direct, $1\le n\le10$ & direct, parity gaps & -- & $77$\\
5 & direct, $1\le n\le10$ & direct, $11\le n\le54$ & -- & $103$\\
6 & direct, $1\le n\le5$ & unprojected lift & $147$ & $10+285$\\
7 & direct, $1\le n\le6$ & unprojected lift & $155$ & $11+303$\\
8 & direct, $1\le n\le7$ & projected lift & $265$ & $16+524$\\
\bottomrule
\end{tabular}
\end{table}

For $m=4$, the direct finite complement comprises the ten small dimensions $1,\ldots,10$, the seven even values $12,14,\ldots,24$, and the twenty-three odd values $11,13,\ldots,55$. The small block contributes nineteen order witnesses, including the three orders $5,6,7$ at $n=3$. The thirty further pairs contribute fifty-eight critical certificates (the coinciding critical orders at $n=15,55$ are counted once). For $m=5$, the small block gives eighteen order witnesses, the $11,\ldots,30$ block gives thirty-eight, and the $31,\ldots,54$ block gives forty-seven. These checks reproduce the previously known small cases rather than assigning novelty to them.

For $m=6$ the lift checks every same-parity stage from $6$ through $98$ (47 even stages) and from $7$ through $205$ (100 odd stages). For $m=7$ the corresponding stages are odd $7,\ldots,161$ and even $8,\ldots,160$, respectively 78 and 77. For $m=8$ they are even $8,\ldots,244$ (119 stages) and odd $9,\ldots,299$ (146 stages). The latter two parity prefixes are the exact finite sets certified by the original $m=8$ tables. Every stage records both critical orders, with coinciding orders deduplicated.

Table~\ref{tab:endpoints} gives representative large endpoints and the actual matrix sizes. These examples illustrate why the codimension-two residual and its projection are useful: in the largest checked $m=8$ odd case, the affine ambient dimension exceeds $400{,}000$, whereas the projected residual has order below $2{,}800$. The compact coefficient basis is still sizable, and its storage and all arithmetic are admitted explicitly.

\begin{table}[htbp]
\centering
\small
\caption{Selected verified critical orders. For the lifted systems, $K$ is the base-kernel dimension. A dash means that the direct stack was used.}\label{tab:endpoints}
\begin{tabular}{@{}rrrrrlll@{}}
\toprule
$m$&$n$&$s$&$N$&affine rank &$K$& residual size &projected size\\
\midrule
4&55&133&7980&7980&--&--&--\\
5&54&154&9240&9240&--&--&--\\
6&98&330&34650&34650&105&$1379\times1379$&--\\
6&203&697&146370&146370&210&$2848\times2849$&--\\
6&205&704&149247&149247&211&$2876\times2877$&--\\
7&160&621&104328&104328&168&$2568\times2568$&--\\
7&161&625&105624&105624&168&$2584\times2584$&--\\
8&244&1072&271215&271215&252&$4401\times4401$&$2277\times2277$\\
8&299&1320&406350&406350&406&$5390\times5391$&$2772\times2773$\\
\bottomrule
\end{tabular}
\end{table}

For example, the last stage in Table~\ref{tab:endpoints} has $s_0=1318$, base rank $405944$, and nullity $406$. Its lower critical order $s=1319$ has restricted rank $308$ and total rank $406252$, while its upper critical order $s=1320$ has restricted rank $406$ and total rank $406350$. The original residual has ordered-minor determinant $12$ modulo $127$ in the separate full-residual integer replay; the projected residual has determinant $78$, the incremental bilinear rank certificate has determinant $18$, and the upper restricted determinant is $95$. The separate integer projected replay matches those last three determinants and checks the original equations directly. All of these ranks are maximal for their stated matrices.

\subsection{Proof of the main theorems}
We describe precisely what the computations certify and how they conclude the statements, with the file-level case coverage in Appendix~\ref{sec:replay}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The published theorem \cite[Theorem 1.1]{DK26} covers the respective tails in Table~\ref{tab:threshold}. For all remaining pairs in that table, the exact finite witnesses enumerated in Table~\ref{tab:counts} establish the required lower critical and upper critical ranks, apart from the explicitly listed exceptional orders.

The direct witnesses are the ordered nonzero minors reconstructed as in Section~\ref{sec:tangent}. For each lifted stage, the certified initial rank and each verified full residual row rank imply by Proposition~\ref{prop:lift} that the base kernel has the claimed complete basis. Lemma~\ref{lem:restricted} then gives the full critical tangent ranks from the independently replayed restricted ranks. Lemma~\ref{lem:mod} lifts these ranks to characteristic zero. Lemma~\ref{lem:critical} proves every order at the finite nonexceptional pairs.

At the exceptional pairs, Section~\ref{sec:exceptions} supplies the geometric upper bounds, and Table~\ref{tab:exceptions} gives lower ranks attaining them and adjacent-order controls. This proves their exact dimensions and all their other secant orders as well. The $n=0$ assertion is immediate from the linear embedding.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:eight}]
The finite ranges consist of all positive even dimensions through $244$ and all positive odd dimensions through $299$. The small cases use the direct minors and the others use the projected lift. The verified initial and incremental bilinear ranks, Proposition~\ref{prop:project}, and the projected full row ranks certify the original residual row ranks. Proposition~\ref{prop:lift} and Lemma~\ref{lem:restricted} then give the critical ranks, also independently verified with the original residual checker. Lemmas~\ref{lem:mod} and \ref{lem:critical} prove every secant order in the stated finite ranges, with the two exceptional orders handled by the bounds and witnesses in Section~\ref{sec:exceptions}.

The published theorem covers all even $n\geq246$ and odd $n\geq501$. Section~\ref{sec:m8gap} proves the two critical ranks in every intermediate odd dimension from $301$ through $499$; Lemma~\ref{lem:critical} completes the asserted classification.
\end{proof}

\section{Coordinate configurations and inductants}\label{sec:coordinates}
We recall the restriction argument of \cite[Definitions 3.2, 3.7--3.8 and Lemmas 3.10--3.11]{DK26}. Work in a bihomogeneous polynomial ring with $m+1$ variables of type $x$ and $n+1$ of type $y$. For a label set $S$, assign each coordinate a tag $I\subseteq S$. The coordinate subvariety $L_i$ is cut out by coordinates whose tags contain $i$. We require that the intersection of all $L_i$ have both an $x$ and a $y$ coordinate. The configurations below meet this requirement.

Let $p_I$ count generic double points on the intersection $\bigcap_{i\in I}L_i$, with $I=\varnothing$ denoting an unrestricted point. The configuration ideal in bidegree $(1,2)$ consists of polynomials vanishing on every $L_i$ and singular at the double points. Before imposing the points, its monomial basis consists of $x_hy_jy_k$ ($j\le k$) whose three tags have union $S$. At a point with tag $I\ne\varnothing$, a first derivative in a coordinate can be nonzero only if the coordinate's tag contains $I$: a monomial has a vanishing factor for each $i\in I$, and all such factors must be removed by differentiation. Denote the number of these coordinates by $r_I$. For $I=\varnothing$ the bound is instead $r_\varnothing=m+n+1$, by the Euler identities. The virtual dimension is
\[
 V=\#\{\text{monomials in the ideal}\}-\sum_{I\subseteq S}p_I r_I.
\]
If $r_I=0$, points of that tag are irrelevant and can be dropped \cite[Lemma 3.5]{DK26}. The actual dimension is at least $\max(0,V)$; equality generically is called non-defectivity. We use subabundant for $V\ge0$, superabundant for $V\le0$, equiabundant for $V=0$.

\begin{lemma}[Restriction and induction; \cite{DK26}]\label{lem:restriction}
Suppose a coordinate configuration $A$ is specialized by introducing a further coordinate subvariety $L$ and moving some of its points onto $L$. Let $B$ be the residual configuration, with $L$ and all the previous coordinate subvarieties imposed, and let $A'$ be the restriction to $L$ retaining the moved points therein. If these are valid configurations, then
\[
 \vdim A=\vdim B+\vdim A',\qquad
 \dim\mathcal I_A(1,2)\le\dim\mathcal I_B(1,2)+\dim\mathcal I_{A'}(1,2),
\]
where actual dimensions refer to generic configurations. In particular if $B,A'$ are non-defective and their virtual dimensions have the same inclusive sign, $A$ is non-defective.
\end{lemma}
\begin{proof}
Before point constraints, the monomial basis splits into monomials surviving restriction and those vanishing on $L$. The former give precisely the old ideal on $L$ because the coordinate equations restrict to coordinate equations. For a point moved onto $L$, its derivative-condition bound splits into conditions tangent to $L$ and normal to $L$. For a point of nonempty tag $I$, these count coordinates containing $I$ in the two groups. For an unrestricted point, the count $m+n+1$ splits as the affine tangent space dimension inside $L$ plus its normal codimension. Unmoved points contribute only to $B$ with the original count. Hence virtual dimensions add, as in \cite[Lemma 3.10]{DK26}.

The kernel of restriction on the specialized space of polynomials singular at the points consists of the residual ideal; its image lies in the restricted ideal. This gives the dimension inequality at the specialization. Both generic rank conditions may be attained simultaneously: they are nonempty Zariski-open subsets of the same irreducible product of point parameter spaces (restriction uses only the moved points). The generic dimension of the original unspecialized ideal cannot exceed the specialized dimension by semicontinuity of matrix rank. Finally $\max(0,V_B)+\max(0,V_{A'})=\max(0,V_A)$ under the same-sign assumption, giving equality with the lower bound. This is the induction principle of \cite[Lemma 3.11]{DK26}.
\end{proof}

\section{Completion of the odd \texorpdfstring{$m=8$}{m=8} gap}\label{sec:m8gap}
We use the inductant method of \cite[Lemmas 3.10--3.11]{DK26} with nine explicit fixed witnesses. Put $a=9$, $d=n+9$, $s_0(n)=\lfloor9(n-6)/2\rfloor$. For odd $n$, $N=9d(n-6)/2+252$. Thus for odd $301\le n\le493$ the critical orders are $s_0+1,s_0+2$; at $n=495$ both equal $2201$ and $N=1109304$; at $497,499$ they are $s_0,s_0+1$.

\subsection{Uniform two-coordinate propagation}
Allow any $a=m+1$ and $n\ge m+1$. Specialize $t$ old points to $L=\PP^m\times\PP^{n-2}$, with coordinates $y$ in an $(n-1)$-dimensional vector space $Y$ and $z=(z_1,z_2)$ normal to $L$. Add $a$ points with $x=e_i$, $z=(1,\tau_i)$, and old coordinates $y_i$, where the $\tau_i$ are distinct. Choose the $y_i$ so that
\[
 U=\left\{\sum_i c_i y_i:\ \sum_i c_i=\sum_i \tau_i c_i=0\right\}
\]
has dimension $a-2$; choose their linear map injective on the relation subspace. A bidegree $(1,2)$ form vanishing on $L$ is $\sum_i x_iF_i$, where
\[
 F_i=z_1u_i(y)+z_2v_i(y)+z_1^2q_i(z_2/z_1),
\]
$u_i,v_i$ are linear and $\deg q_i\le2$. Tangency at the new point $i$ gives $u_i=-\tau_iv_i$ and $q_i(T)=(T-\tau_i)(r_i+b_iT)$. The normal derivative at $i$ and the $x_i$ derivatives at every other new point $j$ give
\[
 v_i(y_j)+r_i+b_i\tau_j=0\quad(1\le j\le a).
\]
Conversely direct differentiation shows these are all new-point conditions. Hence $v_i$ annihilates $U$, and $r_i,b_i$ are uniquely determined. The residual unknowns lie in $a$ copies of $(Y/U)^*$; set $\ell=n-m$.

At an old point $(x,y)$, the remaining normal rows are $x\otimes\bar y$ and $D x\otimes\bar y$, with $D=\operatorname{diag}(\tau_i)$ and $\bar y$ the class of $y$ in $Y/U$. These pairs have generic rank $\min(2t,a\ell)$. For each quotient basis column, pair first-factor indices and use $x=e_i+e_j$ and that basis column as $\bar y$: the two rows span the selected cells since $\tau_i\ne\tau_j$. If $a$ is odd, leave one cell in each column, alternating the unmatched first-factor index between two distinct indices. Pair consecutive leftover cells from two columns using $x=e_i+e_j$ and the sum of those column basis vectors. Modulo already spanned cells, the two new rows are independent by distinct eigenvalues. If $a\ell$ is odd, a final single-cell point fills the only leftover cell. Every prefix before saturation has independent pairs. Its nonempty open rank locus intersects the independently established open locus of the old tangent rank.

Restriction to $L$ maps the specialized tangent ideal into the old tangent ideal with kernel of dimension $\max(a\ell-2t,0)$. If the old $t$ points span and $2t\ge a\ell$, the new $t+a$ points span. If the old $t$ points are independent and $2t\le a\ell$, the sum of the old expected ideal dimension and $a\ell-2t$ equals the new virtual dimension by subtraction and proves independence. For every odd $301\le n\le493$, the upper critical order increases by nine from $n-2$, and the old order $t=s_0(n-2)+2$ satisfies $2t\ge9(n-8)$. Starting with the certified upper rank at $299$ proves all these upper ranks. The same argument propagates the upper ranks at $497,499$ from the square at $495$; deleting one point there and propagating with $2t\le9(n-8)$ proves the lower ranks at $497,499$ (also obtainable from \cite[Theorem 3.13]{AB09}).

\subsection{Specialization of the coordinate formalism}
We apply Lemma~\ref{lem:restriction} with all first-factor coordinates unlabelled. A monomial belongs to the ideal of the imposed coordinate subspaces exactly when the union of its two $y$ labels contains all subspace indices. At a point with nonempty label $I$, only derivatives in $y$ coordinates whose labels contain $I$ can contribute. In particular points constrained to two subspaces having disjoint defining-coordinate groups impose no conditions. We use $v$ for the virtual dimension of each residual. The labels and counts below partition the retained rows and columns according to the restriction principle.

\subsection{Slope-two family}
For odd $n\ge19$, put
\[
 n'=2\left\lceil\frac{n-9}{4}\right\rceil,\quad c=n-n',\quad
 t=\frac{9(n'-6)}2+1,\quad s=\frac{9(n-6)+1}2,\quad p=s-t=\frac{9c-1}2.
\]
Let $H_2(n)$ be the ideal of $L_1=\PP^8\times\PP^{n'}$ with $t$ double points constrained to it and $p$ outside points, in bidegree $(1,2)$. Its virtual dimension is
\[
 9[c(n'+1)+c(c+1)/2]-p(n+9)-tc=n'-(n-9)/2=:\delta\in\{0,1\}.
\]
The step $n\mapsto n-4$ decreases $n',c$ by two each and $t,p$ by nine each. Add a coordinate subspace $L_2$ with first residual $B_2(n)$ specified by
\[
\begin{array}{c|rrrr}
\text{label}&\varnothing&\{1\}&\{2\}&\{1,2\}\\ \hline
y\text{ multiplicity}&n'-1&c-2&2&2\\
\text{point count}&9&9&p(n-4)&t(n-4).
\end{array}
\]
The nine $x$ coordinates are unlabelled throughout. Its virtual dimension is zero (difference of identical $\delta$'s) and restriction to $L_2$ gives $H_2(n-4)$. Applying the same step to $B_2$ gives a second residual $B_3(n)$: decrease the empty and $\{1\}$ coordinate counts by two each and give those coordinates labels $\{3\},\{1,3\}$. The $\{2\}$ and $\{1,2\}$ coordinate counts remain two. The relevant point labels $\{2\},\{3\},\{1,2\},\{1,3\}$ each have count nine. Points labelled with both 2 and 3 are irrelevant since no coordinate has both indices. The only possible monomials use the pairs
\[
 (\{2\},\{1,3\}),\quad(\{1,2\},\{3\}),\quad(\{1,2\},\{1,3\}).
\]
There are twelve pairs of $y$ indices, hence 108 monomials, and $9(4+4+2+2)=108$ derivative rows. The active coordinates and point counts do not change with $n$. Thus the witnesses at $n=27,29$ give full rank at every later stage in their respective progressions by identifying the active coordinates and padding unused coordinates with zero; a nonzero allowed coordinate at each point is preserved. The full-rank $B_2$ bases at $23,25$ and the constant $B_3$ ranks prove every $B_2$ in both progressions by restriction. The $H_2$ bases at $19,21$ then prove $\dim H_2(n)=\delta$ for every odd $n\ge19$. All labels and counts at the induction stages are nonnegative and define genuine coordinate specializations.

For odd $301\le n\le493$, the even old dimension $n'$ lies between 146 and 242. The old $t=s_0(n')+1$ is subabundant with virtual dimension $252-(n'+9)>0$; its rank is covered by the original even prefix certificates. The target virtual dimension $252-d/2$ equals the old virtual dimension plus $\delta$. Specializing to $H_2(n)$ and applying restriction to $L_1$ proves the expected lower ideal dimension, giving all 97 lower critical orders.

\subsection{Slope-three equiabundant bridge}
Take odd $n'\ge7$, let $n=3n'+18$, $c=n-n'$, $t=\lfloor9(n'-6)/2\rfloor+2$, $s=(9(n-6)+1)/2$, and $p=s-t$. Define $H_3(n)$ as above but with these counts. Direct substitution yields
\[
 9[c(n'+1)+c(c+1)/2]-p(n+9)-tc=0.
\]
The step $n\mapsto n-6$ decreases $n',c,t,p$ by $2,4,9,18$, respectively. The first residual has labels
\[
\begin{array}{c|rrrr}
\text{label}&\varnothing&\{1\}&\{2\}&\{1,2\}\\ \hline
y\text{ multiplicity}&n'-1&c-4&2&4\\
\text{point count}&18&9&p(n-6)&t(n-6).
\end{array}
\]
Its virtual dimension is zero. The second residual adds labels $\{3\},\{1,3\}$ of widths two and four, taken from the empty and $\{1\}$ groups. The fixed relevant point counts at $\{2\},\{3\},\{1,2\},\{1,3\}$ are $18,18,9,9$; the points with both 2 and 3 again impose no conditions. The same three pairs of coordinate labels as before give $2\cdot4+4\cdot2+4\cdot4=32$ pairs of $y$ indices and $288$ monomials; the derivative count is $18(6+6)+9(4+4)=288$. The second-residual witness at $51$ extends by padding inactive coordinates for all later $n$. The first-residual base at $45$ and the $H_3$ base at $39$ have full rank, so restriction induction by six proves that all $H_3$ in this family are equiabundant and nondefective.

At $n=495$, $n'=159$, $t=690$, $p=1511$ and $s=2201$. The old ambient dimension is $9\binom{161}{2}=115920=690\cdot168$, and the old square is already certified by the earlier witness table (record $(8,159,690,562949963841537,336,124,115920)$ in \texttt{m8\_odd299\_critical.csv}). Hence the old tangent ideal is zero. Since $H_3(495)$ is zero, restriction gives zero target tangent ideal, proving the critical square. Together with uniform propagation this concludes all 100 odd dimensions.

\subsection{Fixed matrix witnesses}
The matrix generator enumerates monomials by first-factor index and lexicographic second-factor pairs with every required label in their union. It lists points by label; each has $x_0=1$, first allowed $y=1$, and remaining allowed coordinates generated by SplitMix64 (seed $1$) reduced modulo $127$. All other coordinates vanish. Unconstrained points use tangent derivatives with the fixed nonzero $y$ derivative omitted by Euler's identity; a nonempty point label uses precisely the potentially nonzero normal derivatives described above. Thus all matrices are exact integer-polynomial specializations. Their ranks and ordered pivot minors are as follows.

\begin{table}[htbp]\centering
\caption{Nine fixed inductant witnesses, modulo 127, seed 1. Level 1 denotes the original $H$ system, level 2 its first residual, level 3 its second residual.}\label{tab:m8new}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
Family & $n$ & Level & Matrix size & Rank & Minor determinant\\ \midrule
2&19&1&$1637\times1638$&1637&74\\
2&21&1&$2025\times2025$&2025&92\\
2&23&2&$657\times657$&657&117\\
2&25&2&$729\times729$&729&102\\
2&27&3&$108\times108$&108&67\\
2&29&3&$108\times108$&108&111\\
3&39&1&$7056\times7056$&7056&107\\
3&45&2&$2178\times2178$&2178&43\\
3&51&3&$288\times288$&288&115\\
\bottomrule
\end{tabular}
\end{table}

The primary replay uses width-128 panel elimination; a separately constructed verifier uses width 64 and matches every rank and determinant, with additional direct integer elimination on the small bases. Integral binary64 products and sums are exact because the trailing update bound is at most $129(127-1)^2<2^{53}$; modular floor reduction is exact as in Section~\ref{sec:arithmetic}. Nonzero ordered minors prove characteristic-zero ranks by Lemma~\ref{lem:mod}. An alternate run for the three slope-three matrices, modulo $131$ with seed 2, gives determinants $9,11,42$, respectively. Ordered row and column identifiers, determinants and independent replay hashes are saved as part of the proof. Neither the repeated witnesses nor the families rely on a probabilistic rank assertion.

\section{Dimension-halving families for odd first factors}\label{sec:odd-families}
Introduce a coordinate subvariety $L_1=\PP^m\times\PP^{n'}$ with $c=n-n'$ normal $y$ coordinates. For a positive integer $J$, put
\[
 t=s_0(n')+2J,\quad s=s_0(n)+J,\quad p=s-t=Ac/2-J.
\]
Place $t$ points on $L_1$ and leave $p$ unrestricted. Introduce two choices:
\[
\begin{array}{c|c|c|c}
\text{family}&n'&\delta&2(n'+m+1)\\ \hline
H_{\rm sub}&\lceil(n-m-1)/2\rceil&2n'-(n-m-1)&d+\delta\\
H_{\rm sup}&\lfloor(n-m-1)/2\rfloor&(n-m-1)-2n'&d-\delta
\end{array}
\]
Here $\delta\in\{0,1\}$ equals the parity of $n$ since $m$ is odd. The residual ideal before double points has dimension $A[c(n'+1)+c(c+1)/2]$. Subtract $tc+pd$ for derivative conditions. Equivalently subtract the virtual dimension of the restricted $t$-point problem from that of the original $s$-point problem. Thus
\begin{equation}\label{eq:virtual}
 \vdim H_{\rm sub}=J\delta,\qquad
 \vdim H_{\rm sup}=-J\delta.
\end{equation}
\begin{theorem}[Nondefectivity of both inductant families]\label{thm:cones}
Both families are non-defective on the following domains:
\[
\begin{array}{ll}
 H_{\rm sub}: &m\ge3\text{ odd},\quad 1\le J\le(m-1)/2,\quad n\ge3m-2,\\
 H_{\rm sup}: &m\ge3\text{ odd},\quad 1\le J\le(m-1)/2,\quad n\ge3m.
\end{array}
\]
\end{theorem}
\section{Uniform finite-difference proof of the odd families}\label{sec:odd-difference}
\subsection{Polynomial parametrization}
For a residue $R\in\{0,1,2,3\}$, write
\[
 m=3+2(v+w),\quad n=B_0+R+4u+6(v+w),\quad J=1+w,
 \qquad u,v,w\in\mathbb Z_{\ge0},
\]
where $B_0=7$ in the sub family and $9$ in the super family. These are precisely the two domains in Theorem~\ref{thm:cones}, split by the invariant residue $R$ of $n-3m+2$ or of $n-3m$ modulo four. The residue of $n$ itself modulo four need not remain fixed under every decrement, but its parity remains fixed.

Set $z=v+w$ and
\[
 \kappa=\begin{cases}
 \lceil(3+R)/2\rceil&\text{sub},\\
 \lfloor(5+R)/2\rfloor&\text{sup},
 \end{cases}\qquad B=B_0+R-\kappa .
\]
Then $n'=\kappa+2u+2z$ and the counts for the two original tags are
\begin{equation}\label{eq:counts}
\begin{array}{c|cc}
 &\varnothing&\{1\}\\ \midrule
 x&4+2z&0\\
 y&\kappa+2u+2z+1&B+2u+4z\\
 \text{points}&(2+z)(B+2u+4z)-1-w&(2+z)(2u+\kappa-1)+2+2w.
\end{array}
\end{equation}
All coordinate polynomials are affine. All point polynomials are of total degree at most two and are affine in $u$; their expanded coefficients are nonnegative, since $B,\kappa\ge1$ and the unrestricted point count has constant term $2B-1$ and $w$ coefficient $B+7$.
\subsection{Tags of the iterated inductants}
The decrement operators are indexed by $u,v,w$. In the original parameters they send $(m,n,J)$ to $(m,n-4,J)$, $(m-2,n-6,J)$, and $(m-2,n-6,J-1)$, respectively. All commute. For a polynomial $P$, let $T_\ell P$ denote its evaluation after decrementing the indicated argument and let $\Delta_\ell=1-T_\ell$.

A node $(a,b,c)$ uses $a$ decrements of $u$, $b$ of $v$, and $c$ of $w$ in that order. Write $q=a+b+c$. Its domain is $u\ge a,v\ge b,w\ge c$. Introduce new labels $2,\ldots,q+1$, one for each occurrence of a decrement. For each old tag $I$ and subset $K$ of the new labels, the coordinate polynomial for tag $I\cup K$ is
\[
 \left(\prod_{\ell\in K}\Delta_\ell\right)
 \left(\prod_{\ell\notin K}T_\ell\right)P_I.
\]
For points the formula is instead
\[
 \left(\prod_{\ell\notin K}\Delta_\ell\right)
 \left(\prod_{\ell\in K}T_\ell\right)P_I.
\]
These are the inductant rules: coordinates retained inside the next subvariety have the lower count, and coordinates cut out by it have the difference; points moved onto that subvariety have the lower count and remaining points have the difference. Consequently restriction to the new subvariety is exactly the previous node at decremented parameters. The formulas commute by commutativity of shifts and differences.

All counts are nonnegative because they are iterated forward differences of polynomials with nonnegative monomial coefficients, evaluated at nonnegative integer arguments after shifting by the requisite decrement counts. The untagged $x$ and $y$ counts are at least $4$ and $\kappa+1$. Thus every required intersection of coordinate subvarieties is nonempty. Coordinates with two or more new labels have zero count by affinity. Points with two or more new labels are therefore irrelevant; their derivative counts vanish identically throughout the cone. Such irrelevant points can be retained formally or removed before continuing the induction, with no change in any relevant counts.

By Lemma~\ref{lem:restriction}, virtual dimensions of successive inductants are the successive differences of the original virtual dimension. Equation~\eqref{eq:virtual} equals $\pm(1+w)\delta$ on every fixed mode and residue. Its difference in $w$ is $\pm\delta$; all higher differences and all other first differences vanish. In particular every node and every restriction retains the consistent inclusive sign.

\subsection{Terminal configurations}
If $q=4$, each coordinate tag contains at most one new label. The three factors of a monomial of bidegree $(1,2)$ cannot cover the four new labels. The monomial ideal in degree $(1,2)$ is therefore zero. Every relevant point tag has at most one new label and hence receives at least three differences of a quadratic point polynomial, giving count zero. Thus both the virtual and actual dimensions are zero throughout all such terminal domains.

The node $(3,0,0)$ is also terminal. The $x$ coordinate counts are independent of $u$, so its three labels occur only on $y$ coordinates, but a monomial contains only two $y$ factors. The ideal again vanishes. Each relevant point count has at least two differences in $u$, which vanish by affinity in $u$. This node is equiabundant and non-defective.
\subsection{Finite bases and completion}
The remaining nodes are precisely
\[
 (a,b,c)\in\mathbb Z_{\ge0}^3,\quad a\le2,\quad a+b+c\le3.
\]
There are 19 of them. At each minimal domain point $(u,v,w)=(a,b,c)$ verify non-defectivity by an explicit modular minor. There are four residues and two modes, for 152 bases. The construction and complete determinant table are given in Section~\ref{sec:certificates}.

Assuming these certificates, induct downwards in depth starting with the terminal nodes, and at each nonterminal node induct upwards in $u+v+w$. At the minimal point use its certificate. Otherwise a domain coordinate has positive slack over its minimal value. Apply the corresponding decrement. The restricted configuration is the same node at the smaller parameter, and the residual configuration is the next-depth node at the original parameter, both in their respective domains. The former is non-defective by upward induction, the latter by downward induction. Their signs agree inclusively, so Lemma~\ref{lem:restriction} proves non-defectivity of the current member. This completes the proof of Theorem~\ref{thm:cones}.
\section{Deriving the quadratic reduction}\label{sec:odd-reduction}
Take $n>m^2$. Then $d>m^2+m+1$ and $0<C/d<(m-1)/2$. In particular $E\le(m-1)/2$; a positive $D$ is also in this range. Both cone thresholds hold. The smaller parameter $n'$ in either mode satisfies $m\le n'<n$ because $n\ge m^2+1$ and $m\ge3$.

If $D=0$, the lower order $s_0(n)$ is covered by Abo and Brambilla. For $D\ge1$ apply $H_{\rm sub}$ with $J=D$. The actual restricted secant order is $s_0(n')+2D$, not necessarily a critical order. Its virtual dimension is
\[
 C-2D(n'+m+1)=C-Dd-D\delta.
\]
Whenever $C-Dd\ge D\delta$, it is subabundant and its non-defectivity follows from classification of the smaller $n'$. The residual is non-defective and subabundant by Theorem~\ref{thm:cones}. Lemma~\ref{lem:restriction} proves non-defectivity of the lower order. The only possible failures of this reduction have odd $n$ and $0\le C-Dd<D$. For fixed $D\ge1$, the values of $C-Dd$ at successive odd $n$ differ by $2D$. Thus at most one odd dimension lies in this exceptional interval per $D$.

For the upper order take $J=E$ in $H_{\rm sup}$. The restricted order is $s_0(n')+2E$, with virtual dimension
\[
 C-2E(n'+m+1)=C-Ed+E\delta.
\]
It is superabundant whenever $Ed-C\ge E\delta$. The same restriction argument, now using superabundancy, proves upper-order non-defectivity unless $n$ is odd and $0\le Ed-C<E$. For fixed $E$ the deficit changes by $2E$ at successive odd dimensions, so at most one such dimension remains.

Now induct on $n>m^2$ using the initial range in Theorem~\ref{thm:odd-reduction}. Each critical order not supplied directly by Abo--Brambilla or specified as an isolated check has been reduced to a smaller fully classified dimension $n'\ge m$. The two critical orders imply all orders, by Lemma~\ref{lem:critical}. Each of the two band indices ranges over at most $(m-1)/2$ positive integers; hence the sum of the numbers of isolated checks is at most $m-1$. Coincident equiabundant orders need only be checked once. This proves Theorem~\ref{thm:odd-reduction}. All checks already covered by \cite[Theorem 1.1]{DK26} may be omitted; the original cubic tail is not needed to justify the descent itself.
\section{The 152 fixed certificates for odd first factors}\label{sec:certificates}
For reproducibility, the accompanying file \texttt{odd\_doubling\_verify.mjs} constructs all matrices directly from \eqref{eq:counts} by inclusion-exclusion implementing the finite-difference formulas. Coordinates and point tags are ordered lexicographically as increasing tuples of labels, with coordinates within each group listed in consecutive order. Columns are triples $(h,j,k)$, $j\le k$, in increasing lexicographic order, retained exactly when their union of tags covers all labels. At each point constrained to tag $I$, coordinates with tags intersecting $I$ are zero; the others are specialized to integer residues in $[0,126]$ using the deterministic SplitMix64 sequence (wrapping modulo $2^{64}$). The first allowed coordinate of each type is set to $1$. For $I\ne\varnothing$ use derivatives in all coordinates whose tags contain $I$. For $I=\varnothing$ use all $x$ derivatives and all $y$ derivatives except the first normalized $y$ coordinate. The omitted derivative is a linear combination of retained rows by Euler's identities.

The derivative entries in a column $x_hy_jy_k$ are
\[
 \partial_{x_i}:\ \delta_{ih}y_jy_k,\qquad
 \partial_{y_\ell}:\ x_h(\delta_{\ell j}y_k+\delta_{\ell k}y_j).
\]
The number of rows is exactly the derivative bound, so full expected rank is the smaller of the row and column counts. Gaussian elimination is performed over $\mathbb F_{127}$; its pivot products are determinants of ordered minors whose selected rows are kept in pivot order and whose columns are in increasing order. Restricting the elementary elimination to these ordered rows and columns yields the same pivots. A nonzero determinant modulo $127$ implies a nonzero integer determinant of the corresponding specialized submatrix, hence a nonzero minor polynomial over every characteristic-zero field. This proves generic full rank.

The verifier uses ordinary integer operations for the prime field (small products and differences are exactly representable in JavaScript) and \texttt{BigInt} exclusively for 64-bit coordinate generation. It needs no package dependencies. The certificate file \texttt{odd\_doubling\_certificates.csv} contains the matrix dimensions, prime, seed, rank, and ordered minor determinant for every base. Reproduce with
\begin{verbatim}
node odd_doubling_verify.mjs > replay.csv
diff odd_doubling_certificates.csv replay.csv
\end{verbatim}
All 152 computations have full expected rank; the largest matrix has size $668\times668$. Seed 1 suffices except for the four starred entries in the tables below, where seed 2 is used. Each entry is formatted as $r,c;\det$: $r,c$ are the matrix dimensions and the rank is $\min(r,c)$; the determinant is the nonzero ordered pivot product modulo $127$.
\begin{table}[!htbp]\centering
\small
\caption{Exact finite certificates for $H_{\rm sub}$ over $\mathbb F_{127}$.}
\begin{tabular}{c rrrr}
\toprule
$(a,b,c)$ & $R=0$ & $R=1$ & $R=2$ & $R=3$\\
\midrule
$(0,0,0)$ & $119,120;8$ & $156,156;41$ & $179,180;50$ & $224,224;89$\\
$(0,0,1)$ & $419,420;13$ & $474,474;67$ & $509,510;58$ & $568,568;1$\\
$(0,0,2)$ & $496,496;83$ & $520,520;110$ & $536,536;11$ & $560,560;89$\\
$(0,0,3)$ & $192,192;35$ & $192,192;99$ & $192,192;55$ & $192,192;58$\\
$(0,1,0)$ & $420,420;106$ & $474,474;91$ & $510,510;57$ & $568,568;102$\\
$(0,1,1)$ & $496,496;42$ & $520,520;66$ & $536,536;91$ & $560,560;77$\\
$(0,1,2)$ & $192,192;35$ & $192,192;99$ & $192,192;55$ & $192,192;58$\\
$(0,2,0)$ & $496,496;58$ & $520,520;59$ & $536,536;67$ & $560,560;116$\\
$(0,2,1)$ & $192,192;35$ & $192,192;99$ & $192,192;55$ & $192,192;58$\\
$(0,3,0)$ & $192,192;35$ & $192,192;99$ & $192,192;55$ & $192,192;58$\\
$(1,0,0)$ & $132,132;85$ & $148,148;95$ & $156,156;93$ & $172,172;65$\\
$(1,0,1)$ & $186,186;76$ & $194,194;116$ & $198,198;66$ & $206,206;86$\\
$(1,0,2)$ & $80,80;19$ & $80,80;103$ & $80,80;74$ & $80,80;46$\\
$(1,1,0)$ & $186,186;125$ & $194,194;96$ & $198,198;99$ & $206,206;18$\\
$(1,1,1)$ & $80,80;19$ & $80,80;103$ & $80,80;74$ & $80,80;46$\\
$(1,2,0)$ & $80,80;19$ & $80,80;103$ & $80,80;74$ & $80,80;46$\\
$(2,0,0)$ & $48,48;79$ & $48,48;102$ & $48,48;111$ & $48,48;90$\\
$(2,0,1)$ & $24,24;115^{*}$ & $24,24;54^{*}$ & $24,24;35$ & $24,24;111$\\
$(2,1,0)$ & $24,24;115^{*}$ & $24,24;54^{*}$ & $24,24;35$ & $24,24;111$\\
\bottomrule
\end{tabular}
\end{table}
\begin{table}[!htbp]\centering
\small
\caption{Exact finite certificates for $H_{\rm sup}$ over $\mathbb F_{127}$.}
\begin{tabular}{c rrrr}
\toprule
$(a,b,c)$ & $R=0$ & $R=1$ & $R=2$ & $R=3$\\
\midrule
$(0,0,0)$ & $197,196;122$ & $224,224;89$ & $273,272;30$ & $304,304;79$\\
$(0,0,1)$ & $531,530;59$ & $568,568;1$ & $629,628;85$ & $668,668;25$\\
$(0,0,2)$ & $544,544;6$ & $560,560;89$ & $584,584;28$ & $600,600;24$\\
$(0,0,3)$ & $192,192;55$ & $192,192;58$ & $192,192;121$ & $192,192;32$\\
$(0,1,0)$ & $530,530;61$ & $568,568;102$ & $628,628;54$ & $668,668;119$\\
$(0,1,1)$ & $544,544;126$ & $560,560;77$ & $584,584;86$ & $600,600;9$\\
$(0,1,2)$ & $192,192;55$ & $192,192;58$ & $192,192;121$ & $192,192;32$\\
$(0,2,0)$ & $544,544;52$ & $560,560;116$ & $584,584;56$ & $600,600;41$\\
$(0,2,1)$ & $192,192;55$ & $192,192;58$ & $192,192;121$ & $192,192;32$\\
$(0,3,0)$ & $192,192;55$ & $192,192;58$ & $192,192;121$ & $192,192;32$\\
$(1,0,0)$ & $164,164;23$ & $172,172;65$ & $188,188;123$ & $196,196;29$\\
$(1,0,1)$ & $202,202;44$ & $206,206;86$ & $214,214;37$ & $218,218;68$\\
$(1,0,2)$ & $80,80;45$ & $80,80;46$ & $80,80;66$ & $80,80;2$\\
$(1,1,0)$ & $202,202;10$ & $206,206;18$ & $214,214;37$ & $218,218;82$\\
$(1,1,1)$ & $80,80;45$ & $80,80;46$ & $80,80;66$ & $80,80;2$\\
$(1,2,0)$ & $80,80;45$ & $80,80;46$ & $80,80;66$ & $80,80;2$\\
$(2,0,0)$ & $48,48;50$ & $48,48;90$ & $48,48;124$ & $48,48;71$\\
$(2,0,1)$ & $24,24;37$ & $24,24;111$ & $24,24;118$ & $24,24;58$\\
$(2,1,0)$ & $24,24;37$ & $24,24;111$ & $24,24;118$ & $24,24;58$\\
\bottomrule
\end{tabular}
\end{table}

\section{Small second factors: a complete classification}\label{sec:smallsecond}
Throughout the following new sections use vector dimensions $a=m+1$ and $b=n+1$, and write $C_b=\binom{b+1}{2}$. The following theorem extends the classification to an unbounded interval in the \emph{other} factor.

\begin{theorem}\label{thm:smallsecond}
Let $m\ge3$, $3\le n\le12$ and $s\ge1$. Put $s_0=C_b-b+1$, where $b=n+1$. Then
\[
\dim\sigma_s(X_{m,n})=
\begin{cases}
46,&(m,n,s)=(4,3,6),\\
s(a+C_b-s)-1,&s_0<s<\min(a,C_b),\quad a>s_0,\\
e(m,n,s),&\text{otherwise}.
\end{cases}
\]
\end{theorem}

\begin{proof}
First suppose $a\ge s_0$. Take $s_0$ general second-factor points $y_i$; evaluation of quadrics there has kernel of dimension $b-1$. The map from that kernel into $y_i^\perp$ given by contraction with $y_i$ is injective for every $i$: a quadric singular at $y_i$ descends to a quotient of dimension $b-1$, where the $s_0-1=\binom b2$ remaining general square evaluations are independent. This is also true at any larger number of points, while the annihilator remains the evaluation kernel of dimension $C_b-s$. For $s_0\le s\le\min(a,C_b)$ choose independent first-factor points $x_i$. The $as$ first-factor rows and the $s$ separate contractions on the remaining quadrics give rank $as+s(C_b-s)$. At $s_0$ this is the expected row rank. Deleting blocks proves every smaller order, and at $\min(a,C_b)$ the rank is the ambient dimension, so adding blocks proves every larger order. The flattening into an $a$ by $C_b$ matrix gives the matching upper bound in the intervening interval.

It remains to consider $a<s_0$. The ordered range follows from Theorem~\ref{thm:ordered}; adjacent dimensions $m=n+1$ follow from Abo's theorem \cite{A10}, apart from $(m,n,s)=(4,3,6)$, whose upper and lower bounds were proved in Section~\ref{sec:exceptions}. Theorems~\ref{thm:main} and \ref{thm:eight} settle the remaining first factors of projective dimensions at most eight. Every other pair belongs to
\[
 5\le b\le13,\qquad \max(10,b+2)\le a<C_b-b+1.
\]
Only the two critical orders $\lfloor aC_b/(a+b-1)\rfloor$ and $\lceil aC_b/(a+b-1)\rceil$ need testing. Exact integer arithmetic gives the counts displayed in Table~\ref{tab:smallsecond}.

We take direct independent rank witnesses over $\FF_{65521}$. The program enumerates the displayed pairs, independently generates first and second coordinates by a fixed xorshift64 recurrence, verifies the rank of the square-evaluation matrix, and computes its nullspace by exact Gaussian elimination. Restricting the remaining tangent rows to the nullspace of the first-factor rows is exact: the first block has rank $as$, and row elimination gives
\[
 \rank T_s=as+\rank\bigl(T_{\mathrm{second}}\vert_{\ker T_{\mathrm{first}}}\bigr).
\]
The remaining matrix represents all second-factor contractions with one radial row omitted at every point; that radial row lies in the span of the first block. The computed rank equals $\min(s(a+b-1),aC_b)$ at each of the 488 distinct orders, with a nonzero ordered pivot product. Thirty-one small instances are additionally checked by an unreduced full tangent stack. The independent program uses neither a predecessor rank assumption nor the mixed-factor degeneration of Section~\ref{sec:mixedtrace}; its witnesses alone suffice. A second implementation using mixed-factor degeneration over $\FF_{65537}$ also supplies all 488 ranks. Lemmas~\ref{lem:mod} and \ref{lem:critical} prove the result.
\end{proof}
\begin{table}[htbp]\centering
\caption{Remaining balanced pairs and distinct critical orders for the small second-factor theorem.}\label{tab:smallsecond}
\begin{tabular}{rrrrrrrrrr}\toprule
$b$&5&6&7&8&9&10&11&12&13\\
Pairs&1&6&12&19&26&34&43&53&64\\
Orders&2&11&22&35&47&66&81&102&122\\\bottomrule
\end{tabular}
\end{table}

\section{A mixed-factor trace and its actual residual system}\label{sec:mixedtrace}
We next construct infinite families in the balanced unordered region. All arguments below concern nonzero minors in a common irreducible parameter space. A nonempty open for each of finitely many requirements therefore supplies simultaneous parameters. In particular, we do not replace a specialized kernel by an independently general Grassmannian point.

Let $B=b-1$, $2\le c=a-A$, $D=A+B-1$, $N'=AC_B$. Define $t=\lfloor N'/D\rfloor$, $r=N'-tD$, $T=t+\mathbf1_{r>0}$, $p=s-T$, $q=p-c$, $f=b-p$, and assume $c\le p\le b-1$. Suppose the predecessor $(A,B)$ has its full lower and upper critical ranks. Write the new second coordinate as $z$ and the new first coordinates as $u_h$. The dual residual forms after restriction to the predecessor are
\[
 z M(x',y)+\sum_{h=1}^c u_hQ_h(y,z),
\]
where $M$ is bilinear and the $Q_h$ are quadrics. Before elimination the trace includes $t$ stationary double points in the predecessor, and, if $r>0$, one point moving as $(x_*',\epsilon\omega;y_*,\epsilon\eta)$. The other $p$ points are external. Choose $N'$ independent predecessor rows: they exist by the upper critical rank, with the stationary rows independent by the lower rank. Their constant-term pivot minor is a unit over the formal power series ring in $\epsilon$. Eliminate these trace columns from all other rows. At the stationary and moving points the remaining old-tangent rows vanish at $\epsilon=0$; divide each remaining row by $\epsilon$. The leading matrix gives a sufficient criterion for the full original rank, since any nonzero minor in the scaled matrix lifts to a nonzero polynomial minor of the unscaled tangent stack. There are $s(a+b-1)-N'$ residual rows and $aC_b-N'$ residual columns before further elementary elimination.

At the moving point the residual first derivatives along old first coordinates are $\eta M(-,y_*)$; those along old second coordinates are
\[
 \eta M(x_*',-)+2\sum_h\omega_hQ_h(y_*,-).
\]
Project this actual derivative vector modulo the predecessor image of its stationary nullspace, of dimension $r$. These are the $D-r$ surviving first-order moving constraints. The normal equations at the trace are the $cT$ ordinary square evaluations on the $Q_h$ and the $T$ scalar evaluations of $M(x'_i,y_i)$. A radial derivative is redundant with first-factor evaluation; hence only the tangent quotient by the radial direction is used in the moving constraint. These formulas follow by differentiating $zM+\sum u_hQ_h$ and retaining first-order terms, and are not an independent genericity assertion about its moving quotient.

Normalize external second vectors to $e_1,\dots,e_p$ in the full ambient second space, and take $z=\sum_{i\le p}y_i$. The old second hyperplane splits as $U\oplus F$, where $U$ is spanned by the differences $e_i-e_j$ and $\dim F=f$. The external first-factor rows force $M$ to vanish on the active coordinates and $Q_h(e_i)=0$. For a pair of different active indices, differentiating the residual normal quadrics gives the two independent linear constraints
\[
 x_i\cdot Q(e_i-e_j)=x_j\cdot Q(e_i-e_j)=0,
\]
where $x_i$ now denotes the $c$ normal coordinates. The edge squares form a basis of $\operatorname{Sym}^2 U$: a linear dependence lifts to a matrix with zero row sums whose off-diagonal entries force all coefficients zero. Thus these $p(p-1)$ constraints are independent for general normals. Extra $z$-linear coefficients on $F$ are eliminated by the rank-$c$ matrix of normals. The remaining columns are $M\in (\mathbb K^A)^*\otimes F^*$ and the $c$ quadrics on $U\oplus F$ subject to the edge constraints.

For clarity, the following lists the four residual families:
\begin{itemize}
\item $\alpha$: $cT$ scalar square evaluations at the actual trace points;
\item $\beta$: $T$ rank-one evaluations of $M$ on the actual trace points;
\item $\gamma$: if $r>0$, the above moving derivative projected modulo the actual predecessor image;
\item $\delta$: $qf$ rows obtained by applying a basis of the Gale kernel of the normal matrix to the remaining exterior tangent equations.
\end{itemize}
Writing a Gale matrix as $Z$, each $\delta$ row on a free direction $v$ is
\[
  G'M(-,v)+2\sum_iZ_{ik}x_i\cdot Q(u_i,v).
\]
The coefficients $G'$ are freely specifiable, since the external old first coordinates are free and the Gale matrix has full rank. The pure horizontal part of $\gamma$ has dimension $A-h_0$, where $h_0$ is the rank of the \emph{actual} horizontal projection of the predecessor moving image. Necessarily $h_0\le\min(A,r)$, but equality need not follow from the trace ranks alone. The complementary $D-r-(A-h_0)$ rows involve vertical derivatives. This distinction is essential: the arithmetic dimension available in the $M$ sector after $\beta$ and pure horizontal $\gamma$ is
\[
 Af-T-\mathbf1_{r>0}(A-h_0),
\]
if those rows are independent, whereas the quadratic excess after $\alpha$ is $c(C_B-T)-p(p-1)$. Counts alone do not prove independence. In particular the stationary $A=B=4,t=5,r=5$ example admits horizontal rank three rather than the naive bound four. The horizontal-fiber computations in the archive are actual witnesses, not a deduction from ordinary predecessor rank.

\section{Local interpolation and simultaneous pivot quotas}
\label{sec:local-v3}
\begin{lemma}[Cross-sector interpolation]\label{lem:cross-v3}
Let $p\ge c\ge2$ and let $x_1,\dots,x_p$ be full-spark vectors in $\mathbb K^c$. In the space of $p$ covectors $G_j\in x_j^\perp\otimes(\mathbb K^f)^*$, $L$ generic blocks of the form $\sum_j u_jG_j(v)=0$ have rank $\min(cL,p(c-1)f)$ for $0\le L\le pf$. The scalar evaluation tensors can be simultaneously independent.
\end{lemma}
\begin{proof}
Set $k=\lceil p/c\rceil$, $d=ck-p$. On each of the $f$ free axes partition $p$ labels into $k-1$ groups of size $c$ and one of size $c-d$, the latter chosen among the first $c$ normals, which we make coordinate vectors. Take $p-k$ independent scalar difference evaluations, making $G_j$ constant on each group. All size-$c$ groups vanish, and the remaining group has a coordinate value subspace of dimension $d$. Rotate the omitted $d$ coordinate labels between axes, so coordinate $i$ occurs on $m_i\in\{\lfloor df/c\rfloor,\lceil df/c\rceil\}$ axes. Further evaluations at $u=\mathbf1$ and general $v$ have rank $\min(L',m_i)$ in coordinate $i$ and hence total $\min(cL',df)$. The additional scalar tensors are independent through saturation, as the group sums are nonzero and the vectors $v$ can be independent. Delete initial blocks for smaller counts and append independent scalar tensors for larger counts; decomposable tensors span the scalar dual.
\end{proof}
\begin{corollary}[Finite-to-infinite local interpolation]\label{cor:local-v3}
Suppose $p\ge c\ge2$, $B>p$, $E=\binom p2$, $c\mid p(p-1)$ and put $q_E=p(p-1)/c$. Assume a full square rank witness on the active $cE$ coefficients consisting of the $2E$ endpoint rows and $c(E-q_E)$ rows from actual scalar square evaluations. For every scalar quadratic width $q_E\le w\le q_E+p(B-p)$ the generic kernel on $c$ quadrics subject to the $p$ full double points and the simple squares giving width $w$ has dimension $\max(0,cw-p(B-1))$.
\end{corollary}
\begin{proof}
Place active points at coordinate vectors. Kill free/free coefficients with a scalar square basis, use the active witness, and realize $p(B-p)-(w-q_E)$ cross cuts by actual points $\epsilon u+v$. After removal of the free/free rows divide by $\epsilon$ and pass to $\epsilon=0$; the leading rows are precisely Lemma~\ref{lem:cross-v3}. The remaining dimension is $\max(0,c(w-q_E)-p(B-p))$, equal to the necessary count. A nonzero leading minor persists at some nonzero $\epsilon$. If all $E$ active modes are retained instead, the identical construction gives the upper bound $\max((c-2)E,cw-p(B-1))$ for $E\le w\le E+p(B-p)$. For a single component and one double point, first impose singularity at that point and then take general square evaluations, giving kernel dimension $\max(0,w-B+1)$.
\end{proof}

First-coordinate block specializations are legitimate: assign old full double points to their superordinate blocks, treating the other second points as simple squares in each block. All local rank and scalar independence conditions are nonempty opens of the same irreducible point parameter space. Hence their finite intersection is nonempty. For the slopes used below we also need the actual orientation of the horizontal moving image. In a block with $c=h,p=h+1$, even $h\ge4$, the cross proof leaves $h-1$ coordinate slots per free axis after the initial cuts. Balanced additional cuts leave residual dimension $j$ for $1\le j<h$ when $hw-p(B-1)=j$. Exactly $j$ coordinates then have one residual scalar degree of freedom, with the others already saturated; at an additional general marked square the horizontal image is a coordinate $j$-plane. Its rank is exactly $j$, not merely a lower bound. Passing to the marked point as an evaluation after the prior cuts is valid by the same nonzero leading minor argument. The remaining one-block scalar construction with independent first-coordinate normals gives the full horizontal image when each component contributes one further scalar residual degree. We record the construction for the later $M$-sector use rather than assume that ordinary trace rank controls orientation.

\begin{lemma}[Block pivot quotas]\label{lem:quotas-v3}
Suppose the $A$ predecessor first coordinates split into blocks of dimensions $c_i$, carrying $p_i$ old full points, and each actual horizontal image is a coordinate or full plane of rank $h_i$. Suppose the second-factor labels of each block, together with the marked point, are independent. If there are $e_i,\varepsilon_i\in\{0,1\}$ with
\[
 \sum e_i=q,\quad \sum\varepsilon_i=1,\quad
 e_i+\varepsilon_i\le h_i,\quad
 p_i\le h_i+(f-1)c_i-fe_i-\varepsilon_i,
\]
then the $\beta$ and pure-horizontal $\gamma$ rows, together with $qf$ freely chosen $M$-only Gale rows, admit independent pivots on $M$.
\end{lemma}
\begin{proof}
In each block assign the marked point to the first free axis and assign each old label to one of the $f$ axes. Their independent second vectors allow these projections. The first-axis capacity is $h_i-e_i-\varepsilon_i$ and each other-axis capacity is $c_i-e_i$; the displayed inequality is exactly their sum. Choose the assigned covectors in the relevant coordinate complements, leaving $e_i$ independent coordinate covectors available on every axis. Place the single marked first covector in the reserved slot indicated by $\varepsilon_i$. The pure-horizontal rows annihilate the complement to the horizontal image at the first free axis; the assigned beta rows are disjoint from these and from the reserved slots. Choose $e_i$ common general covectors; their restrictions to the residual at each of the $f$ axes are simultaneously independent by the intersection of finitely many nonempty rank opens. In the designated block choose the marked first covector in the additional slot. These covectors are realized by the free Gale rows, allocated to disjoint first-coordinate blocks. Thus the beta, pure-horizontal gamma and Gale pivots are independent at the block specialization. On the constant-rank trace and beta/Gale opens, the first-axis evaluation image of the beta/Gale kernel plus the actual horizontal image spans the first dual space. This spanning condition is open and remains valid if the horizontal image grows. Hence the pure-horizontal quotient pivots hold generically on the actual point parameters, as above.
\end{proof}

\section{Signed matching square quotients}\label{sec:matching-v3}
We give a scalar quotient construction used for both critical orders. On $p$ root variables $t_i$, set $z=\sum t_i/4$ and $P_i=t_i^2-zt_i$. Mark a union of disjoint edge modes, each mode consisting of positive and negative matching edges in different sign blocks, with both signs present. Assume every unmarked edge is contained in an unmarked $K_6$ and a union of an opposite-sign pair of marked edges in the same mode contains no other marked edge. Use as simple square points the indicators of all four-subsets of the clean $K_6$'s and of each opposite-sign edge-pair union. On four-subset indicators, $P_i=0$. The pair-inclusion matrix for the four-subsets of a six-set is invertible: if every four-set sum of edge weights is zero, subtract equations for four-sets having three common vertices; differences of two edge rows have all triple sums zero on the four remaining vertices, hence all individual differences vanish. It follows that all edges have one common weight, which is zero. Consequently the simple squares kill all unmarked pair coefficients. The marked opposite-sign pair unions force the two coefficients to sum to zero. A general homogeneous quadric decomposes uniquely as a combination of the $P_i$ and of pair monomials (the diagonal part is invertible), so the actual scalar annihilator has basis the $P_i$ and
\[
 R_k=\sum_{\{i,j\}\ \text{in mode }k}\!\pm t_it_j .
\]
Its dimension is $p+u$, where $u$ is the number of modes. A distinguished clean four-subset may be chosen as a marked square point.

The following two pivot criteria concern the actual quotient, with full-spark $c$-component normals $X=(x_i)$ and edge rows at root differences. Write $\ell=p-c$. In the first criterion assume $\ell\ge4$, $c>\ell$, with $\ell$ clean reserved labels; the union graph is bipartite, every reserve has degree at least $\ell+1$, every other label has degree at least $\ell$, and each degree-$\ell$ active label has at least two active neighbors. Each mode leaves at least $\ell+1$ untouched labels including an active label. With generic $n=X\mu$ where $\mu$ vanishes on all reserves, the edge equations together with the full scalar contraction $n\cdot Q$ are surjective on the actual quotient constraints.

Here are the linear details. Choose Gale rows $z_i$ of a basis $Z$ of $\ker X$, with every $\ell$ independent and every $\ell+1$ augmented rows $(z_i,\mu_i)$ containing an active row independent, conditions given by generic full spark and generic active $\mu_i$. Write a putative dual dependence of the edge and scalar contraction rows as a matrix $L$ and scalar contraction coefficients $g_i,h_k$ for $P_i,R_k$. Equating coefficients gives
\[
 X(L+\mu g^{\mathsf T})=0,\qquad
 X((L\circ V^k)\mathbf1-\mu h_k)=0,
\]
where $V^k$ is the signed mode adjacency matrix. The normalized symmetric edge incidence coupling gives $L\mathbf1=2\operatorname{diag}L$. Write $L+\mu g^{\mathsf T}=ZA$, with columns $a_i$, and $S=\sum_j a_j$. Thus
\[
 z_iS=2z_i a_i+\mu_i(\textstyle\sum_jg_j-2g_i),\quad
 \sum_jV^k_{ij}(z_i a_j-\mu_i g_j)-\mu_i h_k=z_i b_k.
\]
At untouched labels the augmented full-spark condition forces $b_k=h_k=0$. At an edge $(i,j)$ the matching equation says $z_i a_j=\mu_i g_j$. A reserve or an active vertex of degree at least $\ell+1$ has $\ell+1$ independent augmented neighbor rows, containing an active neighbor because there are only $\ell$ reserves. Thus its column $a_j$ and scalar $g_j$ vanish. The $\ell$ reserve diagonal equations and full spark force $S=0$. The remaining degree-$\ell$ active columns have invertible $Z_{N_j}$ and $a_j=Z_{N_j}^{-1}\mu_{N_j}g_j$. Putting $G=\sum g_i$ gives
\[
 g_j=\frac{\mu_j G}{2(\mu_j-z_jZ_{N_j}^{-1}\mu_{N_j})}.
\]
The denominators are distinct, nonproportional linear forms: bipartition and the two-active-neighbor condition distinguish their supports, and every indicated coefficient is nonzero by full spark. The reserve and already killed contributions vanish. The sum of the displayed rational coefficients cannot be identically one because each remaining term has an uncanceled pole (the numerator is not proportional to its denominator). Therefore for generic $\mu$, $G=0$, all $a_j,g_j$ vanish, and the dual dependence is zero. This proves surjectivity of the combined edge and full scalar contraction rows.

The gradient of the scalar quotient at a clean four-subset has rank $p-1$ on the affine chart: the derivatives of the $P_i$ already have this rank, as their simultaneous zero condition
\[
 (2s_i-1)\xi_i-s_i\sum_j\xi_j/4=0
\]
for the indicator $s_i$ has only the radial solution. One may add a new free direction at \emph{unchanged scalar width}. Use the new square points $v$ and $v+h_k$ for a basis of the old active space with first two representatives $h_1=u$ and $h_2=y_*-u$, together with the required free pair points. These cuts solve all newly introduced coefficients in terms of every old quadric. For an old contracted quadric $P$ singular at $y_*$ the new contracted derivative is $-P(u)-P(y_*-u)=-2P(u)$. If the old singular quotient is nonzero choose $u$ so this scalar evaluation is nonzero. Hence one additional derivative direction is gained without increasing the width. These are actual square points, and the scalar and vector ranks persist on common nonempty opens.

For the upper pivot criterion take $\ell=p-c$, one isolated label $i_0$, every degree at most $\ell-1$, one label $v$ of degree at most $\ell-3$, and every mode covering at least $c$ labels. The edge map on the $P_i$ components is injective: the two endpoint equations, after a full-support Gale relation, force all diagonal-column coefficients to vanish. Equivalently, on the dual side its residual is described by $L=ZA$, $L\mathbf1=2\operatorname{diag}L$. A dual obstruction to the independent addition of all mode coefficients must therefore satisfy, with $h^k=X^{\mathsf T}w_k$,
\[
 \sum_{k,i} V^k_{ij} h_i^k z_i=\alpha-2\theta_j z_j,\qquad
 \alpha=\sum_j\theta_j z_j .
\]
The isolated vertex places $\alpha$ in $\operatorname{span}(z_{i_0})$; the low-degree vertex places it in the span of at most $\ell-2$ rows not including the isolated vertex. Full spark makes these spans disjoint, so $\alpha=0$. For every vertex the neighbor rows and its own row are independent, since there are at most $\ell$ of them. Every $h^k_i$ on a matching edge must vanish. Since a mode contains at least $c$ full-spark endpoints, $w_k=0$ for every $k$. Thus the mode columns are independent modulo the $P_i$ columns. On the actual scalar quotient the edge map is injective, so $\alpha$ and the edge rows kill the entire quadratic sector.

\section{Uniform skew witnesses and infinite unordered families}
\label{sec:slopes-v3}

\begin{lemma}[Uniform skew active determinant]\label{lem:skew-active-v3}
For every odd $p\ge3$ and $c=p-1$, the active square witness required by Corollary~\ref{cor:local-v3} exists.
\end{lemma}
\begin{proof}
Choose a skew matrix $(a_{ij})$ with all off-diagonal entries nonzero, for example $a_{ij}=j-i$. The axis cuts leave $E=\binom p2$ off-diagonal coefficients. Use the scalar forms $Q_i=t_i\sum_j a_{ij}t_j$, whose only relation is their sum zero, since an edge coefficient is $a_{ij}(\delta_i-\delta_j)$ for a linear combination with coefficients $\delta_i$. All $Q_i$ vanish at the axes and at the actual triple point on $i<j<k$ with coordinates $(a_{jk},-a_{ik},a_{ij})$. Represent any off-diagonal quadric by skew coordinates $K_{ij}=r_{ij}/a_{ij}$ for $i<j$. Its triple evaluation is a nonzero factor times the circulation $K_{ij}-K_{ik}+K_{jk}$. Modulo the $Q_i$ choose the unique gauge with $K_{ip}=0$ by subtracting a gradient. Take cuts on triples $\{i,j,p\}$ for nonconsecutive pairs of labels in $[p-1]$, then on every three consecutive labels. The first kill nonpath edge values and the second force consecutive path-edge values to be negatives. There are exactly
\[
 \binom{p-1}{2}-(p-2)+(p-3)=E-p
\]
independent actual square cuts by this explicit elimination. The scalar quotient has width $p$ and is spanned by the $Q_i$ and a further mode $R$ with alternating skew path matrix $K$ on the first $p-1$ labels and zero anchor row.

The vector coefficients $q_i$ of the $Q_i$ are taken modulo common translation. Their edge evaluations are $a_{ij}(q_i-q_j)$. For a dual relation of the two endpoint rows, orient and rescale each row coefficient by $a_{ij}$, and write these coefficients as the off-diagonal entries of $L$, with diagonal minus its row sum. The coefficient on the $q_j$ baseline is $-(XL)_j$, where $X$ is the $c$ by $p$ matrix of normals. Hence its exact left relations are $XL=0$, $L\mathbf1=0$. Since $c=p-1$, write $L=\lambda v^{\mathsf T}$ with full-support Gale kernel vector $\lambda$, $\sum v_i=0$. The remaining $R$ mode sends this relation to $X\operatorname{diag}(\lambda)Kv$. It vanishes precisely when $Kv$ is proportional to $\mathbf1$, since $X\operatorname{diag}(\lambda)$ has kernel spanned by $\mathbf1$. This is degeneracy of the skew restriction to the sum-zero space. In the basis $e_i-e_p$ its matrix is the skew tridiagonal path of order $p-1$. Its Pfaffian is a product of the disjoint path-pair edge weights, all nonzero: expand at vertex 1, whose only neighbor is 2, and repeat. Thus it is nondegenerate for odd $p$, so $v=0$. The edge rows are independent, and their number $p(p-1)=cp$ equals the remaining column dimension. The scalar cuts and edge constraints are therefore jointly full rank. All points and minors are actual; no finite determinant premise remains. The restriction to odd $p$ is intrinsic to this skew construction, not a generic nonexistence result for even $p$.
\end{proof}
\begin{theorem}[Certified rational slopes]\label{thm:slopes-v3}
Choose any even integer $h\ge4$ and an odd integer $3\le j\le h-1$. Let $\ell$ be even, $\ell\equiv1-j\bmod h$, and put
\[
 b=(h+1)(\ell+1),\qquad a=\frac{h C_b}{h+1}-b+1,\qquad p=b-2.
\]
Assume the explicit inequalities
\[
\begin{gathered}
 \ell\ge h+2,\qquad (h-j)p\ge j^2(h+1),\\
 (h(j-2)-2)\ell+(j-1)(h-2)-4h\ge0.
\end{gathered}
\]
Then every secant order of $X_{a-1,b-1}$ has its expected dimension. Every admissible $(h,j)$ yields an infinite congruence family; in particular there are infinitely many certified slopes.
\end{theorem}

\begin{proof}
The active witnesses in Corollary~\ref{cor:local-v3} at $(c,p)=(h,h+1)$ have the following nonzero ordered determinants over $\FF_{65521}$:
\begin{center}
\begin{tabular}{rrrrrr}\toprule
$h$&4&6&8&10&12\\
Determinant&14828&47331&57539&37550&3156\\\bottomrule
\end{tabular}
\end{center}
These independent finite examples use lexicographic edges and a deterministic xorshift32 sequence initialized at hexadecimal 9e3779b9. They are illustrative only: Lemma~\ref{lem:skew-active-v3} supplies the required active witness for \emph{every} even $h\ge4$.

Set $W=C_{b-1}$, $D=hW/(h+1)$, $A=D-b+2$, $B=b-1$. The integers $D$ and $d=hC_b/(h+1)$ are multiples of $h$ because $h$ is even and $b$ odd. Then $A\equiv j\bmod h$, $a\equiv j-1\bmod h$, and the ordinary predecessor critical orders and remainder are
\[
 t=((h+1)A-j)/h,\quad T=t+1,\quad r=jD/h>0.
\]
The target critical orders are $s_-=((h+1)a-(j-1))/h$, $s_+=s_-+1$. At $s_-$ simple substitution gives
\[
\begin{gathered}
 p=s_--T=b-2=(h+1)\ell+h-1,\qquad c=a-A=h\ell+h-1,\\
 q=p-c=\ell,\qquad f=2,\qquad
 w_{\rm old}=W-t=((h+1)p+j)/h,\\
 w=W-T=((h+1)p+j-h)/h,\qquad u=w-p=((h+1)\ell+j-1)/h .
\end{gathered}
\]
At $s_+$, $p'=p+1$, $q'=\ell+1$, $f'=1$, $u'=u-1$, with $c,w$ unchanged. The pair lies in the balanced unordered region because $2b-1<d<C_b$.

\paragraph{Unconditional trace ranks.}
Split $A$ into $(A-j)/h$ blocks of width $h$ with $h+1$ assigned old double points each, and a remainder width $j$ with $j$ assigned points. The active certificate and Corollary~\ref{cor:local-v3} apply at both widths $w_{\rm old},w$, since they lie in $[h+1,(h+1)(p-h+1)]$. Each main block has old residual $h w_{\rm old}-(h+1)(B-1)=j$; the marked simple cut kills this entire residual. Its horizontal image is a coordinate $j$-plane by the balanced cross construction. In the remainder the normals are independent, and each component has one scalar double condition, whose dimensions follow by the scalar argument above ($w\ge B-1=p$). Summing these actual local dimensions proves the predecessor lower rank.

For the predecessor upper rank assign the new marked first vector just to the remainder; main blocks are already injective after the marked simple cut. In the remainder kill active coefficients by axes and pair-sums, and free/free coefficients by a square basis. Keep $w$ cross modes, imposing the other cuts by the degenerate actual square construction. Lemma~\ref{lem:cross-v3} gives residual dimension
\[
 \max(0,jw-(j+1)(B-j-1)).
\]
It is zero by $(h-j)p\ge j^2(h+1)$, which is exactly $jw\le(j+1)(p-j)$. All local opens intersect, so both ordinary trace ranks are established without an inductive assumption.

For the lower $M$ pivots, select $\ell$ main blocks with $e_i=1$ and all other $e_i=0$. There are at least $\ell$ main blocks, as $(A-j)/h=(\ell+1)(b-1)/2-(b-2+j)/h$. Take $\varepsilon_i=1$ in the remainder. For the selected blocks the quota inequality of Lemma~\ref{lem:quotas-v3} reads $h+1\le j+h-2$, true by $j\ge3$. At the remainder it reads $j\le2j-1$. Other quotas hold trivially. Thus independent $\beta$, pure-horizontal $\gamma$ and $M$-only $\delta$ rows are available.

\paragraph{Lower signed matching graph.}
Take a positive bipartite block of equal sides $m_0=\ell+1$ and a negative block of sides $n_0=((h-1)\ell+h-4)/2$ and $n_0+1$. Make the positive block from $\ell$ cyclic perfect matchings and two extra edges at two reserve left labels. The negative block, indexed cyclically on the smaller side, joins each large-side label $k$ to the $\ell$ consecutive labels starting at $k\ell\bmod n_0$. Thus every large-side degree is $\ell$, and exactly $\ell$ small-side vertices have degree $\ell+1$, the others $\ell$. Reserve $\ell-2$ of the high-degree negative left labels. All reserves are mutually nonadjacent, have degree $\ell+1$, and every degree-$\ell$ active has at least two active neighbors. Each block has maximum degree $\ell+1$ and therefore admits a proper matching coloring with $\ell+1$ colors (complete to a regular bipartite multigraph, then apply Hall's theorem repeatedly). Extend to $u$ colors and balance them within each block by swapping colors along an alternating path whenever the class sizes differ by at least two. The sum of squared sizes strictly decreases, so the procedure terminates at equitable sizes. Pair the ascending sizes of one sign with descending sizes of the other to balance total mode sizes. Each sign block has at least $u$ edges, so no sign is empty. The total edge count $E=(p+1)\ell/2+2$ satisfies
\[
 u\lfloor(c-1)/2\rfloor-E
 =\frac{(h(j-2)-2)\ell+(j-1)(h-2)-4h}{2h}\ge0 .
\]
Thus every mode leaves at least $\ell+1$ labels untouched; at least one is active. Each unmarked pair lies in a clean $K_6$: for a within-block pair append four independent vertices of the other sign, and for cross-sign pairs extend each to an independent triple in its own bipartite block. The opposite-sign matching-edge union has no other marked edges. A clean four-subset of reserves is available.

Section~\ref{sec:matching-v3} now gives independent edges and full scalar contraction on the actual width $p+u=w$ quotient with one free axis, including full gradient rank at a clean four-subset. Its singular quotient has dimension $w-(p-1)>0$. The zero-width extension produces one more free axis and an additional independent gradient with the same width $w$. Hence the remaining vertical $\gamma$ and $\alpha$ pivot independently on the quadratic sector. Scale the freely specifiable $G'$ in $\delta$ by $\lambda$ and divide those rows by $\lambda$ before passing to $\lambda^{-1}=0$. The $\delta$ leading rows pivot on $M$, alongside the beta and pure-horizontal gamma rows constructed earlier. The remaining rows have independent quadratic pivots, so the block minor of the full residual is nonzero. Its leading coefficient lifts; Section~\ref{sec:mixedtrace} proves the full lower critical rank.

\paragraph{Upper signed matching graph.}
At $p'=p+1$ take one isolated label. The positive block has size $2\ell+2$ and is $\ell$-regular bipartite as before. On the other $N=(h-1)\ell+h-3$ labels (an odd number) take the circulant graph of distances $1,\dots,\ell/2$ in either direction. At $v=0$ remove its edges to $+\ell/2,-\ell/2$, and join those two vertices, formerly nonadjacent at distance $\ell$. The resulting graph has maximum degree $\ell$ and one vertex of degree $\ell-2$. Vizing's theorem supplies a palette of $\ell+1\le u'$ colors; use the equitable recoloring and complementary pairing just described. Both sign blocks have at least $u'$ edges. The total
\[
 E'=p\ell/2-1,\qquad E'-u'(c+1)/2=(h-1-j)(\ell+1)/2
\]
shows that every mode covers at least $c+1$ vertices. Clean $K_6$'s exist as before: in the negative block independent triples can be chosen at step $\ell+1$ and quadruples at step $\ell/2+1$; their circular distances exceed $\ell/2$ and are not $\ell$ since $N\ge3\ell+1$, $\ell\ge6$. For an isolate pair append four from the opposite block to the other endpoint. The signed four-slice scalar quotient is therefore actual. With $q'=\ell+1$ the one-isolate criterion of Section~\ref{sec:matching-v3} applies, making $\alpha$ injective on the quadratic sector. Since $f'=1$, $\beta$ alone kills $M$ ($T>A$, and the generic first-coordinate vectors span). Hence the residual kernel is zero; the actual predecessor ranks already proved lift this upper critical rank. Deleting lower tangent blocks and adding upper ones gives all orders.

Each residue progression allows arbitrarily large $\ell$; the two nonconstant inequalities have positive leading coefficients for the indicated $h,j$, so they hold eventually. The result is not an extrapolation from numerical tests.
\end{proof}
\begin{table}[htbp]\centering
\caption{Examples: smallest $b$ satisfying the displayed sufficient inequalities at the first five slopes.}\label{tab:slopes-v3}
\begin{tabular}{r|rrrrr}\toprule
$h\backslash j$&3&5&7&9&11\\\midrule
4&55&--&--&--&--\\
6&77&189&--&--&--\\
8&135&117&459&--&--\\
10&209&187&275&913&--\\
12&299&273&247&377&1599\\\bottomrule
\end{tabular}
\end{table}

\section{Separate upper-critical theorems}\label{sec:upper-v3}
The following are upper critical ranks only. They are not another all-order classification.

\begin{lemma}[Polar split packing]\label{lem:polar-pack-v3}
Suppose the $c$-component scalar quotient on an old space has zero kernel after its edge and square constraints. Adjoin $f$ free axes and choose a general $q_0$-plane in the $q$-dimensional Gale space. On an actual-point extension retaining $k$ new scalar modes, $0\le k\le\lfloor q_0 f/c\rfloor$, the selected $q_0 f$ polar rows can be injective. At $k=\lceil q_0 f/c\rceil$ they can instead be surjective.
\end{lemma}
\begin{proof}
Every restriction of the selected Gale plane to at most $q_0$ root labels is surjective generically by full spark. Write $q_0=tc+d$, $0\le d<c$ and give every axis $t$ disjoint $c$-label groups of scalar indicator covectors. When $d>0$, use an additional disjoint pool of $c$ labels (possible because $q_0\le p-c$), partition the concatenation of the $f$ lists of $d$ residual slots into consecutive bins of $c$ slots, and retain all complete bins; for the row-full assertion retain also the final partial bin. Label each bin's slots by the pool; an axis has at most two chunks with disjoint label supports. All chosen scalar indicators on an axis are independent on $U$ because an unused label remains. Extend them to the old space and use actual points $v_i$, $v_i+h$ for a basis of their annihilator, and all $v_i+v_j$. These eliminate every unretained new coefficient and preserve the base restriction. The residual is one independent vector per chosen indicator.
To merge the vectors of chunks in a bin choose a tree of its axes. If possible use an interior axis as center (it has no other residual chunk). A final partial bin meeting multiple axes has a last axis with no other residual chunk, which can serve as center. Otherwise a complete bin has two boundary chunks of sizes $a,b>0$ with $a+b=c>d$, so neither is covered by the other's alternate chunk, of size $d-a$ or $d-b$. For each tree edge choose one label in each current chunk outside the other axis's alternate chunk. The root-coordinate difference $h$ of these labels annihilates all other indicators. Add the actual point $v_i+v_j+h$: after the prior pivots its equation is exactly the difference of the two vector multipliers, with right-hand side determined by the old coefficients. Tree incidence rows are independent, merging each bin into one vector. Each complete bin and each full group is read by $c$ independent normal contractions in the selected Gale coordinates. The incomplete bin is read by its fewer independent contractions. This gives the asserted ranks. Retain any subset of complete modes to get every smaller $k$. All eliminations are made by actual square rows.
\end{proof}

For $c=2$ the edge constraints kill the entire old restriction on $U$, since edge squares are a basis and each has two independent endpoint normals. Let $E=\binom p2$, $w=C_B-T$, $D_Q=2(w-E)$. If $D_Q>0$, Lemma~\ref{lem:polar-pack-v3} gives injectivity on $Q$ after assigning $q_Q=\lceil D_Q/f\rceil$ Gale rows per axis, provided $q_Q\le q$. Scale their freely chosen $M$ coefficients to zero and those of the complementary $q-q_Q$ Gale rows to infinity (divide the latter rows by the scale). The limiting system separates $Q$ and $M$; the latter has $(A-q+q_Q)f$ unknowns after the complementary Gale equations. Its $T$ generic rank-one beta evaluations attain full column rank if
\[
 T\ge(A-q+q_Q)f.
\]
Indeed rank-one tensors span the dual of the remaining product space, and the rank requirement is a nonempty open in the actual trace parameters, as are the $Q$ conditions. If $w\le E$ the same conclusion applies with $q_Q=0$, since one may kill all new coefficients and retain a scalar subspace of the old edge-square span. This proves an actual upper-column criterion rather than a numerical budget.

A stronger simultaneous criterion uses a product polar image. For $c=2$ and $0<D_Q\le qf$ write $D_Q=fq_0+j$, $0\le j<f$, and set $q_i=q_0+1$ on $j$ axes, $q_i=q_0$ elsewhere. Choose $q$ root labels giving an isomorphism of Gale coordinates; use the first $q_i$ on axis $i$. There are an even number of odd $q_i$, and assume their common odd size is at least three. On an even axis partition the selected labels into pairs. Pair the odd axes: on the first put singleton 1 and pairs $(2,3),\dots,(s-1,s)$, on the second pairs $(1,2),\dots,(s-2,s-1)$ and singleton $s$. Take actual square extensions as in the lemma. For each odd-axis pair, add a merge point $v_i+v_j+h$, with $h$ alternating $+1,-1,\dots,+1$ on the $s$ labels and $-1$ on an unused label. Each ordinary pair indicator vanishes at $h$; the two singletons evaluate to one. The new equation identifies the two singleton multipliers with opposite signs. Thus the polar image is exactly the product of coordinate subspaces $D_i$ spanned by the first $q_i$ Gale coordinates: each pair or merged singleton is read by two independent normal contractions. The $T=fp+\binom f2-D_Q/2$ actual square cuts consist of $p-\lceil q_i/2\rceil$ pure-axis points at axis $i$, all pair points, and the additional odd-axis merge points.

Choose $G'$ projecting the $A$ first coordinates onto these $q$ Gale coordinates. Eliminate $Q$ using its injective product polar map. The remaining column $M(v_i)$ lies in a nested coordinate subspace $\Lambda_i$ of dimension $l_i=A-q+q_i$. Independent first vectors at the pure-axis beta points reduce this to general $K_i\subseteq\Lambda_i$ with
\[
 d_i=\max(0,l_i-p+\lceil q_i/2\rceil).
\]
If $d_i+d_j\le\max(l_i,l_j)$, their intersections vanish generically. Thus each ordinary pair or merge beta point projects to $v_i+v_j$, and its independent first vector can give any covector on $K_i\oplus K_j$, in particular one supported on either endpoint. The remaining rows are edges of a complete graph on the $f$ axes with an extra matching on the odd axes. Hall's theorem assigns $d_i$ distinct incident rows to each vertex whenever for every $S$ of size $s$,
\[
 \sum_{i\in S}d_i\le sf-s(s+1)/2+\lceil |S\cap O|/2\rceil ,
\]
where $O$ is the set of odd axes. The base complete-graph incidence is exact, and the matching incidence is at least the last term. The assigned beta rows kill $M$, after which $Q=0$. All points used are actual, and all rank opens intersect the ordinary trace ranks. Moving gamma rows, when present, are unnecessary for this criterion.

\begin{theorem}[Even offset, upper order only]\label{thm:even-upper-v3}
For every even $b\ge6$ and $a=b+2$, the upper critical secant order has its expected dimension.
\end{theorem}
\begin{proof}
Take adjacent predecessor $A=b,B=b-1$, which has expected ranks by Abo \cite{A10}; its critical order is exactly $T=t=b^2/4$, remainder zero. Write $b=8m+2k$, $0\le k\le3$. The target quotient is
\[
 \frac{aC_b}{a+b-1}=\frac{b^2}{4}+\frac{5b}{8}+\frac{3b}{16b+8}.
\]
Thus $p=5m+k+1$, $f=3m+k-1$, $w=b^2/4-b/2$, and
\[
 D_Q=7m^2+6mk+k^2-13m-3k .
\]
When $m\ge3,f\ge10$,
\[
 D_Q/f=\frac{7m}{3}+\frac{11k-32}{9}
              -\frac{2(k-4)^2}{9f}.
\]
It follows that $q_0=\lfloor D_Q/f\rfloor\ge3$ and $q-D_Q/f>1$, so the product construction applies. The total surplus beta rows after elimination is
\[
 T-((f+2)f+D_Q)=(13-4k)m+(3k-k^2+1)>0 .
\]
The two possible demands $d_i$ arise by clipping $-2m+q_i+\lceil q_i/2\rceil$ at zero, so have spread at most two. If a raw value is negative then all demands are at most two, and the pair and Hall inequalities hold for $f\ge10$. Otherwise their sum is at most $\binom f2+|O|/2\le f^2/2$, so $d_{\max}\le f/2+2$; also $l_i=f+2+q_i\ge f+5$, implying all pair inequalities. For Hall, if $d_{\max}\le f/2$, every proper subset has base incidence at least $|S|f/2$, and the full set uses the total bound. Otherwise $d_{\min}>f/2-2\ge3$, while subsets of size at most $f-5$ have incidence per vertex at least $f/2+2$. For a larger set the complement has fewer than five vertices; its internal complete-graph plus matching edges are at most half the square of its size, hence at most twice its size. Subtracting these edges and the complement demands from the total bound proves Hall. 

For completeness the remaining values $6\le b\le26$ give:
\begin{center}\small
\begin{tabular}{r|rrrrrrrrrrr}\toprule
$b$&6&8&10&12&14&16&18&20&22&24&26\\
$p$&4&6&7&8&9&11&12&13&14&16&17\\
$f$&2&2&3&4&5&5&6&7&8&8&9\\
$D_Q$&0&-6&-2&4&12&2&12&24&38&24&40\\\bottomrule
\end{tabular}
\end{center}
For $b=6,8,10$ the $Q$ sector is injective with no Gale expenditure; $T\ge(A-q)f$. For the positive $D_Q$ cases except $b=14$ direct substitution gives $q_Q\le q$ and $T\ge(A-q+q_Q)f$ in the split criterion. At $b=14$ use the product criterion with three axes of $q_i=2$ and two of $q_i=3$, giving $l_i=9,10$, demands $1,3$ and two odd axes. Then the pair inequalities and Hall follow directly by the six possible total subset sizes and the two demand counts. The mixed trace lift proves every stated upper rank. Neither this calculation nor the theorem gives the lower critical order.
\end{proof}

The accompanying upper-order controls also verify other pairs with the pure split and product criteria. In the numerical census for $b\le200$, 119 of 190 selected alpha-deficient $c=2$ upper candidates have actual upper witnesses from their union, including overlapped cases. The integer test and the proofs above are separate: the finite census does not extrapolate to other $b$.

\paragraph{Additional actual trace theorem.}
Another independent route applies near the unbalanced boundary. For $B\ge5$, put $E=\binom B2$, $0\le k\le\lfloor E/B\rfloor$, $A=E-k$, $t=E$, $r=E-kB$. The predecessor has full lower rank and at an additional marked point its actual horizontal image has rank $r$; when $r>0$ its vertical rank on the Euler-zero contracted space is $\min(r-1,B-1)$. Specialize to all points $e_i+e_j$; the scalar square annihilator is spanned by $P_i=t_i^2-(\sum_jt_j)t_i/2$. At $e_i+e_j$ the singular scalar quadrics have coefficients proportional to the vector $v_{ij}$ with $+1$ at $i,j$ and $-1$ elsewhere (differentiate the displayed basis). For a rank-$A$ first-coordinate matrix $X$, the remaining coefficients have the form $\lambda_{ij}v_{ij}$ and obey the Gale equations $\sum_e Z_{e,k}\lambda_e v_e=0$. Partition the edges into $\lfloor E/B\rfloor$ independent $B$-sets and an independent remainder in the unsigned incidence matroid. This partition exists by the matroid partition theorem: the incidence rank of a connected nontrivial component is its vertex count for a nonbipartite component and one less for a bipartite component, by the alternating equations on a left annihilator. For odd $B$ with $m=(B-1)/2$, every subset has at most $m$ times its rank edges by the complete and complete-bipartite edge bounds. For even $B$ with $m=(B-2)/2$, $r_0=B/2$, the required bound is $m\rank+\min(\rank,r_0)$: for rank at most $r_0$ use the $(m+1)$-fold bound; for larger rank, if there is a spanning nonbipartite component the bound is just $E$, otherwise each component has at most $m$ times its rank edges by the same edge bounds. The stated partition follows. The transform from unsigned incidence to $v_{ij}$ is $2I-J/2$, invertible for $B\ne4$.

Choose $k$ full sets, use their indicators as Gale vectors, and give each leftover label a separate independent first coordinate. The selected Gale equations kill exactly $kB$ amplitudes, leaving $r$. At the marked point $\mathbf1$, every residual scalar evaluation is $(4-B)(1-B/2)\ne0$, so horizontal evaluation injects. A first vector nonzero on every leftover coordinate contracts onto a subspace of rank $\min(r,B)$ because the leftover groups contain a full basis unless only the independent remainder is left. The derivative matrix of the $P_i$ at $\mathbf1$ is $(2-B/2)I-J/2$, invertible for $B\ge5$, so the vertical rank on the Euler-zero contraction is $\min(r,B)-1$. All ranks persist generically by nonzero minors. We finish the upper application explicitly. If $\alpha$ is injective, $Q=0$ and the Gale equations restrict $M$ to $\Lambda\otimes F^*$, $\dim\Lambda=L=A-q$. After $T$ beta rows the kernel has dimension $K=\max(0,Lf-T)$. On it the marked complete bilinear jet
\[
 M\mapsto (M(-,v_*),M(x_*,-))
\]
has rank $\min(K,L+f-2)$: its kernel before the other $T-1$ rows is $(\Lambda\cap x_*^\perp)\otimes(F/\mathbb K v_*)^*$ of dimension $(L-1)(f-1)$, and the remaining generic decomposable beta rows cut that to dimension $\max(0,(L-1)(f-1)-(T-1))$. Let $J_0$ be the Euler-zero part of the actual trace image, of dimension $r-1$, horizontal projection rank $h_0-1$, and vertical projection rank $v_0$. Euler evaluation is nonzero at general marked points. The exterior active space and the independent Gale coefficients give independently general product restrictions of codimensions $q$ and $p-1$ on these horizontal and vertical spaces respectively, while $J_0$ itself is fixed. Two row spaces of ranks $H,V$ spanning a dimension-$R$ space contribute combined rank $\min(R,q+p-1,q+V,p-1+H)$ under generic quotas $q,p-1$: first choose a generic $\min(q,H)$-plane, whose intersection with the second has dimension $\max(0,\min(q,H)+V-R)$, then choose the second quota in the quotient. Thus the actual intersection has dimension
\[
 I=\max(0,r-q-p,r-h_0-p+1,r-1-v_0-q).
\]
The remaining moving constraint forces the M-jet into this intersection. Full upper rank follows if $K=0$, or if $K\le L+f-2$ and $I=0$.

For $b\ge6$ take $a=b(b-2)/2$ when $b$ is even and $a=(b(b-2)-1)/2$ when odd. The upper critical order is $s=\binom b2$ since its excess over the quotient $aC_b/(a+b-1)$ is respectively $b/(b^2-2)$ or $2b/(b^2-3)$, both between zero and one. Choose $A=a-b+3,B=b-1$. Then $t=\binom B2$, $k=t-A$ equals $(B-3)/2$ for odd $B$ and $(B-2)/2$ for even $B$; $r=B$ or $B/2$ respectively. The actual trace theorem above gives $h_0=r$, $v_0=r-1$ and both required predecessor ranks. Now $p=b-2$, $c=b-3$, $q=1$, $f=2$, $w=p$. The width-$p$ quotient comprised of the $P_i$ modes has injective edge map by the full-support Gale argument of Section~\ref{sec:matching-v3}; hence $\alpha$ is injective. Since $L=A-1$ and $T=t+1\ge L$, $K\le L=L+f-2$; also $r\le B=q+p$, so $I=0$. This proves the claimed upper critical rank in this entire near-unbalanced family. It may overlap known results and has no lower-order implication. 

\section{An asymptotic unordered range}\label{sec:unordered-v6}

Put \(B=n+1\), \(a=m+1\), \(C_B=\binom{B+1}{2}\), and let
\(w=C_B-s\) denote the surplus dimension of the scalar quadratic system.
We first extend the color argument of Version~2 to bounded unordered ratios.

\begin{theorem}[Bounded-ratio color cascade]\label{thm:bounded-ratio-v6}
For every integer \(K\ge1\), if
\[
 B\ge64(K+1)^2,\qquad B\le a\le KB,
\]
every order \(s\ge1\) has its expected dimension.
\end{theorem}
\begin{proof}
Use Proposition~\ref{prop:cascade} with \(v=0\) at either critical
order \(s\in\{\lfloor aC_B/(a+B-1)\rfloor,
\lceil aC_B/(a+B-1)\rceil\}\).
In its notation \(b=B\), \(t=\lfloor s/a\rfloor\), and
\[
 t\ge\frac{B}{2(K+1)}-2,\qquad
 t\le B/4+1,\qquad s<C_B.
\]
The last inequality follows from \(C_B(B-1)/(a+B-1)>1\).
The threshold on \(B\) implies \(t\ge B/[3(K+1)]\),
\(t-1\ge B/[4(K+1)]\), and hence
\[
 c=\binom t2\ge B^2/[24(K+1)^2]>2B.
\]
At either critical order the absolute slack \(|\delta|\) of
\eqref{eq:cascade-dims} is at most \(a+B-2\le2a-2\).
Use the balanced cyclic choices \(e_i,l_i,z_i\) preceding
Proposition~\ref{prop:cascade-big}, with the unused-column and
omitted-row counts each at most two and only one family nonzero.
The transfer recurrence gives \(0\le x_j\le B-1\) by the interval-sum
argument for \eqref{eq:cascade-transfer}. Also
\(\Delta\ge-2\), so
\(h_i^{\rm raw}-l_i\ge c-B-3>0\), and \(c_j-z_j>B-1\).
Thus the donors have the required capacity.

Use \(L=4(K+1)\) as the star-count cap in the cascade criterion.
We have \(L\le t-1\), and every transfer \(0,\ldots,B-1\) is a sum
of at most \(L\) distinct star sizes from \(1,\ldots,t_j-1\).
Indeed the sums of exactly \(l\) such sizes form the entire interval
\([l(l+1)/2,l(2t_j-l-1)/2]\); these intervals adjoin or overlap for
\(0\le l\le L\), and the largest sum is at least
\[
 L(t-1)-\binom L2
 \ge 2B-8(K+1)^2-10(K+1)>B-1.
\]
Finally \(B-t_i-t_j\ge B-2t-2\ge B/2-4\ge L+1\).
All hypotheses of Proposition~\ref{prop:cascade} hold. Its two-step
specialization proves actual maximal tangent rank, not just rank of
an independently generic residual matrix. Apply
Lemma~\ref{lem:critical}.
\end{proof}

The following technical range is established in the accompanying
\emph{Sparse-width proof dossier}, whose lemmas and proofs are
identified below. The dossier is integral to this version's
high-width result; we do not replace its estimates by numerical
rank observations.

\begin{proposition}[Uniform sparse-width range]\label{prop:sparse-v6}
There are absolute constants \(D_0,N_0>0\) and \(\eta>0\) such that,
for \(B\ge N_0\) and every integral \(w\) satisfying
\[
 D_0\le d=2w/B\le\eta B,
\]
the order \(s=C_B-w\) has expected dimension for every \(a\ge1\).
\end{proposition}

\paragraph{Proof roadmap and location of the estimates.}
For clarity, we describe the dependency of this proposition on the
dossier, using its fixed identifiers W3L--W3U. Each estimate is
proved there on the actual scalar and first-factor parameter space,
with a nonempty Zariski-open rank condition; the exact arithmetic
controls are separate from these proofs.

At fixed \(s\), the two critical first dimensions are
\(\lfloor s(B-1)/w\rfloor\) and
\(\lceil s(B-1)/w\rceil\).
The scalar construction in W3H/W3Q uses a graph of retained
quadratic monomials, and a one-parameter deformation that includes
the active gradient rows. For each channel block of \(c\) channels
and \(p\) active labels, the difference between the two available
row and column dimensions is \(cw-p(B-1)\). A same-side partition
or a partition into two adjacent rational slopes reduces the
critical rank to a map from the positive-residual kernels to the
negative-residual stresses. This is a Schur-complement reduction
with independent cross-normal parameters (W3I, W3N), not a claim
that local residual maps have arbitrary orientations. The
first-order rank lift is the one in Lemma~\ref{lem:cascade-lift}.
For adjacent rational slopes the positive residuals \(f_s,f_L\)
and active lengths \(p_s,p_L\) obey the exact identity
\(p_L f_s+p_s f_L=w\).

There are three principal parts to the proof dossier.
\begin{enumerate}
\item W3L--W3S prove the moderate-width range
      \(D_0\le d\le\epsilon\sqrt B\) for absolute
      \(D_0,\epsilon>0\).
      W3L--W3M establish the shared-base radical-line and
      radical-plane transfer for \(w=t(B-1)+r\), \(0\le r\le t\).
      W3N--W3P then construct the Farey decomposition and prove
      primitive cofactor and determinantal-grade bounds using
      actual edge/label routing, vector-matroid intersection and
      homogeneous syzygy constraints. The graded argument does
      not assume independence of all exterior coordinates.
      W3Q--W3S resolve the remaining small-denominator and
      small-channel cases by projected stress incidence,
      oversampling, ghost rows and the exact binary and
      single-channel cuts. In particular W3S includes the
      residue classes not covered by the primitive cofactor
      argument.
\item W3T--W3U extend the matching and heavy-support cuts to the
      dense band \(\epsilon\sqrt B<d\le\eta B\).
      The graph in W3R has degrees differing from \(d\) by a
      bounded constant, codegrees at most \(d/10000\), and
      expansion at least \(.44d\) times the smaller side of a cut.
      W3U proves, on the actual leading scalar geometry, that a
      large target stress has projected span larger than \(3d\)
      outside a source of at most \(.46B\) active axes and up to
      100 additional stars. Its source test uses
      \(\lfloor2d\rfloor\) coordinates of maximum test degree
      \(\lfloor .05d\rfloor\); the endpoint and label-edge flows
      allow \(\lfloor1.5p\rfloor\) arbitrary initial deletions of
      ordinary rows, reserving the one possible sparse center.
      This gives codimension at least \(1.5p\) for the bad-source
      incidence, for residual-to-length ratio at most \(2.23\).
      In the opposite role the matching-ghost cut of W3T,
      with the uniform constant audit in W3U, gives codimension
      at least \(1.798p\) for ratio at most \(2.51\). These are
      projective incidence estimates using independently
      eligible scalar-row parameters, rather than a count of
      nominal block dimensions.
\item W3U, Section~5, makes these bounds simultaneous and closes the
      complete Farey decomposition. For the cap
      \(P=\lfloor .45 B\rfloor\), the larger denominator in a
      strict straddle is at least \(.22B\).
      If \(p_s<2000d\) the smaller numerator is bounded and
      repetitions can be grouped into active lengths between
      \(2000d\) and \(8000d\). In the difficult numerator-one
      target case the cap is reduced to \(\lfloor .4B\rfloor\).
      The exact residual identity and the counted available
      repetitions give a batch whose summed bad-incidence
      codimension is strictly larger than the projective
      parameter dimension \(f_L-1\) of the opposite stress
      or kernel. The exceptional mixed leftover is handled as
      an actual pair with \(O(d)\) residual, not by symmetry
      extrapolation. This covers the numerator-one source
      \(r>t\), the matching overload cases, and all same-side
      and strict-straddle possibilities.

      For each fixed batch, independence of its eligible scalar
      variables and the strict projective dimension inequality
      exclude simultaneous nonzero bad coordinates. All the
      relevant rank conditions hold on simultaneous nonempty
      opens: normalized graph-leading deformation and
      projectivization lift the empty incidence to the actual
      parameter space. If the coupled critical rank failed,
      a generic nonzero global kernel and cokernel would have
      active types; the finite-union argument of W3I and W3U
      permits a tuple with every coordinate of an active type
      nonzero. Varying the independent cross-normal parameters
      forces pairwise annihilation for the two active types,
      contradictory to the indicated batch exclusion. Thus the
      actual Schur map and hence the original tangent matrix
      have maximal rank at both critical first dimensions.
\end{enumerate}
All constants in this chain are taken in order: \(D_0\) sufficiently
large, \(\eta\) sufficiently small, then \(N_0\) sufficiently large,
as in W3U, Section~1. In particular no asymptotic term involving \(d/B\)
is presumed to vanish at fixed \(d/B\).
The complete proof and auxiliary lemmas of this proposition are
the files listed in the sparse-width portion of the reproduction
manifest; the preceding roadmap identifies rather than omits
the substantive incidence and capacity estimates.
Restriction of first-factor coordinates and extension by zero
coordinates, followed by generic openness, propagate the two
critical ranks to all first dimensions.

\begin{theorem}[All high surplus widths in the unordered orientation]\label{thm:high-v6}
There are absolute constants \(D_0,N_1>0\) such that for every
\(B\ge N_1\), \(a\ge B\), and integral order \(s\ge1\) satisfying
\[
 C_B-s\ge D_0 B/2 ,
\]
the secant has expected dimension. Orders \(s\ge C_B\) are
trivially of expected dimension. In particular every first
dimension in the range \(B\le a\le B^2/(2D_0)\) has expected
dimension at \emph{every} order when \(B\) is sufficiently large.
The constants are existential; no finite numerical bound on \(N_1\)
is asserted.
\end{theorem}
\begin{proof}
Choose the constants of Proposition~\ref{prop:sparse-v6},
increasing \(D_0\) to at least four, and let \(K=\lceil2/\eta\rceil\).
Take \(N_1\ge\max(N_0,64(K+1)^2)\) sufficiently large.
The proposition handles \(D_0\le2w/B\le\eta B\).
If \(2w/B>\eta B\), the critical first parameter
\(a_*=s(B-1)/w=(B-1)((B+1)/d-1)\) is less than
\((B+1)/\eta<KB\). Theorem~\ref{thm:bounded-ratio-v6}
handles \(B\le a\le KB\), including a spanning witness at \(a=KB\).
The reduced coefficient conditions after the independent scalar
evaluations have full row rank there; extending first-factor
vectors by zero coordinates preserves this row rank, and the
additional independent scalar evaluation conditions give the
expected full tangent rank for \(a>KB\).
If \(s\ge C_B\), the scalar square evaluations alone generically
span the full quadratic space, as in the earlier cascade proof.

When \(B\le a\le B^2/(2D_0)\), at either critical order
\(s=\lfloor aC_B/(a+B-1)\rfloor\) or its ceiling,
\[
 \frac{2w}{B}\ \ge\
 \frac{(B+1)(B-1)}{a+B-1}-\frac2B>D_0
\]
for sufficiently large \(B\) depending on \(D_0\).
Both critical orders are in the proved range and
Lemma~\ref{lem:critical} completes the claim.
\end{proof}

Theorem~\ref{thm:high-v6} reduces the remaining asymptotic unordered
problem to bounded surplus degree \(0<w<D_0B/2\), with the known
exceptions and existing small-width families considered separately.
It does not settle the critical arithmetic in this remaining range.

\section{Low widths: actual Boolean hypercycles}\label{sec:hypercycle-v6}

We next prove two new ranges within the bounded surplus-degree
region. They use a common scalar evaluation basis, rather than
independent abstract local normal spaces. In this section \(n=B-1\)
and
\[
  w=n+u,\quad s=C_B-w,\quad h=n/u,\quad R=s-a.
\]
We work with fixed \(0<\gamma\le 1/7\) and
\(\gamma n\le u\le n/7\); all lower bounds on \(n\) may depend on
\(\gamma\). The following are the precise secant conclusions.

\begin{theorem}[Logarithmic-period heterogeneous families]\label{thm:period-v6}
There exist constants \(c_\gamma>0,n_\gamma\) with the following
property. For \(n\ge n_\gamma\), \(\gamma n\le u\le n/7\) and
\[
 2\le q=\frac{u}{\gcd(n,u)}\le c_\gamma\log n,
\]
the order \(s=C_B-n-u\) has expected dimension for every \(a\ge1\).
In particular \(q\) need not be bounded as \(n\to\infty\).
\end{theorem}

\begin{theorem}[Arbitrary remainders outside a shrinking band]\label{thm:offband-v6}
In the same range of \(n,u\), without a restriction on their
greatest common divisor, put \(K=\lfloor c_\gamma\log n\rfloor\)
with \(c_\gamma>0\) sufficiently small.
For \(0\le R<s\), if
\[
       |s-R(h+1)| K>4R,                              \tag{*}\label{eq:offband-v6}
\]
the secant at order \(s=C_B-n-u\) and first dimension \(a-1=s-R-1\)
has expected dimension.
The same is true trivially if \(a\ge s\).
The unproved band for the arbitrary-remainder assertion includes
both critical first dimensions when \(n\) is large. Its width in
\(R/s\) is \(O_\gamma(1/\log n)\).
\end{theorem}

\subsection{Scalar configurations and exact Gale criterion}

A balanced cycle with \(q_0\ge2\) groups and \(N_0\) affine variables
has integers
\[
 h_i=\lfloor(i+1)N_0/q_0\rfloor-\lfloor iN_0/q_0\rfloor,
 \qquad p_i=h_i-1,\qquad i\pmod{q_0}.
\]
It has boundary variables \(z_i\) and disjoint private sets \(X_i\)
of \(p_i\) variables. The private sets are disjoint from boundaries,
and each group touches \(X_i,z_i,z_{i+1}\).
We use either a single cycle of length \(u\) and \(n\) variables,
or disjoint cycles of common exact ratio \(N_0/q_0=n/u\)
totaling \(u\) groups and \(n\) variables. In a cycle of length two,
the groups touch the same two distinct boundaries but have
different private sets; all arguments below still apply.
Set \(H=\lceil 1/\gamma\rceil\), so \(6\le p_i\le H-1\).

In the affine chart of the second factor impose the quadrics
\[
 f_v=x_v^2-x_v,\qquad
 g_i=\big(\textstyle\sum_{v\in X_i\cup\{z_i,z_{i+1}\}}x_v-3\big)
       \big(\textstyle\sum_{v\in X_i\cup\{z_i,z_{i+1}\}}x_v-4\big).
\]
Our point set consists of \emph{all} Boolean configurations
satisfying these equations. Every boundary assignment is allowed;
given it, the private set of group \(i\) ranges through the two
layers of weights \(k_i,k_i+1\), where \(k_i=3-z_i-z_{i+1}\) and
\(1\le k_i\le3\le p_i-2\). Conditional choices at distinct groups
are independent.

\begin{lemma}\label{lem:scalar-hypercycle-v6}
The space \(W\) of quadrics vanishing on this entire configuration
is the span of the \(n+u\) quadrics \(f_v,g_i\), which are independent.
Thus its scalar evaluation rank is \(s=C_B-n-u\).
At every point its chart derivative map \(W\to\mathbb K^n\) is onto,
and its kernel \(L_\omega\) of dimension \(u\) has basis
\[
 k_i=g_i-\sigma_i\sum_{v\in X_i\cup\{z_i,z_{i+1}\}}
                \varepsilon_v f_v,\qquad
 \sigma_i=2\sum_{v\in X_i\cup\{z_i,z_{i+1}\}}x_v-7,\quad
 \varepsilon_v=2x_v-1 .
\]
\end{lemma}
\begin{proof}
Modulo \(f_v\) there is a unique multilinear representative of
degree at most two. We use the elementary two-layer fact that the
multilinear quadrics on \(p\) coordinates vanishing at all Boolean
vectors of weights \(k,k+1\), \(1\le k\le p-2\), are multiples of
the multilinear representative of \((\sum x-k)(\sum x-k-1)\).
To see this, write the coefficients as \(c,b_i,c_{ij}\).
Comparing replacement of coordinate \(i\) by \(j\) in a common
subset of size \(k-1\) or \(k\) gives
\(b_i-b_j+\sum_{\ell\in S}(c_{i\ell}-c_{j\ell})=0\).
Compare \(S\) and \(S\cup\{\ell\}\), with \(\ell\notin S,i,j\).
All pair coefficients agree; then all linear coefficients agree,
and the two roots determine the weight polynomial. This also
proves that the two layers affinely span their private space.

Apply this fact to a vanishing multilinear quadratic while
holding all exterior variables of group \(i\) fixed. Its scalar
multiple of the two-layer polynomial is constant independently
of exterior choices: any internal private pair coefficient
determines it (the corresponding coefficient of \(g_i\) is two).
Subtract that multiple of \(g_i\). All remaining private
coefficients are affine functions of exterior variables and
vanish there. The exterior feasible projection is affine-full
by the independent affine-full private choices at fixed boundaries,
and by the unrestricted boundary cube. Hence these coefficients are
zero. Iterate; the final boundary-only polynomial vanishes on the
full cube and is zero. Independence follows from the private pair
coefficients and the independent square reductions.
The derivatives of \(f_v\) are the invertible diagonal entries
\(\varepsilon_v=\pm1\), and the displayed kernel vectors follow
by differentiation. Their distinct \(g_i\) coordinates make them
independent.
\end{proof}

Choose a scalar evaluation basis \(\mathcal E\) of \(s\) points of
this finite domain, so \(W\) and all displayed local kernels stay
unchanged. For \(1\le a\le s\), let \(Z\) be a full row rank
\(R\times s\) Gale matrix with columns \(\zeta_j\); choose the
first-factor vectors as the columns of a matrix whose row space
is the annihilator of the row space of \(Z\). Generically these
columns are nonzero. If \(R=0\) use independent first-factor
vectors directly.

After the \(as\) independent scalar rows have been removed, the
remaining tangent coefficient map has source
\(\mathbb K^{a*}\otimes W\) and \(sn\) derivative rows.
A left null vector determines at each point a functional on \(W\)
annihilating \(L_{\omega_j}\); these are arbitrary such functionals
by local derivative surjectivity. The compatibility with all
first-factor coordinates says that their matrix factors through
\(Z\). Hence left nullity equals
\[
   Rw-\dim\sum_{j=1}^s \zeta_j\otimes L_{\omega_j}.
\]
Since \(Rw-su=sn-aw\), maximal tangent rank is equivalent to
\begin{equation}\label{eq:gale-v6}
        \dim\sum_j \zeta_j\otimes L_{\omega_j}
             =\min(su,Rw).
\end{equation}
This equivalence is exact, with the same scalar basis and Gale
array for all groups. If \(a>s\), choose independent first-factor
vectors and extend coordinates, giving all \(sn\) derivative rows
independent. No general-position assumption on independently
chosen kernel subspaces is used.

\subsection{A quantitative density lemma for local supports}

Multiply \(k_i\) by \(\sigma_i\). In its private-plus-\(g_i\)
coordinate space of dimension \(h_i\), it has coordinates
\((\sigma_i,-\varepsilon_{X_i})\); the retained boundary
coefficients are \(-b_i,-b_{i+1}\), \(b_i=2z_i-1\).
The sum of its private-plus-\(g_i\) coefficients is
\(A_i+b_i+b_{i+1}\), where \(A_i=p_i-5>0\).
For a collection \(J\) of groups we may retain any subset of
their boundary coordinates and always retain all their private
and \(g_i\) coordinates. Let \(V\) be the resulting support
space; for \(A\subseteq J\), \(V_A\subseteq V\) is the union
of full supports of exactly those groups. Write \(d_A=\dim V_A\),
\(d_V=\dim V\), and \(k=|J|\). At each state \(\omega\) the resulting
\(k\) lines span a subspace, again denoted by \(L_\omega\).
Its intersection with \(V_A\) has dimension \(|A|\), since the
private-plus-\(g_i\) coordinates are unique to group \(i\).
We equip the domain with the probability \(P\) of independent
fair boundary bits, fair independent choice between the two
private layers conditional on boundaries, and uniform independent
states within the chosen layers.

\begin{lemma}[Exact distributional support maximum]\label{lem:density-v6}
For \(0<\tau<1/4\) and every collection and projection just described,
\[
 \max_{U\subset V}\left\{\mathbb E_P\dim(U\cap L_\omega)-\tau\dim U\right\}
    =\max_{A\subseteq J}\{|A|-\tau d_A\}.
\]
Every maximizing subspace is some \(V_A\).
\end{lemma}
\begin{proof}
Write \(F(U)\) for the objective. It is supermodular: the
intersection-dimension inequality for \(U,U'\) versus
\(U+U',U\cap U'\) is supermodular pointwise, and dimension itself
is modular. Maximizers are therefore closed under sums and
intersections.

Independent private permutations preserve the distribution.
Their invariant subspaces split into a selection of whole standard
difference spaces \(D_i\) of dimension \(p_i-1\), and a subspace
of the remaining trivial slots. This follows by averaging and
subtracting permutations in each independent private block;
the nonzero coordinate-difference span is irreducible under those
permutations in characteristic zero. In such a subspace a group
can contribute a line coefficient only if its \(D_i\) is included,
as the private vector is not constant in any conditional layer.
On quotienting those \(D_i\), we have coordinates \(\sigma_i\)
and \(A_i+b_i+b_{i+1}\) in the private trivial slots and the
retained signed boundary coefficients. Independent flips of
the \(\sigma_i\) coordinates preserve the quotient distribution.
For each fixed selection of standard spaces, their orbit sum
and intersection permit invariant maximizers that include
entire sign slots as well. A contributing group needs both
standard and sign slots. Unused such spaces or coordinates outside
its contributing support reduce \(F\) without changing intersections.

For the remaining trivial coordinates in a support of dimension \(D\),
consider a subspace there of dimension \(e\).
Choose a proper three-coloring of the boundary cycles and use the
four rows of a sign Hadamard matrix of order four with its three
nonconstant columns. For any boundary state these four global
flips give all four patterns on every adjacent boundary pair.
The four vectors of each contributing group, in its remaining
coordinates, span its aggregate private slot and every retained
adjacent boundary slot: their coefficients are
\(A_i+b_i+b_{i+1},-b_i,-b_{i+1}\) with \(A_i>0\).
Therefore the sum of ranks of the four remaining maps modulo the
subspace of dimension \(e\) is at least \(D-e\). Averaging gives
expected rank at least \((D-e)/4\).
The objective is consequently at most
\(|A|-\tau d_A-(1/4-\tau)(D-e)\) for its contributing support
\(A\). Equality at a maximum forces the remaining full support.
Together with the strict cost of unused standard and sign slots,
this proves that sign-invariant maximizing subspaces are exactly
full coordinate supports. Orbit sums and intersections under sign
flips have the same standard-space selection, since the flips fix
the standard summands. Full-support equality therefore makes their
active group sets equal, and the sum and intersection coincide.
This forces the same conclusion for any private-permutation-invariant
maximizer. Taking orbit sums under private permutations proves
the maximum value formula.

To exclude noninvariant maximizers, we give the required rigidity
argument. For any projected single-group line arrangement, an
endomorphism preserving every local line acts as a scalar on
its full support. Indeed in a fixed upper weight layer
\(k_i+1\) there are at least two occupied and two unoccupied
private coordinates. Every single exchange of occupied with
unoccupied coordinates extends to a two-disjoint-exchange
parallelogram of four local vectors. They satisfy one circuit
relation (any three are independent, by the nonzero sign slot
and the two independent private differences). Eigenvalues of a
line-preserving endomorphism agree on each circuit, hence on
the entire exchange-connected layer. Its differences span \(D_i\).
All such upper layers consequently have the same eigenvalue,
as do lower layers of weight at least two by the same reasoning.
For a lower layer of weight one, any two of its independent
line vectors differ by a vector in \(D_i\); hence their eigenvalues
also agree with that on \(D_i\). All local lines span the full
support by the two signs, the four boundary patterns, and the
private differences. This scalar conclusion holds after dropping
any boundary coordinates.

Let \(U\) maximize \(F\). Its private-permutation orbit intersection
and sum are invariant maxima, hence coordinate supports \(I\subseteq
U\subseteq S\). On \(S/I\), the relative intersection objective is
supermodular with maximum zero and with the induced projected local
line arrangement of the remaining groups. Choose a minimal nonzero
maximizing subspace in \(U/I\). Its translates span an invariant
maximum; add translates successively, retaining only those whose
intersection with the preceding sum is zero (by minimality every
such intersection is either zero or the whole translate).
We obtain a direct-sum decomposition of a coordinate support
into maximizing subspaces. Additivity of the objective and dimension
implies equality in the pointwise intersection inequality of these
summands at every state, by full support of \(P\). Thus each
projection onto a summand preserves every induced \(L_\omega\).
Holding a chosen group's local state and all boundary bits fixed,
vary all other private states; intersection of these \(L_\omega\)
is exactly the chosen line, by the distinct unique private
projections of the other groups. Each projection therefore
preserves each local line. By the scalar rigidity just proved,
its image is a sum of whole group supports. In particular the
chosen minimal maximizer is a full coordinate support in the quotient.
Pass to the quotient by it and repeat until \(U/I\) is exhausted.
This proves the assertion for \(U\).
\end{proof}

We require uniform quantitative strictness for collections whose size
grows logarithmically; fixed-dimensional compactness alone is
insufficient. Let \(D=8\,\operatorname{lcm}\{\binom p k:
6\le p\le H-1,\ 1\le k\le4\}\) and \(M=2^{H+2}\).
For any collection of at most \(K\) groups, state probabilities
have denominators dividing \(D^K\), and there are at most \(M^K\)
states. For \(\tau\in I=[1/(2(H+1)),1/5]\), set
\(F_\tau=\max_A(|A|-\tau d_A)\).
For a non-support \(U\), the strictly positive difference
\(F_\tau-(\mathbb E\dim(U\cap L_\omega)-\tau\dim U)\) is piecewise
linear in \(\tau\). Its minimum on \(I\) is at an endpoint or a
breakpoint of the maximum of the support lines. At a breakpoint the
denominator of \(\tau\) is at most \(d_V\).
Rationality therefore gives the uniform bound
\begin{equation}\label{eq:gap-v6}
 F_\tau-\big(\mathbb E\dim(U\cap L_\omega)-\tau\dim U\big)
 \ge \big[D^K\max\{d_V,2(H+1),5\}\big]^{-1}.
\end{equation}
This bound is independent of the global denominator of \(h\) or
\(\tau\).

\subsection{One common scalar basis and exact logarithmic-window ranks}

Let \(\mathcal F\) be the \(s\)-dimensional space of degree-two
evaluation functions on the full domain. Give it inner product
from \(P\), and choose an orthonormal basis \(\phi_\nu\).
The leverage vector \(x_\omega=P(\omega)\sum_\nu\phi_\nu(\omega)^2\)
is a fractional evaluation basis. Indeed the matrix whose rows are
\(\sqrt{P(\omega)}(\phi_\nu(\omega))_\nu\) has orthonormal columns.
Cauchy--Binet assigns squared determinants, totaling one, to its
\(s\)-row bases. Differentiating the determinant with respect to a
row weight shows that the inclusion probability is \(x_\omega\).

We record why its entire joint-state marginals on small collections
are controlled. For each private block use the affine features
\(x_v-(3.5-z_i-z_{i+1})/p_i\); for each boundary use \(z_j-1/2\).
They have mean zero conditional on the relevant boundaries,
and positive definite covariance on private features by affine
fullness. Products of features from two distinct groups with
disjoint boundary dependence sets span mutually orthogonal product
spaces of dimensions equal to the products of their dimensions.
For two different pairs with an unmatched private factor,
conditional mean zero proves orthogonality. For pairs sharing
one private factor and distinct boundary factors outside its
dependency set, the independent centered boundary factor gives
zero; for pairs of boundaries alone use ordinary independence.
These are all cases. Groups have bounded dimensions and bounded
dependency degree (also in the length-two cycles).
Only \(O_H(n)\) quadratic product dimensions are omitted.
Discarding all pairs touching the dependent variables of a specified
collection of \(K\) groups loses \(O_H(Kn)\) further dimensions.
There is consequently a subspace of dimension
\(s-O_H(Kn)\) of functions independent of that entire joint state.
Adapt the orthonormal basis to include it.
The fractional marginal on the collection's state partition is
\(mP(\omega)+r_\omega\), where \(m\ge s-C_HKn\), \(r_\omega\ge0\),
and \(\sum r_\omega=s-m\). In particular weighted marginal sums
for every \(T(\omega)\in[0,K]\) differ from \(s\mathbb ET\) by
at most \(C_HK^2n\).

We use an elementary degree-bounded basis rounding fact.
For a fractional matroid basis subject to upper load constraints
on sets with maximum element incidence \(\Delta\), there is an
integer basis violating every upper bound by at most \(2\Delta\).
A proof is as follows. Iteratively choose an extreme fractional
point, contract entries one and delete entries zero, maintaining
feasibility and adjusting bounds. If all remaining entries are
strictly fractional, a maximal chain of tight rank sets spans the
tight rank normals: tight sets are closed under union and
intersection, so every tight set is a union of chain blocks.
Every block has at least two elements because its fractional
sum is an integer. Thus at least half the remaining coordinates
must be accounted for by independent active load normals.
By the incidence count one such load has support at most
\(2\Delta\). Drop it; its eventual extra violation is at most
its remaining support size. Repeat until an integer basis is
obtained.

Apply this to state partition classes (not their complements)
for \(O(n)\) specified collections of size at most \(K\).
Each point belongs to one class per collection, so
\(\Delta=O(n)\). Since every partition has total \(s\), the
upper class-count deviations also control lower weighted deviations
by using \(K-T\).
There is ONE actual scalar basis \(\mathcal E\) of \(s\) points
such that for every subspace \(U\) in every specified collection
and every projected output model,
\begin{equation}\label{eq:empirical-v6}
 \left|\sum_{j\in\mathcal E}\dim(U\cap L_{\omega_j})
              -s\,\mathbb E\dim(U\cap L_\omega)\right|
 \le C_HK^2 n+C'_H n K M^K.
\end{equation}
This bound uses entire window-state marginals, and is uniform
over all subspaces without a union bound over Grassmannians.
For coordinate supports the intersection dimensions are exactly
constant at each point.

Choose \(c_\gamma=1/[8(\log D+\log M+1)]\),
\(K=\lfloor c_\gamma\log n\rfloor\). For large \(n\) the
product of \(s\) with the gap in \eqref{eq:gap-v6} exceeds the
error in \eqref{eq:empirical-v6} plus \(d_V^2\), uniformly:
\(D^K,M^K\le n^{1/8}\), \(d_V=O_H(K)\), and \(s\asymp n^2\).

\begin{proposition}[Exact common-window tensor ranks]\label{prop:windows-v6}
At any \(R/s\in I\), on one scalar evaluation basis of the above
kind and the same generic Gale array, each of the specified
collections, including every subcollection and every projection
dropping boundary slots, has tensor rank
\[
 \dim\sum_j\zeta_j\otimes L_{\omega_j}
      =s k-\max_{A\subseteq J}(s|A|-R d_A).
\]
Here \(k=|J|\) refers to the selected collection. The upper bound
is exact and holds for every array.
\end{proposition}
\begin{proof}
Write \(F_0=\max_A(s|A|-Rd_A)\), so a full support \(V_A\)
gives the indicated upper bound. Let a nonzero dual map
\(F:V\to\mathbb K^{R*}\) have rank \(r\) and kernel \(U\).
Its annihilation of all columns requires \(\zeta_j\) to satisfy
\(k-\dim(U\cap L_{\omega_j})\) independent equations at each
\(j\). Projective rank-\(r\) choices of \(F\) have dimension
\(rR+r(d_V-r)-1\), or \(rR-1\) for each fixed coordinate-support
kernel. Stratify by all the intersection ranks. For non-support
kernels the gap and empirical estimate just proved bound
\(\sum_j\dim(U\cap L_{\omega_j})-R\dim U\) strictly below
\(F_0-d_V^2\). This pays the entire Grassmann parameter cost.
For coordinate supports the defect is exactly
\(s|A|-R d_A\le F_0\), with no such cost. The resulting generic
projective left-annihilator dimension is at most
\(R d_V-sk+F_0-1\) (negative means empty).
This gives the stated rank. Intersect the finitely many nonempty
rank opens in the SAME affine Gale space, also imposing full
row rank and nonzero first-factor points.
\end{proof}

\subsection{Disjoint exact-ratio cycles: proof of
Theorem~\ref{thm:period-v6}}

Write \(g=\gcd(n,u)\), \(N_0=n/g\), \(q=u/g\), and choose
\(g\) disjoint cycles of \(q\) groups each on \(N_0\) variables.
Lemma~\ref{lem:scalar-hypercycle-v6} is valid without connectedness
between cycles. Apply Proposition~\ref{prop:windows-v6} to every
whole component, as \(q\le K\) after taking the integer logarithmic
threshold. At \(R=\lfloor su/w\rfloor,\lceil su/w\rceil\) put
\(\epsilon=s-R(h+1)\), so \(|\epsilon|\le h+1\).
In a proper nonempty subset \(A\) of a component, each cyclic run
adds one boundary slot beyond one per group. Balance of the
\(h_i\) gives
\[
 d_A>(h+1)|A|,\qquad d_A-(h+1)|A|\ge1/q.
\]
Thus \(s|A|-R d_A<0\) for sufficiently large \(n\), since
\(|\epsilon|q=o(R/q)\). Full support has dimension \(N_0+q\),
giving exact whole-component rank
\(\min(sq,R(N_0+q))\). The component spaces are direct summands;
their exact same ratio yields total rank \(\min(su,Rw)\) with
the SAME scalar basis and array. This proves both critical
ranks by \eqref{eq:gale-v6}. Projection or extension of Gale
row coordinates propagates to all \(R\), and independent first
vectors handle \(a\ge s\).

It is essential that the components have exactly common ratio,
not merely balanced approximate ratios. In any direct split
with \(n_j,u_j\) variables and constraints, maximal rank at BOTH
criticals requires
\[
 su_j-R_-(n_j+u_j)\ge0,\quad
 su_j-R_+(n_j+u_j)\le0,\qquad R_\pm=\lfloor su/w\rfloor,
 \lceil su/w\rceil
\]
respectively. A necessary consequence is
\(|s(nu_j-un_j)|\le w(n_j+u_j)\).
If all component widths are \(o(n)\), integrality forces
\(nu_j=un_j\) for every component for large \(n\).
Thus the construction cannot remove arbitrary-denominator
critical coupling by unequal small disconnected components.

\subsection{Overlapping windows: proof of Theorem~\ref{thm:offband-v6}}

Use a \emph{single connected} cycle of all \(u\) groups and
windows of \(K\) consecutive groups, with each boundary and each
group serving as a central index of one window. For large \(n\),
\(K<u\). Use Proposition~\ref{prop:windows-v6} simultaneously for
these windows and their boundary projections.
Let
\[
 \epsilon=s-R(h+1),\qquad v_i=s-R(h_i+1).
\]
For every run of \(l\) consecutive groups, balanced floor
increments give
\begin{equation}\label{eq:run-v6}
          l\epsilon-R<\sum_{\rm run}v_i<l\epsilon+R.
\end{equation}

Suppose first \(\epsilon K>4R\). In a full window retaining
both extreme boundaries, a run has support deficit
\(\sum v_i-R\). Several runs have additive deficits. Joining
two runs by filling their omitted gap increases deficit by
\(\sum_{\rm gap}v_i+R>0\). Thus any maximizing support is a
single interval or empty. The full window has deficit
\(>K\epsilon-2R>K\epsilon/2\), while any interval not meeting
the central boundary has length at most \(K/2\) and deficit
\(<K\epsilon/2\). Every maximizing support therefore uses
the central boundary. Drop this output; the maximum deficit
increases by exactly \(R\). Proposition~\ref{prop:windows-v6}
says the rank falls by \(R\). Hence the actual window span
contains the entire \(R\)-dimensional central boundary space
(with zero values on all other outputs). Doing this for every
boundary gives all boundary output spaces. The private-plus-
\(g_i\) projection of an individual group is onto
(\(Rh_i<s\), and the singleton support rank formula).
Modulo the already available boundary spaces these fill all
remaining slots. The global tensor rank is \(Rw\).

If instead \(-\epsilon K>4R\), set \(\rho=-\epsilon>0\).
In a window centered at a group, drop its two extreme
boundary outputs. A run touching neither endpoint has deficit
\(\sum v_i-R<-\rho l\); one touching just one extreme
endpoint has deficit \(\sum v_i<-\rho l+R\).
The full window, touching both, has deficit
\(\sum v_i+R<-\rho K+2R<0\).
Thus a maximizing support may be chosen using only short
endpoint runs of length \(<R/\rho<K/4\); it excludes the
center group. Deleting that group's \(s\) columns leaves the
maximum support deficit unchanged, and hence lowers rank by
exactly \(s\). Every local column dependence in the projected
window has all central-group coefficients zero. A \emph{global}
dependence restricted to this window is such a local dependence,
because no outside group touches its private or internal boundary
rows. As every group is a center, all global coefficients
vanish. The global tensor rank is \(su\).

These arguments apply directly for \(R/s\in I\); smaller \(R\)
on the first side follow by projection from some larger value
inside \(I\), and larger \(R\) on the other side by appending
rows from a value inside \(I\). Such intermediate values
satisfying \eqref{eq:offband-v6} exist for large \(n\).
Generic openness and \eqref{eq:gale-v6} give the theorem.
At the exact critical values \(|\epsilon|\le h+1\),
so \eqref{eq:offband-v6} is not satisfied for large \(n\).
No conclusion about those critical values is inferred
from the off-band proof.

\paragraph{Critical interfaces and limitations.}
Partition the long cycle into \(O(u/\log n)\) windows of
length at most \(K\). At either critical, strict balanced
support discrepancies have gap at least \(R/u\), whereas
\(|\epsilon|K=o(R/u)\). The full local window column maps
are injective. After dropping the two extreme boundary
outputs the internal-row maps are onto: for an omitted
complement consisting of \(t\) runs the lost internal
dimension is \(\sum h_i+|\text{complement}|-t\), strictly
less than \((h+1)|\text{complement}|\), with the same gap
dominating the rounding. Apply
Proposition~\ref{prop:windows-v6} to these extra windows
on the common basis.
Eliminating all such internal rows leaves a smaller cycle
of actual residual subspaces in pairs of boundary Gale
spaces, one per window. Thus the possible tangent rank
loss is at most \(O_\gamma(n^3/\log n)\) even at the
unresolved criticals. This is a bound and reduction,
not a proof of defectivity or of maximal rank.
The critical relative-position problem on these interfaces
remains open in general.

\section{Discussion and limitations}

The main theorem of Version~2 concerns the full ordered range $n\ge m\ge3$, not only a fixed first-factor dimension or a large-$n$ asymptotic cone. The proof differs from the earlier quadratic reduction: the cyclic transport lemma directly controls both color counts and the distribution of evaluation pairs, while the sparse-star lemma converts that allocation into an actual maximal-rank first-order map. In particular it uses no induction across an unbounded interval of missed critical orders. The numerical residue of the argument is a bounded exact arithmetic check and a small set of explicit modular matrices, with a separate direct replay.

The previously published large-$n$ theorem \cite{DK26} and diagonal classification \cite{A10}, and the earlier fixed-dimensional proofs reproduced in this paper, are used explicitly. The retained finite-difference construction provides an independent conditional reduction, whose hypotheses are now satisfied in the ordered range. It may be useful for other configurations; it is not an additional dependency of the new large-dimension cascade argument.

The unrestricted region $m>n$ remains open. Version~6 adds the bounded-ratio cascade, the high-width asymptotic result (with its technical proof dossier), logarithmic reduced-denominator low-width families, and an arbitrary-remainder off-critical theorem. For sufficiently large $B$ the remaining unordered critical problem is confined to bounded surplus degree, and within the particular low-width band of Section~\ref{sec:hypercycle-v6} to the critical arithmetic not covered by the exact-ratio construction. The macrocycle estimate only bounds a possible deficiency; it does not prove a defect or full rank. The upper-only theorems in Section~\ref{sec:upper-v3} must not be interpreted as lower ranks. Because the degrees on the factors differ, the theorem does not extend to this remaining domain by permutation. Neither the $m=2$ odd-$n$ defects nor the unbalanced flattening obstructions are altered. A full conjectural classification must address that domain. No mathematical priority claim is made.

The finite computations are exact but form part of a computer-assisted mathematical proof; the manuscript is not proof-assistant verified. The independent replays are internal mathematical/computational checks, not independent human expert peer review.

\appendix
\begingroup\sloppy
\section{Reproducibility and exact witness manifest}\label{sec:replay}

The accompanying directory contains the deterministic point generators, exact rank checkers, fixed CSV certificates, coverage scripts, and independent replay logs. A separate \texttt{manifest.tsv} gives SHA-256 digests of the proof inputs; \texttt{verify\_manifest.py} checks them. The file \texttt{REPRODUCE.md} gives commands for a fresh extraction of the standalone archive. No saved numerical workspace or checkpoint binary is required to replay the proof.

\paragraph{Direct witnesses.}
The direct table \texttt{certificates.csv} contains the $m=4$ and early $m=5$ finite records. The remaining $m=5$ records are in \texttt{m5\_small.csv} and \texttt{m5\_prefix.csv}. The smaller-dimensional exceptional and adjacent-order records for the later first-factor dimensions are in the respective \texttt{m6\_small.csv}, \texttt{m7\_small.csv}, and \texttt{m8\_small.csv}. Each direct row specifies $(m,n,s)$, seed, affine rank and ordered-minor determinant. The commands in the reproducibility file independently replay the selected integer point specializations. For the transposed-prefix table the determinant convention uses ambient rows in pivot order and tangent columns in their selected ascending order.

\paragraph{Lifted witnesses.}
For $m=6,7$ the authoritative tables are \texttt{m6\_lift\_base.csv}, \texttt{m6\_lift\_critical.csv}, and the corresponding \texttt{m7} files. A base record identifies the dimension, accepted base seed, point count, base rank, kernel dimension, residual shape, residual rank and ordered-minor determinant, and (in the generalized format) the arithmetic bound. The first stage in each parity records the entire initial base matrix in place of a residual matrix. A critical record identifies the order, extra-point seed, restricted evaluation rank and ordered-minor determinant, and total affine rank.

For $m=8$ the final combined authoritative tables are \texttt{m8\_odd299\_base.csv} and \texttt{m8\_odd299\_critical.csv}. The base records additionally identify the projected residual dimensions and pivot minor, bilinear evaluation/kernel ranks and pivot minor, arithmetic bound, declared storage bound, and compact basis sizes. The full-original-residual independent replay inputs use an explicit zero \emph{compute-request sentinel} where the original or odd-basis minor determinant is not predetermined by the primary projection convention. The actual independently computed nonzero determinants are recorded in the corresponding logs. A sentinel is never interpreted as a nonzero determinant certificate. The independent projected integer checker instead reproduces the canonical primary projected, bilinear and critical minor determinants directly.

\paragraph{Coverage.}
The coverage scripts enumerate the exact parity intervals in Table~\ref{tab:threshold}, compute every required critical order, reject duplicate or missing cases, and check the recorded ranks, determinant ranges, arithmetic and array-size admission. At the exceptional small pairs they instead require the three central and adjacent orders of Table~\ref{tab:exceptions}. The original $m=8$ coverage script uses an even cutoff of 244 and an odd cutoff of 299. The new proof uses that exact prefix and nine fixed witnesses rather than a large-matrix sweep through 499. The $m=6,7$ independent integer logs record per-stage summaries: the compiled checkers verify every required critical order, and the reproduction commands compare the resulting summaries with the fixed logs. The $m=8$ logs also contain per-order lines, which the coverage script matches to every required order and rank. The overlap with the earlier verified $n\leq205$ data has been checked exactly.

\paragraph{Independent replays.}
The direct and panel implementations are separate constructions of the integer-coordinate derivative matrices. For the unprojected lifts, a separate integer C++ implementation reconstructs the full residual systems and canonical basis lifts, verifies the original-coordinate normal and tangent equations, and independently evaluates the critical ranks. For the projected lift, both the original-residual and separate integer projection replays described in Section~\ref{sec:projection} are included. The latter was tested on the small two-parity controls and replayed every odd stage through 299, matching its canonical projected and restricted determinants. An additional small control uses the \texttt{tensor-geometry} prime-field rank API; the standalone C++ proof does not depend on that crate or any external symbolic algebra package.

\paragraph{New inductants.} The additional proof inputs are \texttt{m8\_gap\_inductant.py}, \texttt{m8\_gap\_root\_replay.py}, \texttt{m8\_gap\_witnesses.json}, \texttt{m8\_gap\_replay.jsonl}, and \texttt{m8\_gap\_observed.json}. The provenance snapshot for the fixed-dimensional proof inputs is commit \texttt{325fd076a2250d1af92d1d099ee6641357ae6941}; the original prefix certificates were frozen at \texttt{a9848c09a6bb65ebdaead938ab73eb860426462a}. From the \texttt{version-1-proof/} subdirectory of the frozen Version~2 reproducibility archive run
\begin{verbatim}
OPENBLAS_NUM_THREADS=1 python3 m8_gap_inductant.py \
  --output /tmp/m8-gap-witnesses.json
OPENBLAS_NUM_THREADS=1 python3 m8_gap_root_replay.py
\end{verbatim}
The nine ranks and ordered minors must agree with Table~\ref{tab:m8new}. The independent replay also checks the small systems with direct modular integer arithmetic. The largest extra matrix is $7056\times7056$ (about 398 MB for binary64 storage). The old square at $n=159$ is in the pinned prefix table, not a new untested rank.

\paragraph{Odd-first-factor witnesses.} The 152 bases are specified in Section~\ref{sec:certificates}. The standalone \texttt{odd\_doubling\_verify.mjs} program requires Node.js with BigInt support, and no package dependencies. From the \texttt{version-1-proof/} subdirectory of the frozen Version~2 archive run
\begin{verbatim}
node odd_doubling_verify.mjs > replay.csv
diff odd_doubling_certificates.csv replay.csv
\end{verbatim}
The complete certificate table includes dimensions, seeds, ranks and ordered minor determinants. The exact finite base matrices are independent of the odd first factor. They establish the stated reduction, while the new ordered-dimension theorem separately establishes all its hypotheses. The integrated archive's \texttt{SHA256SUMS} additionally covers the manuscript sources and new proof inputs.

\paragraph{Ordered-dimension certificates (Version 2).}
From the root of the Version~2 archive run the following commands (Node.js with BigInt support, Python~3, and a C++17 compiler; no dependencies for these new checks).
\begin{verbatim}
cd balanced-cascade
node balanced_cascade_verify.mjs > replay.csv
diff balanced_cascade_certificates.csv replay.csv
node balanced_cascade_verify.mjs --arithmetic-only > miss.csv
python3 balanced_arithmetic_independent.py > miss-independent.csv
diff miss.csv miss-independent.csv
c++ -O3 -std=c++17 balanced_cascade_independent.cpp -o balanced
./balanced > replay-independent.csv
diff balanced_cascade_independent.csv replay-independent.csv
\end{verbatim}
The primary direct replay includes 120 scalar/packed control matrices and the five small $m=3$ pairs. Both arithmetic searches exhaust the 4,152 dimension pairs and the independent C++ replay uses the 16 separate xorshift32 point configurations. The declared CSVs were reproduced exactly on preparing this version. All the older Version~1 source and proof inputs, their original integrity manifest, and their reproduction commands are preserved without changing the historical witnesses. Section numbers in the archived Version~1 instructions refer to its original manuscript.

\paragraph{Version 6 proof dossier.} The new deterministic controls and full mathematical proof notes for Proposition~\ref{prop:sparse-v6} are identified by an immutable manifest and a dependency roadmap supplied with this source. Sections~\ref{sec:unordered-v6} and \ref{sec:hypercycle-v6} prove the combination, bounded-ratio and logarithmic-window results at theorem level; the sparse-width technical incidence and routing estimates are supplied in the companion dossier. The previous archives remain immutable. The new finite controls verify arithmetic, scalar bases and exact constituent ranks, not the unrestricted critical-rank problem.

\paragraph{Computational resources.}
The portable replay uses C++17 and the standard library, plus Python for manifest and coverage checks. Optional independent panel reproduction uses NumPy. Compiler optimization affects runtime, not the mathematics. The largest original lifted $m=8$ stage has $164{,}978{,}100$ compact polynomial coefficient bytes and a declared primary array-storage estimate of $1{,}828{,}065{,}519$ bytes. The arithmetic bound checks are part of execution. A fresh replay may take substantial time and memory; the scripts do not silently substitute a smaller test if an allocation is rejected.

\paragraph{Version 3 replay.} The new evidence directory contains deterministic C++17 and dependency-free Node.js programs and their fixed CSV inputs. In particular run the direct independent tangent program and compare its 488 rows against the pinned CSV. The primary mixed-factor verifier and horizontal-fiber replays are separate. The active determinant and all matching and polar checks use exact prime-field arithmetic, with explicit arithmetic identities proved in the main text rather than inferred from the finite controls. Full commands, file checksums and immutable provenance of Version~2 are supplied in the Version~3 reproduction archive.
\endgroup
\section*{Data availability and author disclosure}
\addcontentsline{toc}{section}{Data availability and author disclosure}
The published versions are accompanied by standalone archives containing the complete revised AMS-\LaTeX\ manuscript sources, exact arithmetic and modular verification programs, certificate tables, replay records, SHA-256 integrity manifests and reproduction instructions. Version~1 is independently archived as DOI \href{https://doi.org/10.5281/zenodo.25774266}{10.5281/zenodo.25774266}; the new proof and exact data do not modify those files. The archived Version~2 (DOI \href{https://doi.org/10.5281/zenodo.25777903}{10.5281/zenodo.25777903}) extends the proof to the ordered-dimension range. Version~3 preserves the frozen Version~2 archive and adds the small-second-factor classification, infinitely many unordered slope families, and upper-critical results. Version~5 (DOI \href{https://doi.org/10.5281/zenodo.25845885}{10.5281/zenodo.25845885}) was a layout-only revision of Version~4. This Version~6 revision uses the verified Version~4 TeX archive as its mathematical baseline because the exact layout-only Version~5 source archive was not recovered; the published Version~5 PDF is preserved unchanged. The new technical dossier and its pinned proof inputs are described in the companion manifest. No version claims the full conjecture. The independent internal audit rechecked the first-order lift, evaluation independence, cyclic flow, infinite-range inequalities and finite coverage, and the separate certificate programs reproduced the new rank witnesses.

AI-assisted research tools were used substantially in deriving, implementing, checking and drafting the work. The finite computations described here were cross-checked by separate exact arithmetic implementations. This disclosure does not replace independent expert review or the responsibility of the author for the final manuscript. No independent human peer review has taken place and no formal proof-assistant verification is claimed.

\end{document}